\documentclass[11pt]{amsart}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,enumitem}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,hypertexnames=false]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}

\newcounter{mainctr}
\theoremstyle{plain}
\newtheorem{mthm}[mainctr]{Theorem}
\newtheorem{mprop}[mainctr]{Proposition}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\cont}{\operatorname{cont}}
\newcommand{\Pt}{\widetilde{P}}
\newcommand{\Dtot}{D_{\mathrm{tot}}}
\newcommand{\budget}{\operatorname{budget}}
\newcommand{\diam}{\operatorname{diam}_\infty}
\newcommand{\Cand}{\mathcal{C}}
\newcommand{\Qdet}{\mathcal{Q}_{\det}^{(C)}}
\newcommand{\Afmt}{\mathcal{A}}
\newcommand{\khat}{\widehat{\kappa}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\fd}{\operatorname{fd}}
\newcommand{\lab}[1]{\textup{[#1]}}

\title[A determinantal barrier for the integer four exponentials problem]{A determinantal barrier for the integer four exponentials problem, with explicit constants}
\author{Shawn Krisman}
\date{29 November 2026}

\begin{document}
\begin{abstract}
The integer case of the four exponentials conjecture asks whether $2^t,3^t\in\Z$ forces $t\in\Z$.
We fix a precisely defined case-split proof format for this problem: cases are given by $t$-intervals and by
congruence classes of $(2^t,3^t)$ modulo $L\le 2^{t/2}$; each case is closed by an arbitrary analytic upper bound
against Liouville's inequality, with the tropical part of the valuations taken exactly and every excess valuation
taken as its minimum over the adelic congruence cell. We prove that no proof in this format whose integers are
positivity-certified interpolation determinants of size at most $\min(e^{2.7\cdot 10^{-4}t/C},e^{4998})$ can refute any
\emph{good} candidate $t\ge 2.32\cdot 10^{4}\,C$; good candidates occur in every unit interval. Here the integers are
frame determinants, their products and powers, Desnanot--Jacobi ratios that are minors, Cramer quotients, and
nonnegative sums of frame determinants whose members have degree at most $C$ times the degree of the sum.
All constants are explicit; no non-effective constant is used. The same format, read on the three generators
$2,3,5$, proves ``$2^t,3^t,5^t\in\Z\Rightarrow t\in\Z$'' with single frame determinants of size $e^{O(\log t)}$.
Two companion theorems hold in the same format: every successful refutation must exhibit an archimedean small value,
whatever its non-vanishing mechanism; and a determinantal certificate of size $H$ can succeed at $t$ only if $t$ is
exponentially close to a rational number with denominator at most $H$.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}\label{sec:intro}

\subsection{The problem}
The four exponentials conjecture (Schneider's first problem \cite{Schneider57}; Lang \cite{Lang66}, Ramachandra
\cite{Ramachandra68}) asserts that if $x_1,x_2$ and $y_1,y_2$ are two pairs of $\Q$-linearly independent complex
numbers, then at least one of the four numbers $e^{x_iy_j}$ is transcendental. Its simplest open instance is:
\begin{equation}\label{eq:4E}
  t\in\R,\quad 2^t\in\Z,\quad 3^t\in\Z\quad\Longrightarrow\quad t\in\Z .
\end{equation}
The six exponentials theorem (Siegel, Lang, Ramachandra) gives the analogue with three bases:
$2^t,3^t,5^t\in\Z\Rightarrow t\in\Z$ \cite{Lang66,Ramachandra68,WaldschmidtLIL}. Lang observed that the proof of the
six exponentials theorem ``just misses'' four exponentials: the counting condition $d\ell>d+\ell$ holds for
$(d,\ell)=(3,2)$ and fails, with equality, for $(2,2)$ \cite{Lang66,WaldschmidtDALAG,Waldschmidt22}.

It has long been believed that the classical auxiliary-function method cannot prove \eqref{eq:4E}. Roy
\cite[Cor.~8.3]{Roy02} showed that small values of auxiliary polynomials $P(e^z,e^{\lambda z})$ of degree $N$ force
exponentially good rational approximations to $\lambda$ with denominators of size $O(N)$; Waldschmidt explains why
this blocks the derivative-free method \cite{Waldschmidt22}. Habsieger \cite{Habsieger07} studied the alternant
behind \eqref{eq:4E} and stated that ``the usual approach'' does not lead to a proof. None of these statements is a
theorem about a class of proofs.

\subsection{What this paper does}
We turn the folklore into theorems about a precisely defined class of proofs, with explicit constants, and we test the
class against the six exponentials theorem.

\smallskip\noindent\emph{The format (Section~\ref{sec:format}).}
A proof of \eqref{eq:4E} in the format $\Afmt$ splits the candidates $t=\log_2 m$ into finitely many cases on each
bounded range: by $t$-intervals and by congruence classes of $(m,n)=(2^t,3^t)$ modulo an integer $L\le 2^{t/2}$ chosen
by the proof. In each case it exhibits a nonzero integer $Q=F(2,m,3,n)$, $F$ a polynomial independent of $m,n$; it
bounds $\abs{Q}$ above by an arbitrary analytic argument and below by Liouville's inequality, with the tropical part
of the $2$-, $3$-, $m$- and $n$-adic valuations taken exactly and every excess valuation taken as its minimum over the
adelic congruence cell. A proof must close every case at every candidate in it (fake-candidate principle,
Remark~\ref{rem:fake}). The format contains a classical proof of the integer six exponentials theorem (Waldschmidt's
interpolation-determinant proof at $(d,\ell)=(3,2)$), at its natural parameters (Theorem~\ref{thm:6E}).

\smallskip\noindent\emph{Main theorem (Theorem~\ref{thm:A1ex}).}
Fix $C\ge1$. Let $\Qdet$ be the class of positivity-certified interpolation determinants: frame determinants
$\det[2^{ac}3^{bc}m^{ad}n^{bd}]$, their products and powers, Desnanot--Jacobi ratios that are minors, Cramer
quotients, and nonnegative integer combinations of frame determinants of constant sign whose members have degree at
most $C$ times the degree of the combination (Definition~\ref{def:Qdet}). Then at every good candidate
(here: $\norm{qt}\ge1/(4q^2)$ for all $q\le0.0565\cdot2^{t/2}$) $t\ge t_0^{\mathrm{ex}}(C)$, with $t_0^{\mathrm{ex}}(C)\le 2.32\cdot 10^4\,C$, every congruence class modulo every
$L\le 2^{t/2}$ is ``light'' for every $Q\in\Qdet$ of size $\log H(Q)\le \min(2.7376\cdot 10^{-4}t/C,\,4998.93)$
(and, beyond, $\log H(Q)\le 0.010394\sqrt{t/C}-1.0273$). Hence no proof in $\Afmt$ using such integers refutes any good
candidate, and none proves \eqref{eq:4E}.

\smallskip\noindent\emph{Calibration (Theorem~\ref{thm:6E}).}
The same format, read on the generators $2,3,5$, proves $2^t,3^t,5^t\in\Z\Rightarrow t\in\Z$: one frame
determinant per block $t\in((k-1)^2,k^2]$, the trivial congruence class, Pólya non-vanishing, Laurent's
interpolation-determinant lemma, and members of size $\log H\le 29.32+10\log(\sqrt t+1)$, inside the window of
Theorem~\ref{thm:A1ex} for $t\ge 3.4\cdot10^5$. Proposition~\ref{prop:163D} identifies the one inequality that reverses
between two and three generators.

\smallskip\noindent\emph{Two structural theorems.}
Theorem~\ref{thm:B1} (\emph{small-value dichotomy}): in the format, for \emph{any} integer and \emph{any}
non-vanishing mechanism, a case closes at $t$ only through an archimedean small value
$\abs{1+\rho_f(t)}<e^{-\kappa_t(D)\Gamma_f}$ relative to the leading term, or in degree $\log D\gtrsim 0.35t$: under
the cap, finite places are worth less than half of the data gap. Theorem~\ref{thm:B2} (\emph{graininess}): a
determinantal certificate of size $H$ succeeds at $t$ only if $\min_{q\le H}\norm{qt}<e^{-c_1t+c_2\log H+c_3}$;
Proposition~\ref{prop:159T} shows that this form is attained, so the rate $c_1$ lies in
$[\lambda/(100C),(\log 2)/2]$.

\smallskip\noindent\emph{Positivity (Section~\ref{sec:positivity}).}
The degree clause in $\Qdet$ is necessary: without it, nonnegative combinations of products of positive $2\times2$
minors contain every polynomial positive on a cell (Bernstein), hence point checks at every fake candidate
(Proposition~\ref{prop:R155}). With it, a sum is never better than its worst member (Lemma~\ref{lem:156.1}).

\smallskip\noindent\emph{Siegel shapes at all degrees (Remark~\ref{thm:A2}; proof not included).}
For single frame determinants of ``one-off'' shape with an arithmetic-progression main line --- the values at one
point of Siegel's exact-vanishing auxiliary functions --- the barrier holds at every degree, at good candidates
$t\ge 523$ (modulo Laurent's two-logarithm bound; at $t\ge527$ with no such input for line differences
$\delta d\le0.0565\cdot2^{t/2}$). We state this without proof; nothing else in the paper depends on it.

\subsection{What is new, and what is not}
The qualitative message (interpolation determinants do not prove four exponentials) is expected \cite{Roy02,
Habsieger07,Waldschmidt22}. What we add:
(i) a precise, falsifiable proof format that includes case splits by congruence classes (finite-place certificates)
under a cap, every analytic upper bound, products, Cramer quotients and positivity sums;
(ii) the universality of Theorem~\ref{thm:B1} across non-vanishing mechanisms;
(iii) the graininess Theorem~\ref{thm:B2}, of which Roy's \cite[Cor.~8.3(ii)]{Roy02} is the prototype for auxiliary
functions, here for integers, with congruence certificates, explicit constants and a matching example;
(iv) explicit sizes $e^{ct}$ and $e^{c\sqrt t}$, far beyond the polylogarithmic parameters of every known proof;
(v) an in-format proof of the integer six exponentials theorem (classical: Waldschmidt's sketch \cite[\S1]{WaldschmidtEID}
at $(d,\ell)=(3,2)$), which makes the 6E/4E separation a theorem about one format.

The paper does \emph{not} claim that interpolation determinants cannot prove \eqref{eq:4E} in general.
Section~\ref{sec:scope} lists what lies outside the theorems: integers of size $\ge e^{c_0t}$, Kazhdan--Lusztig
immanant cones, lopsided blind factors, congruence coverings above the cap, derivatives and division points, integers
outside the class, new local consequences of the hypothesis, and methods outside the format. Nor do we claim anything
at small $t$: Theorem~\ref{thm:A1ex} is silent below $t_0^{\mathrm{ex}}\approx2.3\cdot10^4$ and Remark~\ref{thm:A2}
below $523$. Theorems~\ref{thm:B1}, \ref{thm:B2} and Proposition~\ref{prop:159T} hold at every $t$ but restrict
certificates, not counterexamples. Every counterexample to \eqref{eq:4E} has $t>15$ \lab{Proved, finite computation
with interval arithmetic; Appendix~\ref{app:comp}}.

\begin{remark}[An analogy]
Theorem~\ref{thm:B2} is loosely analogous to the graininess of Kakeya counterexamples \cite{Guth16,WangZahl25}:
the candidates a determinantal proof can refute are confined to exponentially thin neighbourhoods of rationals with
small denominators (an analogy only: it constrains where certificates succeed, not configurations that exist).
\end{remark}

\subsection{Labels and verification}
Every statement carries a label: \lab{Proved}; \lab{Proved mod X} (a complete proof assuming the cited result X);
\lab{Proof sketch}; \lab{Numerical}; \lab{Lit} (a cited result). Certified computations (interval arithmetic with Arb
\cite{Arb}, exact integer arithmetic) are collected in Appendix~\ref{app:comp}. Complete proofs of the results of
Sections~\ref{sec:finite} and \ref{sec:engine} that are only outlined in the text are given in
Appendices~\ref{apx:finite} and \ref{apx:engine}. The composition of Theorems~\ref{thm:B1}--\ref{thm:B2} and their
numerical constants are also checked in Lean (\S\ref{subsec:lean}). The Lean development and the scripts with their
logs are public: \url{https://github.com/telaviv/integer-4e-barrier} (tag \texttt{v1}). Section~\ref{sec:provenance} describes how the
paper was produced, including the use of AI tools.

\section{The proof format}\label{sec:format}

\subsection{Candidates, data and the case at hand}
Throughout, $\lambda:=\log2\log3/\log6=(1/\log2+1/\log3)^{-1}=0.4250012\ldots$ and $w(e):=e_1\log2+e_2\log3$ for
$e\in\Z^2$; $w$ is injective on $\Z^2$.

\begin{definition}[Case and candidates]\label{def:case}
We work in the following case of \eqref{eq:4E}: $m=2^t$ and $n=3^t$ are integers with $m$ odd, $m\equiv2,5\pmod 9$,
$n\equiv 3\pmod 8$ and $3\nmid n$. Every proof of \eqref{eq:4E} must refute this case. Its \emph{candidates} are the
reals
\[
  \Cand:=\{t=\log_2 m:\ m\in\Z,\ m>2^{15},\ m \text{ odd},\ m\equiv 2,5 \pmod 9\}.
\]
Every $t\in\Cand$ is irrational. A candidate is \emph{fake} if $3^t\notin\Z$.
\end{definition}

The local conditions define branch sets $B_p\subset\Z_p^2$:
\[
  B_2=\Z_2^\times\times(3+8\Z_2),\qquad B_3=(\{2,5\}+9\Z_3)\times\Z_3^\times,\qquad B_p=(\Z_p^\times)^2\ (p\ge5).
\]
For $L\ge1$ and a residue class $\rho$ of $\Z^2$ modulo $L$, the \emph{adelic cell} of $\rho$ is
$\mathcal{C}(\rho)=\prod_p\mathcal{C}_p(\rho)$, $\mathcal{C}_p(\rho):=B_p\cap(\rho\bmod p^{v_p(L)})$. The modulus $L$
includes its $2$- and $3$-parts.

\subsection{Integers and their normalisation}
\begin{definition}[Data-free integers, frames]\label{def:frames}
A \emph{data-free integer} is $Q=F(2,m,3,n)$ with $F\in\Z[x_2^{\pm1},x_m^{\pm1},x_3^{\pm1},x_n^{\pm1}]$ independent
of $(m,n)$; we write $F_Q(x_m,x_n):=F(2,x_m,3,x_n)\in\Q[x_m^{\pm1},x_n^{\pm1}]$. A \emph{frame} is a pair $(R,K)$ of
finite sets $R,K\subset\Z^2$ with $\abs R=\abs K=N$ (everything below is invariant under translating $R$ or $K$, so one
may assume $R,K\subset\N^2$); its \emph{frame determinant} is
\[
  \Delta(R,K):=\det\big[\,2^{ac}3^{bc}x_m^{ad}x_n^{bd}\,\big]_{(a,b)\in R,\ (c,d)\in K}.
\]
At $x=(2^t,3^t)$ its value is $\det[e^{w_rs_k}]$ with $w_r=a\log2+b\log3$ and $s_k=c+dt$. The \emph{lines} of $K$ are
the distinct values $d_0<\dots<d_{K'-1}$ of $d$; we write $K'$ for their number.
\end{definition}

\begin{definition}[Normalisation and bookkeeping]\label{def:book}
For $F\in\Q[x_m^{\pm1},x_n^{\pm1}]\smallsetminus0$ let $\Pt=\Pt_F\in\Z[x_m,x_n]$ be the primitive polynomial with
$F=c\,x^{e_{\min}}\Pt$, $c\in\Q^\times$, $e_{\min}$ the coordinatewise minimal exponent. Write
$D_m,D_n$ for the degrees of $\Pt$ in $x_m,x_n$, $D:=\max(D_m,D_n)$, $\Dtot:=D_m+D_n$, $d_{\mathrm{tot}}$ for the total
degree, $e^\ast$ for the exponent of $\Pt$ maximising $w$, $A^\ast\in\Z\smallsetminus0$ for its coefficient, and
\[
  \Gamma_F(t):=t\,w(e^\ast),\qquad \Pt(2^t,3^t)=A^\ast e^{\Gamma_F(t)}\big(1+\rho_F(t)\big),\qquad
  \budget(F,t):=\log\abs{\Pt(2^t,3^t)} .
\]
For an integer $Q$ we write $\Pt_Q,\Gamma_Q,\rho_Q,\budget(Q,t)$ for those of $F_Q$. For a class $\rho$ modulo $L$,
the \emph{class excess} is
\[
  E_L(Q,\rho):=\sum_p \log p\cdot \min_{y\in\mathcal{C}_p(\rho)} v_p\big(\Pt_Q(y)\big)\in[0,\infty],
\]
a finite sum when $\Pt_Q$ does not vanish identically on any $\mathcal C_p(\rho)$. A class $\rho$ modulo $L$ is
\emph{admissible} if $\mathcal C(\rho)\ne\emptyset$, i.e.\ $\rho\bmod p^{v_p(L)}$ meets $B_p$ for every $p\mid L$. For
a non-admissible class the minimum is $+\infty$ and the class is vacuously heavy; such classes contain no point of
$\prod_pB_p$ and are never needed in a covering. Throughout, ``every class'' means every admissible class. We call $(Q,L,\rho)$ \emph{heavy
at $t$} if $E_L(Q,\rho)>\budget(Q,t)$ and \emph{light at $t$} otherwise.
\end{definition}

Since $w(e^\ast)\ge w(e)$ for the exponents attaining $\max e_1=D_m$ and $\max e_2=D_n$,
\begin{equation}\label{eq:datagap}
  \Gamma_Q\ \ge\ t\max(D_m\log2,\,D_n\log3)\ \ge\ \lambda t\,\Dtot(\Pt_Q),\qquad \Gamma_Q\ge t\log2\cdot d_{\mathrm{tot}}.
\end{equation}

\subsection{The format}
\begin{definition}[The format $\Afmt(\mathcal Q')$]\label{def:format}
Let $\mathcal Q'$ be a class of data-free integers, each with a \emph{non-vanishing certificate} (a proof that
$\Pt_Q(2^t,3^t)\ne0$ on the relevant $t$-interval). A \emph{proof in $\Afmt(\mathcal{Q}')$} consists of a bound
$t_{\mathrm{fin}}$ and a family of \emph{cells} $i\in I$, each with:
\begin{enumerate}[label=(\alph*)]
\item an interval $T_i\subset(15,\infty)$, a modulus $L_i$ with $L_i\le 2^{t/2}$ for every $t\in T_i$, and a class
  $\rho_i$ modulo $L_i$; only finitely many $T_i$ meet each bounded interval, and for each candidate
  $t>t_{\mathrm{fin}}$ the sets $\mathcal C(\rho_i)$, $t\in T_i$, cover $\prod_pB_p$;
\item an integer $Q_i\in\mathcal Q'$, certified nonzero on $T_i$;
\item an \emph{archimedean certificate}: any function $U_i$ on $T_i$ with $U_i(t)\ge\budget(Q_i,t)$ for all $t\in
  T_i$ (any analytic argument: auxiliary functions, Schwarz lemmas, interpolation determinants, exact evaluation);
\item a \emph{finite certificate}: a number $G_i\le E_{L_i}(Q_i,\rho_i)$, i.e. a lower bound for
  $\sum_p v_p(\Pt_{Q_i}(y))\log p$ valid at every point $y$ of the adelic cell $\mathcal C(\rho_i)$.
\end{enumerate}
The cell \emph{closes at $t$} if $U_i(t)<G_i$. The proof \emph{reaches $v^\ast$} if every cell closes at every
candidate $t\in T_i\cap\Cand$ with $t>t_{\mathrm{fin}}$.
\end{definition}

\begin{remark}[Why this is the right reading]\label{rem:fake}
(1) \emph{Soundness.} Definition~\ref{def:format} relaxes a sound scheme. Let $(m,n)$ be a counterexample in the case
of Definition~\ref{def:case} with $t\in T_i$ and $(m,n)\equiv\rho_i\pmod{L_i}$. Since $m>1$ is prime to $6$, some prime
$p\ge5$ divides $m$, so $(m,n)\notin\prod_pB_p$. A sound finite certificate is a number
$G^{\mathrm{snd}}_i\le\sum_p\log p\cdot\min v_p(\Pt_{Q_i}(y))$, the minima taken over the larger cell with $B_p$
replaced by $\Z_p^2$ for $p\ge5$. For such a certificate,
$\budget(Q_i,t)\le U_i(t)<G^{\mathrm{snd}}_i\le\sum_pv_p(\Pt_{Q_i}(m,n))\log p\le\log\abs{\Pt_{Q_i}(m,n)}=\budget(Q_i,t)$
is a contradiction. Minima over the larger cell are at most those over $\mathcal C(\rho_i)$, so
$G^{\mathrm{snd}}_i\le E_{L_i}(Q_i,\rho_i)$, and every sound proof is a proof in the sense of
Definition~\ref{def:format}. A barrier for Definition~\ref{def:format} is therefore a barrier for sound proofs. Dividing
$F_Q$ by $c\,x^{e_{\min}}$ is exactly the tropical (content and minimal-monomial) part of Liouville's inequality.
(2) \emph{Fake candidates.} A certificate valid on an infinite congruence class and on a $t$-interval cannot tell a
genuine candidate from a fake one. So a proof by cases must close each case at every candidate it has not excluded
otherwise; this is the quantifier ``every candidate'' in Definition~\ref{def:format}. Finitely many $t\le t_{\mathrm{fin}}$
are left to computation.
(3) \emph{Decoupling.} The finite certificate is evaluated at an arbitrary point of the adelic cell, independent of
$t$. Theorems~\ref{thm:B1}, \ref{thm:A1ex}, \ref{thm:B2} and \ref{thm:6E} are statements about \emph{every} class and do
not depend on this convention; Remark~\ref{thm:A2} uses it at $p=2,3$ (Remark~\ref{rem:A2coupling}).
(4) \emph{The cap.} Moduli $L\le2^{t/2}$ see only primes $\le 2^{t/2}$, and a single accidental divisibility gains at
most $\frac t2\log2<\Gamma$. Under the cap a class still contains many candidates. Coverings above the cap are hatch
E15 (Section~\ref{sec:scope}).
(5) \emph{Adelic, not literal.} Requiring validity only at integer pairs of the class would let the finite certificate
carry archimedean information through the product formula; the adelic reading excludes this. Every known proof uses
only the exact tropical part and integrality, which are valid adelically.
\end{remark}

\begin{lemma}[Closure forces heaviness]\label{lem:K}
If a cell $i$ closes at $t$, then $(Q_i,L_i,\rho_i)$ is heavy at $t$.
\end{lemma}
\begin{proof}
$\budget(Q_i,t)\le U_i(t)<G_i\le E_{L_i}(Q_i,\rho_i)$.
\end{proof}

\begin{remark}
Lemma~\ref{lem:K} is the bookkeeping core of the format. It is formalised in Lean~4, in the content-exact form used
here, together with the composition of Theorem~\ref{thm:A1ex} (\S\ref{subsec:lean}).
\end{remark}

\begin{lemma}[Light points block proofs]\label{lem:light}
Let $t>t_{\mathrm{fin}}$ be a candidate and $y^\ast\in\prod_pB_p$. If for every $L\le 2^{t/2}$ the class of $y^\ast$
modulo $L$ is light at $t$ for every $Q\in\mathcal Q'$, then the proof does not reach $v^\ast$. In particular, if for
infinitely many candidates $t$ every class modulo every $L\le2^{t/2}$ is light for every $Q\in\mathcal Q'$, then no
proof in $\Afmt(\mathcal Q')$ reaches $v^\ast$.
\end{lemma}
\begin{proof}
Some cell $i$ has $t\in T_i$ and $y^\ast\in\mathcal C(\rho_i)$ (covering); its class is the class of $y^\ast$ modulo
$L_i\le2^{t/2}$, light for $Q_i$, so the cell does not close at $t$ by Lemma~\ref{lem:K}. For the second claim choose
such a $t>t_{\mathrm{fin}}$.
\end{proof}

The converse of Lemma~\ref{lem:light} also holds in a weak form: if at all large candidates some class is heavy for
some admissible $Q$, a proof exists with one cell interval per candidate and exact evaluation as the archimedean
certificate \lab{Proof sketch}. So the format characterises refutability exactly by heaviness. This converse is why the
format must restrict the integers: over all data-free integers there is no barrier at all (Proposition~\ref{prop:R155}
and Remark~\ref{rem:noFloor}).

\begin{remark}[No floor without restricting the certificate]\label{rem:noFloor}
Over all data-free integers there is no barrier: Proposition~\ref{prop:R155} exhibits heavy integers at every fake
candidate already among nonnegative combinations of products of $2\times2$ frame minors. The format therefore restricts the
\emph{non-vanishing certificate}: the integer classes of Definition~\ref{def:Qdet} are those certified nonzero by total
positivity (Pólya), by Cramer's rule from total positivity, or as quotients by data-free factors.
\end{remark}

\section{Finite places under the cap, and the small-value dichotomy}\label{sec:finite}

\subsection{The capped class bound}
For a nonzero $f\in\Z[x_m,x_n]$ primitive with $f(0,\cdot)f(\cdot,0)\not\equiv0$ (i.e.\ $e_{\min}=0$), and a prime $p$,
let $\mu_p(\bar y)$ be the multiplicity of $f\bmod p$ at $\bar y\in(\F_p^\times)^2$, let $\mu^\ast_t(f)$ be the largest
multiplicity over $p\le 2^{t/2}$, $\bar y\in(\F_p^\times)^2$, together with $p=2,3$ at their branch residues, and let
\[
  \fd_p(f):=\min_{y\in B_p}v_p(f(y)),\qquad FE_{\ge5}(f):=\sum_{p\ge5}\fd_p(f)\log p .
\]
Let $S_t:=\sum_{p\le P}\frac{\log p}{p-1}$, $P$ the largest prime with $\theta(P)\le\log(6\cdot2^{t/2})$. By
Rosser--Schoenfeld \cite[(3.16), (3.24)]{RosserSchoenfeld62},
\begin{equation}\label{eq:St}
  S_t\le\log\big(2\log(6\cdot 2^{t/2})\big)+0.7555=\log(2\log6+t\log2)+0.7555 .
\end{equation}

\begin{proposition}[Capped class bound]\label{prop:107.9}
\lab{Proved; Lit: Bhargava \cite{Bhargava97}, Cahen--Chabert \cite{CahenChabert97}, Rosser--Schoenfeld}
For every nonzero integer polynomial $f$ (normalised as above), every $L\le 2^{t/2}$ and every admissible class $\rho$
modulo $L$,
\[
  E_L(f,\rho)\ \le\ X^\flat_t(f):=\mu^\ast_t(f)\log(72\cdot2^{t/2})+\Dtot(f)\,S_t+FE_{\ge5}(f).
\]
On the classes whose $2$- and $3$-components contain $y_0:=(5,11)$,
\[
  E_L(f,\rho)\ \le\ Y^\flat_t(f):=\mu^\ast_{\ge5,t}(f)\,\tfrac t2\log2+\Dtot(f)\,S^{\ge5}_t+FE_{\ge5}(f)
   +v_2(f(y_0))\log2+v_3(f(y_0))\log3,
\]
where $\mu^\ast_{\ge5,t}$ is $\mu^\ast_t$ restricted to $5\le p\le2^{t/2}$ and $S^{\ge5}_t$ is the maximum of
$\sum_{p\mid r}\log p/(p-1)$ over squarefree $r\le 2^{t/2}$ with prime factors $\ge5$.
\end{proposition}

\begin{proof}[Proof outline]
Fix $p$ and let $k$ be $v_p(L)$, replaced at $p=2,3$ by $k'=\max(k,3)$, resp.\ $\max(k,2)$ (the depths of $B_2,B_3$).
\emph{Primes $p\mid 6L$.} Let $\rho_p$ be a lift of the class in $B_p$ with reduction $\bar y$, where $f\bmod p$ has
multiplicity $\mu=\mu_p(\bar y)$. Then $g(z):=f(\rho_p+p^{k'}z)\in\Z_p[z_1,z_2]$ has degree $\le(D_m,D_n)$, and its
content has valuation $\le k'\mu$ (some Hasse derivative of order $\mu$ of $f$ is a unit at $\rho_p$). For an integer
polynomial in two variables of bidegree $\le(D_m,D_n)$, the minimum of $v_p$ over $\Z_p^2$ exceeds the content's by at
most $v_p(D_m!)+v_p(D_n!)$ (fixed divisors; $p$-orderings \cite{Bhargava97,CahenChabert97}). So the class minimum is
$\le k'\mu+v_p(D_m!)+v_p(D_n!)$.
\emph{Primes $p\nmid 6L$.} The class imposes no condition and the term is $\fd_p(f)$.
Summing: $\sum_{p\mid6L}k'_p\log p\le\log(72L)\le\log(72\cdot2^{t/2})$, $\mu_p\le\mu^\ast_t$,
$v_p(D_m!)+v_p(D_n!)\le\Dtot/(p-1)$ and $\sum_{p\mid6L}\log p/(p-1)\le S_t$ because $6L\le6\cdot 2^{t/2}$; the
remaining primes give at most $FE_{\ge5}$. For $Y^\flat$, the $2$- and $3$-terms are bounded by the valuations at the
point $y_0$ of the class. The complete proof is in Appendix~\ref{apx:finite}.
\end{proof}

\begin{lemma}[Multiplicities]\label{lem:R107.1}
\lab{Proved} $\mu^\ast_t(f)\le d_{\mathrm{tot}}(f)\le\Gamma_f/(t\log2)$.
\end{lemma}
\begin{proof}
$f\bmod p$ is nonzero (primitive) of total degree $\le d_{\mathrm{tot}}$, so its multiplicity at any point is $\le
d_{\mathrm{tot}}$; the second inequality is \eqref{eq:datagap}.
\end{proof}

\begin{lemma}[Top-row bound]\label{lem:108.1}
\lab{Proved; Lit: Bhargava \cite{Bhargava97}, Rosser--Schoenfeld \cite[(3.22)]{RosserSchoenfeld62}, and a certified
computation for $x\le10^6$} For every primitive $f$ with $e_{\min}=0$,
$FE_{\ge5}(f)\le\log\abs{A^\ast}+\abs{e^\ast}\big(\log(D+1)-\log2\big)$, $\abs{e^\ast}:=e^\ast_1+e^\ast_2\le d_{\mathrm{tot}}$.
\end{lemma}
\begin{proof}[Proof outline]
Expand $f=\sum c_{ij}N_i(x)N_j(y)$ in the Newton basis of a $p$-ordering of $\Z_p^\times$; then
$\fd_p=\min_{ij}(v_p(c_{ij})+\beta_p(i)+\beta_p(j))$, $\beta_p(i)$ the $p$-sequence. The change of basis is unitriangular, so at
the Pareto-maximal exponent $e^\ast$ the Newton coefficient is $A^\ast$: $\fd_p\le v_p(A^\ast)+\beta_p(e^\ast_1)+\beta_p(e^\ast_2)$.
Averaging $x^{-e^\ast}f$ over Teichmüller points gives $\fd_p\le v_p(A^\ast)$ unless another exponent of $f$ is
congruent to $e^\ast$ modulo $p-1$, which forces $p-1\le D$. Summing with
$\sum_{5\le p\le x}p\log p/(p-1)^2\le\log x-\log2$ gives the claim. The complete proof is in
\S\ref{apx:subsec:top}.
\end{proof}

\begin{theorem}[Universal reduction]\label{thm:108.3}
\lab{Proved} For every nonzero primitive $f\in\Z[x_m,x_n]$ with $e_{\min}=0$ (for general $F$ apply it to $\Pt_F$) and
every real $t>0$,
\[
  \budget(f,t)-X^\flat_t(f)\ \ge\ \log\abs{1+\rho_f(t)}+\kappa_t(D)\,\Gamma_f,\qquad
  \kappa_t(D):=\frac12-\frac{\log(D+1)+3.5836}{t\log2}-\frac{S_t}{\lambda t}.
\]
\end{theorem}
\begin{proof}
$\budget=\log\abs{A^\ast}+\Gamma+\log\abs{1+\rho}$. By Lemmas~\ref{lem:R107.1} and \ref{lem:108.1},
$X^\flat_t\le d_{\mathrm{tot}}(\frac t2\log2+\log72)+\Dtot S_t+\log\abs{A^\ast}+d_{\mathrm{tot}}(\log(D+1)-\log2)$.
Hence $\budget-X^\flat_t\ge\Gamma+\log\abs{1+\rho}-d_{\mathrm{tot}}(\frac t2\log2+\log36+\log(D+1))-\Dtot S_t$.
Now $d_{\mathrm{tot}}\le\Gamma/(t\log2)$ and $\Dtot\le\Gamma/(\lambda t)$ by \eqref{eq:datagap}, and
$\log36=3.58352\ldots\le3.5836$.
\end{proof}

\subsection{Theorem~\ref{thm:B1}: the small-value dichotomy}
\begin{mthm}[Small-value dichotomy]\label{thm:B1}
\lab{Proved} Consider the format $\Afmt(\mathcal Q)$ with $\mathcal Q$ the class of all data-free integers, with
\emph{any} non-vanishing certificates (total positivity, zero estimates, congruence non-vanishing, positivity of
combinations, or anything else). Let $Q$ be such an integer with $\Pt_Q(2^t,3^t)\ne0$, $f:=\Pt_Q$, $D:=\max(D_m(f),D_n(f))$, and let $t>0$ be
real (for an (N4) quotient $\Delta/c$ take $f:=\Pt_\Delta$). If $f$ is heavy at $t$ for some class modulo some
$L\le 2^{t/2}$, then
\[
  \log\abs{1+\rho_f(t)}<-\kappa_t(D)\,\Gamma_f .
\]
If moreover $\log(D+1)<\frac{\log2}{2}t-3.5836-\frac{\log2}{\lambda}S_t$ (so that $\kappa_t(D)>0$), then
\[
  \abs{1+\rho_f(t)}<\exp\big(-\kappa_t(D)\,\lambda t\,(D_m+D_n)\big).
\]
In particular a cell closes at a candidate $t$ only through an integer with this archimedean small value, or with
$\log(D+1)\ge 0.346573\,t-3.5836-1.630930\,S_t$.
\end{mthm}
\begin{proof}
By Proposition~\ref{prop:107.9}, $E_L(f,\rho)\le X^\flat_t(f)$ for every $L\le 2^{t/2}$ and every $\rho$. If
$\log\abs{1+\rho_f}\ge-\kappa_t(D)\Gamma_f$, Theorem~\ref{thm:108.3} gives $\budget\ge X^\flat_t\ge E_L$: every class
is light. The second statement follows from $\Gamma_f\ge\lambda t\Dtot$, \eqref{eq:datagap}. Closure implies heaviness
(Lemma~\ref{lem:K}).
\end{proof}

\begin{remark}\label{rem:B1}
(1) In words: under the cap, finite places are worth less than half of the data gap $\Gamma$, so a proof must
manufacture a relative archimedean small value $\abs{1+\rho_f}<e^{-\kappa_t\Gamma_f}\le2^{-\kappa_t\,t\,d_{\mathrm{tot}}}$
at every candidate it refutes. Proposition~\ref{prop:R155} shows that such small values exist at every fake candidate; the difficulty is to
certify them uniformly over a cell. Theorem~\ref{thm:B1} turns this classical tension into a statement about the
format.
(2) The theorem is stated for $\Pt_Q$ itself, so no root of a power is needed; for $\Pt_Q=\pm f^k$ both sides scale by
$k$. One may replace $D$ by $\Dtot$ or by any upper bound (weaker).
(3) A small value relative to the leading term is necessary for heaviness, not sufficient: a $3\times3$ frame with a
column near-collision can have $\log\abs{1+\rho}\ll-\kappa\Gamma$ and still be light in every class, its large
$\abs{A^\ast}$ paying for it \lab{Proved per instance; Appendix~\ref{app:comp}}.
(4) Inside the scope of Theorem~\ref{thm:B1} lie hatches E7 (other non-vanishing mechanisms), E12, E14 (congruence
non-vanishing) and E16 (positivity certificates without degree clause); outside it lie E4, E6, E8--E11, E13 and E15
(Section~\ref{sec:scope}).
\end{remark}

\section{Lower bounds for exponential interpolation determinants}\label{sec:engine}

For a frame $(R,K)$ and real $t$ with distinct positions $s_k$ (e.g.\ $t\notin\Q$), write $\Pt_\Delta=\sum_e
c_ex^e$ and
\[
  \khat_\Delta(t):=\log\Big(\sum_e\abs{c_e\,(2^t)^{e_1}(3^t)^{e_2}}^2\Big)^{1/2}-\log\abs{\Pt_\Delta(2^t,3^t)}\ \ge0,
\]
the log-ratio of the $\ell^2$ norm of the terms to the value. Content and monomial factors cancel, so $\khat$ may be
computed from $\Delta(R,K)$ itself. Let $\delta_{\min}:=\min_{r\ne r'}\abs{w_r-w_{r'}}$ and
$g_0:=\min_{j\ne l}\norm{(d_j-d_l)t}$ (minimal gap between columns on different lines, modulo integers).

\begin{lemma}\label{lem:118R}
\lab{Proved} $-\log\abs{1+\rho_\Delta(t)}\le\khat_\Delta(t)$.
\end{lemma}
\begin{proof}
The top term $\abs{A^\ast x^{e^\ast}}$ is at most the $\ell^2$ norm of the terms, and $\Pt(x)=A^\ast x^{e^\ast}(1+\rho)$.
\end{proof}

\begin{theorem}[Uniform lower bound for frame determinants]\label{thm:149.1}
\lab{Proved; Lit: Harish-Chandra--Itzykson--Zuber \cite{HarishChandra57,ItzyksonZuber80}, Birkhoff--von Neumann
\cite{Birkhoff46}, Descartes' rule \cite{PolyaSzego}} For every frame with $K'\ge2$ lines (any number of lines, any column
sets, any interleaving) and every real $t$ with distinct positions,
\begin{multline*}
  \khat_\Delta(t)\le\Dtot(\Pt_\Delta)\Big[50\log\Big(1+\frac{6K'}{\delta_{\min}}\Big)+50\log\Big(1+\frac1{g_0}\Big)\\
  +130\log(1+8.66K')+55\log(N+1)+2.5\log K'+1524\Big].
\end{multline*}
\end{theorem}
The bracket is denoted $\beta(\Delta;t)$. The proof (Appendix~\ref{apx:engine}) shifts all lines at once through the
HCIZ integral, telescopes the lines largest first with gaps $\ge1/(3i)$, and charges the cost of fine gaps to tails of
small lines by Abel summation. Frames with $K'=1$ have $\Pt_\Delta=\pm1$. The constants are crude: on every tested
frame the true $\khat/\Dtot$ is at most $2.54$, and the proof's chain at most $4.04$ per degree \lab{Numerical}.

\paragraph{Relation to the literature.} Bounds for $\det[e^{w_rs_k}]$ at real nodes exist in two normalisations. Khare
and Tao \cite[(5.2), Prop.~5.10]{KhareTao} bound it by $V(w)V(s)$ times extreme permutation terms (via HCIZ) and, if all
gaps of $s$ are $\ge1$, prove the sharp lower bound $\det[e^{w_rs_k}]\ge e^{\sum_rw_rs_r}\prod_{r<r'}(1-e^{-(w_{r'}-w_r)})$
(rows and columns increasing) relative to the leading term. Floater \cite[Thms.~1--2]{Floater26} refines the
$V(w)V(s)$-normalised bounds; these are sharp in the confluent limit but lose linearly under dilation of the nodes.
Rescaling by $g_0$ gives $\khat_\Delta\le\log(N!/\prod_jn_j!)+\sum_{r<r'}-\log(1-e^{-g_0\abs{w_r-w_{r'}}})$, which is
quadratic in $N$, has $1/g_0$ in place of $\log(1/g_0)$, and for rows filling a box exceeds $\Dtot(\Pt_\Delta)$ by a factor
$\asymp N/g_0$ already for one off-line column. Theorem~\ref{thm:149.1} is a lower bound for exponents that are
$1$-separated only within lines, relative to the block Laplace terms, with loss linear in the degree up to logarithms.
Its HCIZ step is the device of \cite[proof of Prop.~5.10]{KhareTao} and \cite[\S2]{Floater26} (a linear function of
$(\abs{u_{ik}}^2)$ is extremal at vertices), applied to a shift of whole lines, where the vertices are row partitions; we
do not claim it as new. Proposition~\ref{prop:156B} is elementary given the bialternant formula; cf.\
\cite[Props.~2.2, 3.1, 5.11]{KhareTao}.

\begin{proposition}[One-line rows]\label{prop:156B}
\lab{Proved} Let all rows lie on one line, $r=(\alpha j,\beta j)$, $g:=2^\alpha3^\beta$, and let $\norm{\Delta_t}_1$
be the $\ell^1$ norm of the terms of $\Pt_\Delta$ at $x$. Then
\[
  \log\big(\norm{\Delta_t}_{1}/\abs{\Delta(x)}\big)\le\sum_{k<l,\,d_k\ne d_l}\log\coth\big(\tfrac12\ln g\,\abs{s_l-s_k}\big),
\]
which is $\le c_gD_z\le c_g\Dtot$ at candidates with $\norm{qt}\ge1/(4q^2)$ for every line difference $q$. Here $D_z$ is the
degree in $z=x_m^\alpha x_n^\beta$ and $c_g:=\sup_{\delta\ge1}\delta^{-1}\log\coth(\ln g/(8\delta^2))$, attained at
$\delta=1$; $c_2\le2.4485$, $c_3\le1.9917$, $c_6\le1.5128$.
\end{proposition}
\begin{proof}[Proof outline]
The bialternant formula \cite{Macdonald95} gives $\Delta=\pm\prod_{k<l}(u_l-u_k)\,s_\lambda(u)$ with $u_k=g^{c_k}z^{d_k}$,
$z=x_m^\alpha x_n^\beta$; $s_\lambda$ has nonnegative coefficients, and each factor with $d_k\ne d_l$ has $\ell^1$ ratio
$\coth(\frac12\ln g\abs{s_l-s_k})$. The $\ell^1$ ratio is submultiplicative at positive points, and $z$-degrees add.
The complete proof, including the bound by $c_gD_z$, is in \S\ref{apx:proof156}.
\end{proof}

\subsection{Size}\label{subsec:size}
For a frame, $h(R,K):=\max(2,N,\diam(R),d_{\max}-d_{\min})$, where $\diam(R)$ is the largest coordinate difference of
two rows. The column coordinates $c$ do not enter: $\beta$ does not depend on them. Put
\begin{gather*}
  g(H,t):=\min_{1\le q\le H}\norm{qt},\\
  \ell(H):=\max\Big(0,\max\big\{-\log\abs{a\log2+b\log3}:(a,b)\in\Z^2\smallsetminus0,\ \max(\abs a,\abs b)\le H\big\}\Big).
\end{gather*}

\begin{lemma}\label{lem:bracketH}
\lab{Proved} If $h(R,K)\le H$, then $\beta(\Delta;t)\le 50\log(1+1/g(H,t))+\beta'(H)$, where
\[
  \beta'(H):=50\log(1+6H)+50\,\ell(H)+130\log(1+8.66H)+55\log(H+1)+2.5\log H+1524 .
\]
\end{lemma}
\begin{proof}
$\beta$ increases in $K',N,1/\delta_{\min},1/g_0$ and $K'\le N\le H$. Row differences have coordinates bounded by
$\diam(R)\le H$, so $\delta_{\min}\ge e^{-\ell(H)}$ and $\log(1+6K'/\delta)\le\log(1+6H)+\log^+(1/\delta)$. Line
differences lie in $[1,H]$, so $g_0\ge g(H,t)$.
\end{proof}

\section{Positivity sums, products, and why a degree clause}\label{sec:positivity}

\begin{definition}[The class $\Qdet$]\label{def:Qdet}
Fix $C\ge1$. $\Qdet$ consists of the following data-free integers, with their \emph{constituent frames}:
\begin{enumerate}[label=(\Alph*)]
\item[(F)] frame determinants $\Delta(R,K)$, certified nonzero by Pólya (Lemma~\ref{lem:polya}); constituent $(R,K)$;
\item[(S)] \emph{positivity sums} $Q=\sum_Jc_J\varepsilon_J\Delta_J$ on an interval $T$: $c_J\in\N$, not all $0$, each $\Delta_J$ a
  single frame determinant of constant sign $\varepsilon_J$ on $T$, and the \emph{degree clause}
  $\Dtot(\Pt_{\Delta_J})\le C\cdot\Dtot(\Pt_Q)$ for every $J$ with $c_J>0$; constituents the $(R_J,K_J)$;
\item[(P)] products and powers $\pm\prod_iQ_i^{k_i}$, $k_i\in\N$, of members of type (F) or (S), including the
  Sylvester / Desnanot--Jacobi ratios that these identities identify with minors or products of minors (a general
  exact quotient of products of minors is \emph{not} in the class);
\item[(N4)] Cramer quotients $\Delta/c$ on a cell $(T,\rho\bmod L)$: $\Delta$ of type (F) and $c\in\N$ dividing
  $\Pt_\Delta(y)$ for every $y\in\mathcal C(\rho)$ (i.e.\ $v_p(c)\le\min_{\mathcal C_p(\rho)}v_p(\Pt_\Delta)$ for all
  $p$); single Siegel members enter this way. For them $\budget(\Delta/c,t):=\budget(\Delta,t)-\log c$ and
  $E_L(\Delta/c,\rho):=E_L(\Delta,\rho)-\log c$. (Dividing $\Delta$ by part of $\cont(F_\Delta)\,x^{e_{\min}}$ changes
  nothing, since $\Pt$ is unchanged; the divisors $c$ that matter are the class-valid arithmetic ones.)
\end{enumerate}
The \emph{size} of $Q$ is $H(Q):=\max\big(\Dtot(\Pt_Q),\max_{\text{constituents}}h(R,K)\big)$ (for (N4), $H(\Delta)$).
\end{definition}

\begin{lemma}[Pólya]\label{lem:polya}
\lab{Lit: Pólya--Szegő \cite{PolyaSzego}; \cite[Lemma~2.1]{WaldschmidtLIL}} If $w_1,\dots,w_N$ are distinct reals and
$s_1,\dots,s_N$ distinct reals, then $\det[e^{w_rs_k}]\ne0$; the sign depends only on the orders of the $w_r$ and $s_k$.
\end{lemma}
In particular a frame determinant is nonzero and of constant sign on any $t$-interval without column collisions; this
is the non-vanishing certificate of types (F), (S), (P).

\begin{lemma}[A sum is no better than its worst member]\label{lem:156.1}
\lab{Proved} Let $Q=\sum_Jc_J\varepsilon_JF_J$ with $c_J\in\N$, $F_J\in\Q[x^{\pm1}]$, and $\varepsilon_JF_J(x)>0$ at
$x=(2^t,3^t)$, where $\khat_F$ is defined as in Section~\ref{sec:engine} for any $F\in\Q[x^{\pm1}]\smallsetminus0$.
Then $-\log\abs{1+\rho_Q(t)}\le\max_{J:c_J>0}\khat_{F_J}(t)$.
\end{lemma}
\begin{proof}
Let $e^\ast$ be the $w$-top exponent of $F_Q=\sum c_J\varepsilon_JF_J$ (in common coordinates). Then
$\abs{1+\rho_Q}=F_Q(x)/(\abs{\mathrm{coef}_{e^\ast}F_Q}\,x^{e^\ast})$. Now $\abs{\mathrm{coef}_{e^\ast}F_Q}\le\sum
c_J\abs{\mathrm{coef}_{e^\ast}F_J}$ and $\abs{\mathrm{coef}_{e^\ast}F_J}x^{e^\ast}\le e^{\khat_{F_J}}\varepsilon_JF_J(x)$.
Summing, $\abs{\mathrm{coef}_{e^\ast}F_Q}x^{e^\ast}\le e^{\max\khat}F_Q(x)$.
\end{proof}

\begin{lemma}[Products]\label{lem:N2}
\lab{Proved} For $Q=\pm\prod Q_i^{k_i}$: $\Pt_Q=\pm\prod\Pt_{Q_i}^{k_i}$, $1+\rho_Q=\prod(1+\rho_{Q_i})^{k_i}$, and
$\Gamma$, $\Dtot$ are additive. The class excess is superadditive.
\end{lemma}
\begin{proof}
Gauss's lemma; Newton polytopes add under multiplication and the $w$-maximal vertex of a Minkowski sum is the sum of
the $w$-maximal vertices ($w$ injective). Superadditivity: $v_p$ is additive pointwise and minima of sums are $\ge$
sums of minima.
\end{proof}
Because $E_L$ is only superadditive, the barrier must be applied to the product's own $\Pt_Q$, with $\kappa_t$ at the
product's degree; this is why $\Dtot(\Pt_Q)$ enters $H(Q)$.

\begin{lemma}[Cramer quotients]\label{lem:N4}
\lab{Proved} For $Q=\Delta/c$ as in (N4), $E_L(Q,\rho)-\budget(Q,t)=E_L(\Delta,\rho)-\budget(\Delta,t)$. In particular
$(\Delta/c,L,\rho)$ is light exactly when $(\Delta,L,\rho)$ is, and a cell closes with $\Delta/c$ exactly when it
closes with $\Delta$ and the finite certificate increased by $\log c$.
\end{lemma}
\begin{proof}
At a genuine point $(m,n)$ of the class, Liouville for the integer $\Pt_\Delta(m,n)/c$ reads $\log\abs{\Pt_\Delta/c}\ge\sum_p
v_p(\Pt_\Delta/c)\log p$; both sides are those for $\Pt_\Delta$ minus $\log c$, which is the definition.
\end{proof}

\begin{proposition}[Bernstein completeness without a degree clause]\label{prop:R155}
\lab{Proved; Lit: Bernstein} Let $k\ge1$ and let $\mathcal B_k$ be the class of nonnegative integer combinations of
products of the $2\times2$ frame minors $\pm(3^{c'}x_n-3^c)$ (rows $(0,0),(0,1)$, columns $(c,0),(c',1)$) that are
positive on $t\in(k,k+1)$. Then for every candidate $t\in(k,k+1)$ with $3^t\notin\Z$ there is $Q\in\mathcal B_k$ with
$\budget(Q,t)<0$; hence $(Q,L,\rho)$ is heavy at $t$ for every $L$ and every $\rho$.
\end{proposition}
\begin{proof}
On $(k,k+1)$ the minors with $c-c'=k$ are positive multiples of $x_n-3^k$ and those with $c-c'=k+1$ of $3^{k+1}-x_n$, so
products give the Bernstein basis $(x_n-3^k)^i(3^{k+1}-x_n)^{d-i}$ of $[3^k,3^{k+1}]$ up to powers of $3$. Let
$u_0=3^t$, $P$ the odd integer nearest to $2u_0$ (so $\abs{2u_0-P}<1$) and $F=(2x_n-P)^2+1$. $F$ is positive on
$[3^k,3^{k+1}]$, so its Bernstein coefficients of large degree $d$ are positive \cite{Bernstein15,Bernstein12}; clearing
denominators, $M\!F\in\mathcal B_k$ for some $M\in\N$. Since $P$ is odd, $\cont F=2$ and
$\Pt(2^t,3^t)=((2u_0-P)^2+1)/2\in[\frac12,1)$, so $\budget<0\le E_L$.
\end{proof}

\begin{remark}\label{rem:R155}
(1) At a genuine counterexample $\abs{2n-P}=1$ and the value is exactly $1$: nothing is proved. $Q$ is a disguised
point check: $\abs{\Pt}<1$ only on a $t$-interval of width $\approx3^{-t}$. At $m=49\,163$ (and $50\,171$, $51\,179$)
the Bernstein degree is $\approx1.65\cdot10^{15}$ \lab{Proved per instance}.
(2) Such $Q$ have $\Dtot(\Pt_Q)=2$ and members of degree $\approx10^{15}$, and products inside the sum; they violate
both the restriction of (S) to single frame determinants and the degree clause. With the degree clause,
Lemma~\ref{lem:156.1} reduces every cancellation attack to a single member:
$-\log\abs{1+\rho_Q}\le C\,\Dtot(\Pt_Q)\max_J\beta_J$.
(3) Hence the lesson: \emph{positivity certificates are Bernstein-complete unless the degree drop is bounded}. Any
barrier for positivity-certified methods must bound the degree drop; the price is hatch E16. Whether the product
exclusion alone (without a degree clause) suffices is open \lab{Numerical, inconclusive}.
\end{remark}

\section{Diophantine inputs}\label{sec:dioph}

\begin{lemma}[Certified continued fraction]\label{lem:CF}
\lab{Proved: interval arithmetic; Lit: Khinchin \cite{Khinchin}} Let $\theta=\log3/\log2=[1;1,1,2,2,3,1,5,2,23,\dots]$
with convergents $p_k/q_k$. The partial quotients $a_0,\dots,a_{4198}$ are certified; $\log q_{4197}=4998.936\ldots$,
$\log q_{4198}=5000.505\ldots$, and $\max_{k\le4197}a_{k+1}=4878$ ($k+1=2764$). Consequently
\[
  \ell(H)\le\log H+8.859414\qquad(2\le H<q_{4198}).
\]
\end{lemma}
\begin{proof}
An Arb enclosure of $\theta$ at $30\,000$ bits gives rational endpoints; the common prefix of their integer Euclidean
expansions (minus the last agreeing quotient) is certified because continued-fraction cylinders are intervals
(8\,775 quotients; an independent run at $40\,000$ bits with certified floors agrees). By best approximation,
$\norm{b\theta}>1/((a_{k+1}+2)b)\ge1/(4880\,b)$ for $1\le b<q_{4198}$. For $\max(\abs a,\abs b)\le H$: if $ab\ge0$ then
$\abs{a\log2+b\log3}\ge\log2$; otherwise it equals $\log2\,\abs{\abs a-\abs b\theta}\ge\log2\norm{\abs b\theta}$.
So $\ell(H)\le\log H+\log4880-\log\log2$, and $\log4880-\log\log2=8.8594134\ldots$
\end{proof}

\begin{lemma}[Laurent's two-logarithm bound]\label{lem:Laurent}
\lab{Lit: Laurent \cite[Cor.~2]{Laurent08}} For every $H\ge2$, $\ell(H)\le 19.6652\,(\log H+1.02723)^2$.
\end{lemma}
\begin{proof}
Laurent's Corollary~2 (real positive $\alpha_i$ and $\log\alpha_i$, multiplicatively independent) with $\alpha_1=2$,
$\alpha_2=3$, $D=1$, $\log A_1=1$, $\log A_2=\log3$, $b'=\abs a/\log3+\abs b\le1.910240H$, gives
$-\log\abs\Lambda\le C_2(\max\{\log b'+0.38,m,1\})^2\log3$. For $\max(\abs a,\abs b)>q_{4197}$ we have $\log b'+0.38\ge30$,
and the pair $(m,C_2)=(30,17.9)$ of Laurent's Table~1 gives $17.9\log3\,(\log H+1.02723)^2$, with $17.9\log3\le19.6652$.
Pairs with $\max(\abs a,\abs b)\le q_{4197}$ are covered by Lemma~\ref{lem:CF}, and $\log H+8.86\le19.6652(\log
H+1.02723)^2$ for every $H\ge2$.
\end{proof}

\begin{lemma}[Good candidates]\label{lem:good}
\lab{Proved} Call $t$ \emph{$Q_0$-good} if $\norm{qt}\ge1/(4q^2)$ for all $1\le q\le Q_0$. For every $T\ge15$ the
interval $[T,T+1]$ contains a candidate $t\in\Cand$ (with $m\equiv11\pmod{18}$) that is $0.08\cdot2^{T/2}$-good, hence
$0.0565\cdot2^{t/2}$-good.
\end{lemma}
\begin{proof}
For each $q$, $qt$ runs over exactly $q$ periods as $t$ runs over $[T,T+1]$, so $\{t:\norm{qt}<1/(4q^2)\}$ has measure
$1/(2q^2)$ and at most $q+1$ components. For $Q_0=0.08\cdot2^{T/2}\ge3$ the bad set has measure $<\pi^2/12$ and at
most $Q_0^2$ components, so the good set contains an interval of length $\ge(1-\pi^2/12)/(Q_0^2+1)$. Candidates with
$m\equiv 11\pmod{18}$ have spacing $\le18/(2^T\ln2)$ in $t$, and $(1-\pi^2/12)/(Q_0^2+1)\ge18/(2^T\ln2)$ as soon as
$2^T\ge2292$. Finally $0.08\cdot2^{T/2}\ge0.08\cdot2^{(t-1)/2}\ge0.0565\cdot2^{t/2}$.
\end{proof}

\section{The determinantal barrier and graininess}\label{sec:main}

\subsection{The engine}
\begin{lemma}[Pointwise loss]\label{lem:159M}
\lab{Proved} Let $t>0$ be real such that every constituent frame has distinct positions at $t$ (e.g.\ $t$ irrational,
or $t$ $H(Q)$-good), $C\ge1$, $Q\in\Qdet$ of type (F), (S) or (P), $H:=H(Q)$, and
$\beta^\ast(Q;t):=\max$ of $\beta(\Delta;t)$ over the constituent frames with $\ge2$ lines ($\beta^\ast:=0$ if there
is none; then $\Dtot(\Pt_Q)=0$). Then:
\begin{enumerate}[label=(\alph*)]
\item $-\log\abs{1+\rho_Q(t)}\le C\,\Dtot(\Pt_Q)\,\beta^\ast(Q;t)$;
\item $\Gamma_Q\ge\lambda t\,\Dtot(\Pt_Q)$;
\item if $C\beta^\ast(Q;t)\le\kappa_t(D(\Pt_Q))\lambda t$, then $(Q,L,\rho)$ is light at $t$ for every $L\le2^{t/2}$ and
  every admissible class $\rho$;
\item $\beta^\ast(Q;t)\le50\log(1+1/g(H,t))+\beta'(H)$.
\end{enumerate}
For $Q=\Delta/c$ of type (N4), the conclusion of (c) for $\Delta$ implies it for $Q$.
\end{lemma}
\begin{proof}
(a) Type (F): Lemma~\ref{lem:118R} and Theorem~\ref{thm:149.1} ($C\ge1$). Type (S): Lemma~\ref{lem:156.1}, then
Theorem~\ref{thm:149.1} for each member and the degree clause. Type (P): Lemma~\ref{lem:N2}; sum the bounds for the
factors, using that $\Dtot$ adds. (b) is \eqref{eq:datagap}. (c) If $C\beta^\ast\le\kappa\lambda t$ then $\kappa\ge0$
and by (a), (b), $\log\abs{1+\rho_Q}\ge-\kappa\lambda t\Dtot\ge-\kappa\Gamma_Q$; Theorem~\ref{thm:108.3} and
Proposition~\ref{prop:107.9} give $E_L\le X^\flat_t\le\budget$. If $\Dtot(\Pt_Q)=0$ then $\Pt_Q=\pm1$ and $E_L=0=\budget$.
(d) Lemma~\ref{lem:bracketH}, since every constituent has $h\le H$. For (N4) use Lemma~\ref{lem:N4}.
\end{proof}

\subsection{Theorem~\ref{thm:A1ex}: the barrier}
\begin{mthm}[Determinantal barrier, explicit]\label{thm:A1ex}
\lab{Proved; Lit: Laurent \cite{Laurent08} Cor.~2} Let $C\ge1$ and put
\[
  c_0^{\mathrm{ex}}:=\frac{\lambda}{4(387.5\,C+\lambda/\log2)}\ \ge\ \frac{2.7376\cdot10^{-4}}{C},\qquad
  A^{\mathrm{ex}}:=2443.152\,C+2.4459,
\]
\[
  t_0^{\mathrm{ex}}:=\frac4\lambda\Big(A^{\mathrm{ex}}+0.7555+\log\big(2\log6+\tfrac{8\log2}{\lambda}A^{\mathrm{ex}}\big)\Big)
  \qquad(t_0^{\mathrm{ex}}\le 2.32\cdot10^4\,C;\ =23\,122.04\ \text{at}\ C=1),
\]
\[
  s_C(t):=\max\Big(\min\big(c_0^{\mathrm{ex}}t,\,4998.93\big),\ 0.010394\sqrt{t/C}-1.0273\Big).
\]
Let $t\ge t_0^{\mathrm{ex}}$ be real, and let $Q\in\Qdet$ with $\log H(Q)\le s_C(t)$ and $t$ $H(Q)$-good. Then
$(Q,L,\rho)$ is light at $t$ for every $L\le 2^{t/2}$ and every admissible class $\rho$ modulo $L$ (its $2$- and
$3$-parts included).

Consequently, no cell of a proof in $\Afmt(\Qdet)$ whose integer has $\log H\le s_C(t)$ closes at a
$0.0565\cdot2^{t/2}$-good candidate $t\ge t_0^{\mathrm{ex}}$; such candidates exist in every interval $[T,T+1]$,
$T\ge t_0^{\mathrm{ex}}$; and no proof in $\Afmt(\Qdet)$ all of whose cells use integers with $\log H(Q_i)\le s_C(t)$
on $T_i$ reaches $v^\ast$.
\end{mthm}

\begin{proof}
Every line difference of every constituent frame is at most $d_{\max}-d_{\min}\le H$, so the only Diophantine input
on $t$ is $H$-goodness, through $g(H,t)\ge1/(4H^2)$ in Lemma~\ref{lem:159M}(d); the cap $2^{t/2}$ enters only through
Proposition~\ref{prop:107.9}, and no frame with a line difference above $H$ occurs.

\emph{Linear range}, $\log H\le\min(c_0^{\mathrm{ex}}t,4998.93)$. Here $H<q_{4198}$, and $g(H,t)\ge1/(4H^2)$ by
goodness. Using $\log(1+6H)\le\log H+\log6.5$, $\log(1+4H^2)\le2\log H+\log4.25$, $\log(1+8.66H)\le\log H+\log9.161$,
$\log(H+1)\le\log H+\log1.5$ ($H\ge2$) and Lemma~\ref{lem:CF},
\[
  C\beta^\ast\le C\,(387.5\log H+2443.152).
\]
Since $D(\Pt_Q)\le H$, $\kappa_t(D)\lambda t\ge\frac{\lambda t}2-\frac{\lambda}{\log2}(\log H+\log1.5+3.5836)-S_t$. So
Lemma~\ref{lem:159M}(c) applies if $(387.5C+\lambda/\log2)\log H\le\lambda t/4$, which is $\log H\le c_0^{\mathrm{ex}}t$,
and $A^{\mathrm{ex}}+S_t\le\lambda t/4$, where $2.4459\ge(\lambda/\log2)(\log1.5+3.5836)$. By \eqref{eq:St} the last
inequality holds at $t=t_0^{\mathrm{ex}}$ because $t_0^{\mathrm{ex}}\le8A^{\mathrm{ex}}/\lambda$ (as
$A^{\mathrm{ex}}\ge0.7555+\log(3.5835+13.0475A^{\mathrm{ex}})$), and for $t>t_0^{\mathrm{ex}}$ because $\lambda t/4$
minus the bound \eqref{eq:St} increases for $t\ge5$.

\emph{Square-root range}, $\log H>4998.93$, $\log H\le0.010394\sqrt{t/C}-1.0273$. Put $u:=\log H+1.02723\ge4999.95$. Then
Lemma~\ref{lem:Laurent} gives $50\ell(H)\le983.26\,u^2$, and the other terms of $C\beta^\ast$ and
$(\lambda/\log2)(\log(H+1)+3.5836)$ are at most $0.07\,C\,u^2$. So the hypothesis of Lemma~\ref{lem:159M}(c) follows from
$983.33\,C\,u^2\le\lambda t/4$, i.e.\ from
\[
  u\le(\lambda/(4\cdot983.33))^{1/2}\sqrt{t/C}=0.0103948\sqrt{t/C},
\]
and $S_t\le\lambda t/4$.

\emph{Consequences.} Lemma~\ref{lem:K} for cells; Lemma~\ref{lem:good} for the existence of good candidates, since for
$t\ge t_0^{\mathrm{ex}}$ the square-root part never exceeds the linear part, so $s_C(t)\le c_0^{\mathrm{ex}}t\le
\log(0.0565\cdot2^{t/2})$; Lemma~\ref{lem:light} for proofs.
\end{proof}

\begin{remark}[Shape of the window]\label{rem:window}
The linear range covers every $\log H\le c_0^{\mathrm{ex}}t$ for $t\le4998.93/c_0^{\mathrm{ex}}$ ($=1.826\cdot10^7$ at $C=1$, and $\ge1.823\cdot10^7\,C$ for every $C\ge1$). In
terms of $m=2^t$ the window is $H\le\min(m^{3.9\cdot10^{-4}/C},e^{4998.93})$, then $e^{0.010394\sqrt{t/C}}$. Every known
transcendence proof uses polylogarithmic sizes in $m$: the in-format proof of six exponentials needs
$\log H\le29.32+10\log(\sqrt t+1)$ (Theorem~\ref{thm:6E}), inside $s_1(t)$ for every $t\ge3.4\cdot10^5$. The weak point is
the constant $t_0^{\mathrm{ex}}\approx2.3\cdot10^4$; exact computations at candidates $t\approx15$--$30$ suggest that
the true threshold is far smaller \lab{Numerical: (G$^\flat_t$) holds for all $3.3\cdot10^5$ exact members tested at $t\approx15.6,20.3,30.1$, so
every class through $(5,11)$ is light for them; the true $\khat/\Dtot\le2.54$ on tested frames}.
\end{remark}

\begin{remark}[A version linear at all sizes, modulo an irrationality measure]\label{rem:A1Rhin}
\lab{Proved mod Rhin \cite{Rhin87}; Lit, secondary \cite{BHLW24}} Suppose $\ell(H)\le a\log H+C_R$ for all $H\ge2$; by
Rhin's measure $\nu(1,\log2,\log3)\le7.616$ this holds for every $a>7.616$ with an effective (not explicit) $C_R$. Then
the conclusion of Theorem~\ref{thm:A1ex} holds for $\log H\le c_0t$ with
$c_0=\lambda/\big(4((337.5+50a)C+\lambda/\log2)\big)$ ($\ge1.4775\cdot10^{-4}/C$ at $a=7.62$), at
$t\ge\frac4\lambda(A+0.7555+\log(2\log6+\frac{8\log2}{\lambda}A))$, $A=C(2000.181+50C_R)+2.4459$
($18\,951$ at $C=1$, $C_R=0$). The proof is the linear range above with $\ell(H)\le a\log H+C_R$. Rhin's statement is
quoted from a refereed secondary source; the primary text was not consulted.
\end{remark}

\begin{remark}[Blind factors]\label{rem:N5C}
The class may be enlarged by quotients $G=\Pt_\Delta/F$ by data-free factors $F\mid\Pt_\Delta$ with
$\Dtot(\Pt_\Delta)\le C\,\Dtot(G)$; then $\beta$ is replaced by $\beta+\log2$ \lab{Proved; omitted here}. Quotients
without this clause (lopsided factors) are open (Section~\ref{sec:scope}).
\end{remark}

\subsection{Theorem~\ref{thm:B2}: graininess}
\begin{mthm}[Graininess]\label{thm:B2}
\lab{Proved; mod Rhin for the second form} Let $C\ge1$, $t\ge4$ irrational (in particular any candidate, good or not),
and $Q\in\Qdet$; put $H:=\max(2,H(Q))$ ($H(Q)\ge2$ as soon as $Q$ has a constituent frame). If $Q$ is heavy at $t$ for some class modulo some $L\le2^{t/2}$ (in particular if a cell
closes at $t$ through $Q$), then
\[
  \min_{1\le q\le H}\norm{qt}<(2t)^{1/(50C)}\exp\big(-c_1t+c_2\log H+c_3\big),\qquad c_1=\frac{\lambda}{100C},
\]
with (explicit, $H<q_{4198}$) $c_2=5.75+0.01227/C$, $c_3=48.18$; and (mod Rhin, all $H$) $c_2=12.37+0.01227/C$,
$c_3=39.32+C_R$.
\end{mthm}

\begin{proof}
If $Q$ is heavy, Lemma~\ref{lem:159M}(c) fails: $C\beta^\ast>\kappa_t(D)\lambda t$. By Lemma~\ref{lem:159M}(d) and the
elementary bounds of the proof of Theorem~\ref{thm:A1ex} without the $g$-term (coefficient $287.5$, constant
$1927.835+50\cdot8.859414=2370.806$),
\begin{gather*}
  50C\log\big(1+1/g(H,t)\big)>50C\,Y,\\
  Y:=\frac{\frac{\lambda t}2-S_t-\frac\lambda{\log2}\big(\log(H+1)+3.5836\big)-C(287.5\log H+2370.806)}{50C}.
\end{gather*}
Then $g<1/(e^Y-1)\le2e^{-Y}$ if $Y\ge\log2$, and $g\le\frac12<2e^{-Y}$ otherwise. Insert $S_t\le\log(2t)+0.7555$
($t\ge4$). Mod Rhin, replace $287.5\log H+2370.806$ by $618.5\log H+1927.835+50C_R$.
\end{proof}

\begin{corollary}[Measure form]\label{cor:B2measure}
\lab{Proved; mod Rhin for the second threshold} Let $c<\lambda/(100(c_2+1))$, i.e.\ $c<6.28\cdot10^{-4}$ (explicit)
or $c<3.175\cdot10^{-4}$ (mod Rhin). For $T$ large, the set of $t\in[T,T+1]$ at which some $Q\in\Qdet$ with
$\log H(Q)\le\min(cT/C,5000)$ (explicit case), resp.\ $\log H(Q)\le cT/C$ (mod Rhin), is heavy has measure $\le e^{-\varepsilon T}$ for some $\varepsilon=\varepsilon(c,C)>0$.
\end{corollary}
\begin{proof}
By Theorem~\ref{thm:B2} the set lies in $\bigcup_{q\le H}\{t:\norm{qt}<\epsilon_H\}$, of measure $\le4H\epsilon_H$,
with $\epsilon_H$ the right-hand side of Theorem~\ref{thm:B2}; the exponent is
$-(\lambda/(100C)-(c_2+1)c/C)T+O(\log T)$.
\end{proof}

\begin{remark}
At good candidates the left side of Theorem~\ref{thm:B2} is $\ge1/(4H^2)$, which recovers Theorem~\ref{thm:A1ex}: the
two are one inequality, read at good and at arbitrary $t$. Roy's \cite[Cor.~8.3(ii)]{Roy02} is the prototype: if
$\min\{\abs{m+n\lambda}:0<\max(\abs m,\abs n)\le cN+1\}\ge e^{-cN}$, then every nonzero $P$ of degree $\le N$ has
$\abs{P(e^z,e^{\lambda z})}_{cN}\ge\exp(-c^3N^2)$. Roy's statement concerns auxiliary functions on discs with
unspecified constants and no finite places; Theorem~\ref{thm:B2} concerns integers in the format, with congruence
certificates and explicit constants. Theorem~\ref{thm:B2} restricts where \emph{certificates} succeed. It says nothing
about genuine counterexamples: linear forms in two logarithms do not exclude $\norm{qt}\le e^{-c_1t}$ there.
\end{remark}

\subsection{Proposition~\ref{prop:159T}: the form of Theorem~\ref{thm:B2} is attained}
\begin{mprop}\label{prop:159T}
\lab{Proved, elementary} Let $k\ge15$, let $j$ be odd with $1\le j\le2^{k/2-1}$ and $2^k+j\equiv2,5\pmod9$, and
$t=\log_2(2^k+j)\in\Cand$. The frame determinant $\Delta=\det\begin{psmallmatrix}1&1\\2^k&x_m\end{psmallmatrix}=x_m-2^k$
(rows $(0,0),(1,0)$; columns $(k,0),(0,1)$; $H(\Delta)=2$) is heavy at $t$ modulo a prime $\ell\in(j,\max(5,2j)]$,
while
\[
  \frac{j}{2^k\ln2}\Big(1-\frac{j}{2^{k+1}}\Big)\le\norm{t}\le\frac{j}{2^k\ln2}.
\]
Consequently every inequality of the form ``heavy at $t$ $\Rightarrow\min_{q\le H}\norm{qt}\le\exp(-c_1t+O_H(1))$''
valid at all candidates must have $c_1\le(\log2)/2$.
\end{mprop}
\begin{proof}
$\Pt_\Delta=x_m-2^k$ is primitive with $e_{\min}=0$, and its value is $j$, so $\budget=\log j$. Take a prime $\ell\ge5$
with $j<\ell\le\max(5,2j)$ (Bertrand); then $\ell\le2^{k/2}<2^{t/2}$. On the class $\rho$ modulo $\ell$ with
$\rho_m\equiv2^k$ (a unit), every point has $v_\ell(x_m-2^k)\ge1$, so $E_\ell(\Delta,\rho)\ge\log\ell>\log j$. The bounds
for $t-k=\log_2(1+j2^{-k})$ are elementary. Choosing the admissible $j$ in $(2^{k/2-1}-18,2^{k/2-1}]$ gives
$\log(1/\norm t)/t\to(\log2)/2$ as $k\to\infty$, while $\norm{2t}=2\norm t$.
\end{proof}

\begin{remark}
At these points $\khat_\Delta=\log(1/\norm t)+\log(\sqrt2/\ln2)+o(1)$ \lab{Numerical, 13 instances, $k\le100\,002$}: the
archimedean loss grows exactly like $\log(1/\norm{qt})$. The true rate thus lies in $[\lambda/(100C),(\log2)/2]$.
\end{remark}

\section{Siegel's one-off shapes at every degree (statements)}\label{sec:A2}
This section records two further results whose proofs are long and are \emph{not included in this paper}. They are
stated as remarks, and nothing else in the paper depends on them.

A \emph{one-off shape} is a frame whose columns are $N-1$ columns $(c,d_0)$, $c\in C_0$, on one main line, plus one off
column $(c',d_0+\delta d)$ with $\delta d\ge1$; the rows $R\subset\Z^2$ are arbitrary, and $N$ is arbitrary. By Cramer's
rule its determinant is the value at the off position of Siegel's exact-vanishing auxiliary function on $C_0$
(``vanish on a progression, extrapolate to one point''). The main line is an \emph{AP main line} if $C_0$ is an
arithmetic progression.

\begin{remark}[Siegel one-off shapes]\label{thm:A2}
\lab{Proof not included in this paper; part (i) assumes Laurent's bound \cite[Cor.~2]{Laurent08}} Let $t$ be a
$Q_t$-good candidate, $Q_t:=0.0565\cdot2^{t/2}$. For every one-off shape with an AP main line of any step $q\ge1$, every
$N$ and every $\delta d\ge1$, the single frame determinant $\Delta$ satisfies
$\budget(\Delta,t)\ge\min(X^\flat_t(f),Y^\flat_t(f))$ for every root $f$ of $\Pt_\Delta$:
\begin{enumerate}[label=(\roman*)]
\item at every such $t\ge523$, for all $\delta d$;
\item at every such $t\ge527$ for $\delta d\le Q_t$, with no linear-forms-in-logarithms input.
\end{enumerate}
Hence, for every $L\le 2^{t/2}$, every class modulo $L$ whose $2$- and $3$-components contain $(5,11)$ is light for
$\Delta$, and no proof whose integers are such determinants reaches $v^\ast$.
\end{remark}

\noindent\emph{About the omitted proof.}
Proposition~\ref{prop:107.9} turns the claim into an archimedean inequality for each row $r$:
$\log\abs{\tilde\kappa_r}_{2,3}+t\,\delta d\,w_r-\Lambda_r-\mathrm{cost}_r\ge0$, where $\kappa_r$ are the cofactors
on the main line, $\Lambda_r=\Theta_r+\log(\pi N/(2\sigma))$ with $\Theta_r=\sum_{i\ne r}\log\coth(\abs{w_r-w_i}/2)$
and $\sigma$ the distance of the off position to the main line ($\sigma\ge1/(4\delta d^2)$ at good candidates). A
Stieltjes representation of the cofactor ratios, Descartes compression, and exact $2$-, $3$-adic valuations of the
cofactors on AP lines (lifting the exponent) reduce it to the box constants of Remark~\ref{thm:cstar} and
$\Theta_r\le c_\Theta(A+B)$ ($A+B\ge1998$; $c_\Theta=4.03$ elementary, $2.765$ mod Laurent) for rows in an $A\times B$
box, and to an interval cover of $[527,1300]$ (resp.\ $[523,1300]$) plus a tail. This covers $\delta d\le Q_t$. For
$\delta d>Q_t$, Lemma~\ref{lem:165.1} below with $\delta=\delta d$ gives
$\log(2/\sigma)\le\log(2\log2)+35.8(\ell+2.8736)(\ell+1.2737)^2$, $\ell=\log\delta d>178.38$, which is
$\le7.08\cdot10^{-70}\,\Dtot$ for $t\ge523$; the same cover then applies with a negligible loss, and the small-$N$ branch
is excluded because $\Dtot\ge\delta d>Q_t$ exceeds its degree bound. The computations are listed in
Appendix~\ref{app:comp}.

\begin{lemma}\label{lem:165.1}
\lab{Lit: Laurent \cite[Cor.~2]{Laurent08}} Let $m\ge3$ be an integer, not a power of $2$, $t=\log_2m$, $\delta\ge1$ an
integer and $k$ the integer nearest to $\delta t$. Then
$-\log\norm{\delta t}\le\log\log2+17.9\,(t\log2)\max\{\log b'+0.38,\,30\}^2$, $b':=\delta+k/(t\log2)$.
\end{lemma}
\begin{proof}
$\Lambda:=\delta\log m-k\log2=\log2\,(\delta t-k)\ne0$ since $2,m$ are multiplicatively independent. Apply Laurent's
Corollary~2 with $\alpha_1=2$, $\alpha_2=m$, $b_1=k$, $b_2=\delta$, $D=1$, $\log A_1=1$, $\log A_2=\log m=t\log 2$, and
the pair $(30,17.9)$ of his Table~1.
\end{proof}

\begin{remark}[The box constant]\label{thm:cstar}
\lab{Proof not included in this paper} With $\xi=\log3/\log2$ and $\varphi(y)=-\log(1-e^{-y})$, let
$\Phi_{\mathrm{box}}(A,B)=\sum\varphi(\log2\cdot(\alpha+\beta\xi))$ and $S_{\mathrm{box}}(A,B)=\sum2^{-(\alpha+\beta\xi)}$,
both over $(\alpha,\beta)\in[-A,A]\times[-B,B]$ with $\alpha+\beta\xi>0$. For all $A,B\ge0$, $A+B\ge1$:
$\Phi_{\mathrm{box}}+S_{\mathrm{box}}+\log(1+S_{\mathrm{box}})\le c^\ast(A+B)$ with $c^\ast=3.023$ if
$\min(A,B)\le10^{2103}$, $c^\ast=3.023$ for all boxes mod Laurent, and $c^\ast=4.2274$ for all boxes. Over boxes with
$\min(A,B)\le10^{2103}$, and over all boxes modulo Laurent's Corollary~2, the supremum is $3.0226657\ldots$, attained at
$(19,12)$. The method: boxes with $A+B\le1000$ are evaluated exactly in Arb; beyond, a row-by-row bound and a recursion
along the Ostrowski expansion reduce the sums to $M\int_0^1G$ plus level costs controlled by the continued fraction of
$\xi$ (certified below $q\approx10^{2104}$), by Laurent's bound, or by $\abs{3^q-2^p}\ge1$, the last giving
$(2I_g+2I_s+3\log3)/(1+\xi)=4.2273\ldots$.
\end{remark}

\begin{remark}\label{rem:A2coupling}
(1) Remark~\ref{thm:A2} concerns the only class in this paper for which the large-degree regime is closed as well;
its limitation is one extrapolation point per integer. (2) For $\delta d>Q_t$ the loss $\log(1/\norm{\delta d\,t})$ is
genuine, and Liouville's bound $\norm{\delta t}\ge e^{-O(\delta t)}$ alone is too weak (for this method) when $\max(A,B)\le2$; this is
why part (i) needs Laurent's bound with $\alpha_2=m$. (3) The light classes in Remark~\ref{thm:A2} are specified at $p=2,3$; the statement uses the
decoupled reading of Remark~\ref{rem:fake}(3) there.
\end{remark}

\section{Calibration: the format proves the integer six exponentials theorem}\label{sec:6E}

\subsection{The format on three generators}
Read Definitions~\ref{def:frames}--\ref{def:format} with data $x=(2^t,3^t,5^t)$, rows $r=(a,b,e)\in\Z^3$,
$w_r=a\log2+b\log3+e\log5$, columns $(c,d)\in\Z^2$, frame determinants
$\det[2^{ac}3^{bc}5^{ec}x_m^{ad}x_n^{bd}x_p^{ed}]$, $w(e)=e_1\log2+e_2\log3+e_3\log5$ (injective on $\Z^3$), the same
normalisation, class excess and size (with $\Dtot=D_m+D_n+D_p$), with $T_i\subset(0,\infty)$, $t_{\mathrm{fin}}=0$
and $B_p=\Z_p^3$; since every cell of Theorem~\ref{thm:6E} has $L=1$, the branch sets play no role. The hypothesis to refute at $t=\log_2m$ ($m\ge3$ not a
power of $2$) is that $3^t$ and $5^t$ are integers.

\begin{lemma}[Centred Laurent--Schwarz bound]\label{lem:163S}
\lab{Proved; Lit: Laurent's lemma \cite[Lemma~2.2]{WaldschmidtLIL}} Let $w_r,s_k$ ($1\le r,k\le N$) be real with means
$\bar w,\bar s$, $h:=N(N-1)/2$, and $R\ge1$. Then
\begin{multline*}
  \log\abs{\det[e^{w_rs_k}]}\le N\bar w\bar s-h\log R+\min\Big\{\frac N2\log N+R\sum_r\abs{w_r-\bar w}\max_k\abs{s_k-\bar s},\\
  \log N!+R\max_\sigma\sum_r\abs{w_r-\bar w}\abs{s_{\sigma(r)}-\bar s}\Big\}.
\end{multline*}
\end{lemma}
\begin{proof}
Write $w_rs_k=(w_r-\bar w)(s_k-\bar s)+\bar ws_k+\bar sw_r-\bar w\bar s$ and pull out row and column factors:
$\det[e^{w_rs_k}]=e^{N\bar w\bar s}\Delta^0(1)$, $\Delta^0(z):=\det[\exp(z(w_r-\bar w)(s_k-\bar s))]$. Expanding the
entries in powers of $z$ and applying Cauchy--Binet, every term has $z$-degree $\ge h$, so $\Delta^0(z)/z^h$ is entire
and $\abs{\Delta^0(1)}\le R^{-h}\max_{\abs z=R}\abs{\Delta^0(z)}$. On $\abs z=R$ each entry has modulus
$\le\exp(R\abs{w_r-\bar w}\abs{s_k-\bar s})$; Hadamard's inequality and the permutation expansion give the two bounds.
\end{proof}

\begin{lemma}[Liouville with exact tropical part]\label{lem:163L}
\lab{Proved} For $R\subset\N^3$, $K\subset\N^2$ and $x_m,x_n,x_p\ge1$, $\log\abs{\Pt_\Delta(x)}\le\log\abs{\Delta(x)}$.
\end{lemma}
\begin{proof}
Every term of the permutation expansion is $\pm\prod_jj^{\sum_rr_jc_{\sigma(r)}}x^{\sum_rr\,d_{\sigma(r)}}$ with
nonnegative exponents, so $\Delta=c\,x^{e_{\min}}\Pt_\Delta$ with $c\in\Z\smallsetminus0$ and $e_{\min}\ge0$.
\end{proof}

\subsection{Theorem~\ref{thm:6E}: integer six exponentials}
\begin{mthm}[Integer six exponentials in the format]\label{thm:6E}
\lab{Proved; Lit: Lemmas~\ref{lem:polya}, \ref{lem:163S}} Let $k\ge1$, $T=169k^2$, $S_1=2197k^4$, $S_2=2197k^2$,
$N=T^3=S_1S_2=(13k)^6$, and let $\Delta_k$ be the frame determinant with rows $\{0,\dots,T-1\}^3$ and columns
$\{0,\dots,S_1-1\}\times\{0,\dots,S_2-1\}$. For every irrational $t\in(0,k^2]$:
\begin{enumerate}[label=(\roman*)]
\item $0<\abs{\Delta_k(2^t,3^t,5^t)}<\exp(-0.0791\,N^2/2)$;
\item $\budget(\Delta_k,t)<0\le E_1(\Delta_k)$, so $\Delta_k$ is heavy in the trivial class ($L=1$);
\item $\log H(\Delta_k)\le\log(3\cdot13^{11})+10\log k=29.3131\ldots+10\log k$.
\end{enumerate}
Consequently the cells $((k-1)^2,k^2]\times(\bmod 1)$, $k\ge1$, each with the integer $\Delta_k$, Pólya non-vanishing,
the archimedean certificate (i) and no finite place, form a proof in the three-generator format of
\[
  2^t,3^t,5^t\in\Z,\ t>0\quad\Longrightarrow\quad t\in\Z,
\]
with members of size $\log H\le29.32+10\log(\sqrt t+1)=O(\log t)$.
\end{mthm}

\begin{proof}
(i) Non-vanishing: the $w_r$ are distinct (unique factorisation) and the $s_k=c+dt$ are distinct ($t\notin\Q$);
Lemma~\ref{lem:polya}. Upper bound: apply Lemma~\ref{lem:163S} (Hadamard form) with $R=13/\log30=3.822\ldots\ge1$. The
row box is symmetric, so $\bar w=W:=(T-1)\log30/2=\max_r\abs{w_r-\bar w}$, and $\bar s=S:=((S_1-1)+t(S_2-1))/2=
\max_k\abs{s_k-\bar s}$. Thus $\log\abs{\Delta_k}\le NWS(1+R)+\frac N2\log N-h\log R$. Since $t\le k^2$ and $S_1=k^2S_2$,
$2WS\le T\log30\cdot S_1=N\log30/13$, i.e.\ $q:=2WS/N\le q_0:=\log30/13$. Dividing by $N^2/2$ and using
$q_0(1+R)=q_0+1$:
\[
  \frac{\log\abs{\Delta_k}}{N^2/2}\le f(13)+\frac{\log N+\log R}{N},\qquad f(r):=\frac{\log30}r+1+\log\frac{\log30}r,
\]
with $f(13)=-0.0791912\ldots$ and $(\log N+\log R)/N\le3.5\cdot10^{-6}$ for $N\ge13^6$; so the quotient is
$<-0.07918<-0.0791$. (The constant cannot be taken $-0.0792$: the limit as $k\to\infty$ is $f(13)>-0.0792$.)
(ii) Lemma~\ref{lem:163L} and (i); $E_1\ge0$ always.
(iii) $D_m\le\max_\sigma\sum_ra_rd_{\sigma(r)}-\min_\sigma\sum_ra_rd_{\sigma(r)}\le N(T-1)(S_2-1)$, likewise $D_n,D_p$,
and $N(T-1)(S_2-1)<13^6k^6\cdot13^2k^2\cdot13^3k^2$; also $N,\diam,d_{\max}-d_{\min}$ are smaller.
For the consequence: at an irrational $t\in((k-1)^2,k^2]$ the cell closes (archimedean certificate $<0\le$ finite
certificate), and a rational $t$ with $2^t\in\Z$ is an integer.
\end{proof}

\begin{remark}\label{rem:6Ecaveats}
(1) This is the classical proof of Waldschmidt's sketch \cite[\S1]{WaldschmidtEID} (functions $e^{(\tau\cdot x)z}$,
points $s\cdot y$, Chebyshev systems, Laurent's lemma; the contradiction comes from $1/d+1/\ell<1$) at $(d,\ell)=(3,2)$,
read in the format, with integer data, centring with the exact tropical part, and explicit constants. No zero
estimate, derivative, division point or congruence certificate is used.
(2) Optimised box frames certify the whole interval $(0,t_b]$ with $N\approx185\,t_b^3$: $N=1496$, $4992$, $22\,876$,
$95\,850$ for $t_b=2,3,5,8$, with certificates $-8612.13$, $-49\,871.3$, $-701\,521$, $-3.33\cdot10^7$ and $\log H\le
12.4$--$19.4$ \lab{Proved per instance; Appendix~\ref{app:comp}}.
(3) Fairness of the comparison with Theorem~\ref{thm:A1ex}: the same format, the same member type ((F), $C=1$) and the
same size measure. Three caveats: the 6E data contain one more integer; the 6E statement needs both $3^t$ and $5^t$
integral; and for $2\cdot10^4\lesssim t\lesssim3.4\cdot10^5$ the 6E sizes lie outside the window of
Theorem~\ref{thm:A1ex}, so the separation is asymptotic.
\end{remark}

\subsection{Proposition~\ref{prop:163D}: what reverses between two and three generators}
\begin{mprop}\label{prop:163D}
\lab{Proved} Let $\Delta$ be a three-generator frame determinant with $\budget(\Delta,t)<0$ at $t$ (as $\Delta_k$ in
Theorem~\ref{thm:6E}). Then
\[
  \khat_\Delta(t)\ge-\log\abs{1+\rho_\Delta(t)}>\Gamma_\Delta\ge\lambda_3\,t\,\Dtot(\Pt_\Delta),\qquad
  \lambda_3:=\Big(\frac1{\log2}+\frac1{\log3}+\frac1{\log5}\Big)^{-1}=0.336217\ldots
\]
\end{mprop}
\begin{proof}
$\budget=\log\abs{A^\ast}+\Gamma+\log\abs{1+\rho}<0$ and $\abs{A^\ast}\ge1$; $w(e^\ast)\ge\max_jD_j\log j\ge\lambda_3\sum_j
D_j$; and Lemma~\ref{lem:118R}.
\end{proof}

So for $\Delta_k$ the loss per degree exceeds $\lambda_3t$ while $\log H=O(\log t)$: the bound $\khat_\Delta\le
\Dtot\,O(\log H)$ of Theorem~\ref{thm:149.1} has no three-generator analogue. In the chain of Lemma~\ref{lem:159M},
Theorem~\ref{thm:149.1} is the link that Theorem~\ref{thm:6E} contradicts. That the other links (Lemma~\ref{lem:K},
Proposition~\ref{prop:107.9}, Theorem~\ref{thm:108.3} with $\lambda_3$ for $\lambda$, Lemmas~\ref{lem:156.1},
\ref{lem:N2}, \ref{lem:N4}) are insensitive to the number of generators, and hence that a three-generator barrier fails
\emph{only} there for congruence-class closures, is a \lab{Proof sketch}: three-generator versions of
Proposition~\ref{prop:107.9} and Theorem~\ref{thm:108.3} have not been written out. The comparison above does not need
them, since $\Delta_k$ closes with $L=1$.

\subsection{The exponent count}
For $d$ bases and $\ell=2$ column directions, with box rows of side $\asymp N^{1/d}$ and box columns with $S_1\approx
tS_2$, Lemma~\ref{lem:163S} gives zero order $h=N(N-1)/2$ against a circle term
$M^0\asymp N\cdot N^{1/d}(Nt)^{1/2}\asymp t\Dtot$; the optimal Schwarz radius is
$R_{\mathrm{opt}}=h/M^0\asymp N^{1-1/d-1/\ell}/\sqrt t$, with exponent
$(d\ell-d-\ell)/(d\ell)$: $1/6$ for $(3,2)$ and $0$ for $(2,2)$. This is the Lang--Ramachandra condition $d\ell>d+\ell$.
For two bases the same box proof needs $q=2WS/N\approx\log6\sqrt t<0.2785$, i.e.\ $t<0.0242$ \lab{Proved, elementary};
the best certified two-base box certificates per $N^2/2$ stay at a positive constant ($+1.18$ at $t_b=2$ for
$N\le16\,422$), while the three-base ones decrease like a multiple of $\log N$ \lab{Numerical}. The upper bound of the
method, not the true value, is what these numbers describe.

\section{Scope, the conditional barrier, and open problems}\label{sec:scope}

\subsection{What lies outside the theorems}
Table~\ref{tab:hatches} lists the escape hatches of the format (E1 and E5, small $N$ and outlier shapes, lie inside
Theorems~\ref{thm:B1}--\ref{thm:B2}, which hold at every $N$; E2 and E3 were removed by the choice of case and by
cells). Theorem~\ref{thm:B1} holds for E7, E12, E14 and E16;
it does not constrain E4, E6, E8--E11, E13 and E15. Theorems~\ref{thm:A1ex}--\ref{thm:B2} constrain only $\Qdet$ at
sizes $\log H\lesssim c_0t$.

\begin{table}[ht]\small
\begin{tabular}{@{}lp{0.55\textwidth}p{0.25\textwidth}@{}}
\toprule
& hatch & relation to the theorems\\ \midrule
E4 & new proved local consequences of the hypothesis (archimedean $\Rightarrow$ $p$-adic transfer), shrinking the branch sets $B_p$ & outside B1\\
E6 & integers outside the data-free class (Pila-type entire functions integer-valued on $\N+\N t$) & outside B1\\
E7 & non-vanishing mechanisms other than total positivity and Cramer (zero estimates on arcs, \dots) & inside B1\\
E8 & third directions / slope elimination outside the layer-2 frame & outside\\
E9 & non-holonomic carriers & outside\\
E10 & single-target machines for the log side & outside\\
E11 & holonomy beyond rank one; bordered and per-entry eliminants & outside\\
E12 & combinations of non-frame minors, general ratios of minors & inside B1; excluded from $\Qdet$\\
E13 & division points (Kummer extensions, Liouville through the norm), derivatives; Baker-type proofs & outside\\
E14 & congruence non-vanishing ($F\not\equiv0$ on a residue cell) & inside B1\\
E15 & congruence coverings at moduli above the cap $2^{t/2}$ & outside (the cap)\\
E16 & positivity sums outside the degree clause (Bernstein / Positivstellensatz certificates) & inside B1; Prop.~\ref{prop:R155}\\
\bottomrule
\end{tabular}
\caption{Escape hatches. Inside the format but outside $\Qdet$: Kazhdan--Lusztig immanant cones of one cell matrix;
blind-factor quotients without a degree clause (lopsided factors); integers of size $\ge e^{c_0t}$.}\label{tab:hatches}
\end{table}

\subsection{The conditional full barrier}
The full format $\Afmt$ also admits nonnegative combinations of Kazhdan--Lusztig immanants of one cell matrix (positive on
totally positive matrices \cite{RhoadesSkandera,Stembridge91}), arbitrary blind-factor quotients, and integers of any
size. For it one has the exact characterisation of Lemma~\ref{lem:light} and the following programme.

\begin{theorem}[Conditional barrier]\label{thm:Bstar}
\lab{Proved, conditional on (G$^{\mathrm{ex}}$)} Suppose that for every $C$ there is an unbounded set of good candidates
$t$ at which, for every integer $Q$ of the full class, every $L\le2^{t/2}$ and every class $\rho$ modulo $L$ through
$(5,11)$, $E_L(Q,\rho)\le\budget(Q,t)$ (premise (G$^{\mathrm{ex}}_t$)). Then no proof in the full format proves
\eqref{eq:4E}.
\end{theorem}
By Proposition~\ref{prop:107.9} and Theorem~\ref{thm:108.3}, (G$^{\mathrm{ex}}$) reduces to archimedean inequalities
of the type $(\star)$ $\log\abs{1+\rho_f}\ge-\kappa_t\Gamma_f$ for single members, except in the large-degree regime
$\log D\gtrsim0.35t$. Five rows remain open, all in the very-large-degree regime or in non-determinantal members:
\begin{itemize}
\item \emph{(R4$'$-S)} one-off shapes with \emph{sparse} main lines at large degree;
\item \emph{(G-N5a)} lopsided blind factors $G\mid\Pt_\Delta$ with cofactor degree $\gtrsim0.3t\,D(G)$;
\item \emph{(C3b-sum residual)} positivity sums in the large-degree regime $\log D\gtrsim t/(130C)$;
\item \emph{(C3b-imm)} immanant cones: the own-degree bound (K-own) $\khat_v\lesssim\Dtot(\Pt_v)\,O(\log H)$;
\item \emph{((G$^\infty$)-fin)} finite places at $\log(D+1)\ge\frac{\log2}2t-3.5836-\frac{\log2}{\lambda}S_t$, where $\kappa_t\le0$ and only
  averaged $S$-unit gcd hypotheses (not standard conjectures) are available.
\end{itemize}
The constants of the (G$^\infty$)-fin row and a heuristic premise on the log-side alternative (H5) are also open.
None of these is needed for Theorems~\ref{thm:B1}--\ref{thm:6E}.

\subsection{Open problems}
\begin{enumerate}
\item An $O(\Dtot)$ bound for $\khat_\Delta$ without the factor $\log D$, already for two lines. It would extend
  Theorem~\ref{thm:A1ex} up to the limit $\log D\approx\frac{\log2}{2}t$ of Theorem~\ref{thm:108.3}.
\item The own-degree bound (K-own) for Kazhdan--Lusztig immanant cones; with it, Theorem~\ref{thm:A1ex} extends to all
  totally-positivity-certified integers.
\item Lopsided blind factors (G-N5a).
\item The sharp rate $c_1\in[\lambda/(100C),(\log2)/2]$ in Theorem~\ref{thm:B2}.
\item Constants: the bracket constant $1524$ against the observed $\khat/\Dtot\le2.54$; lowering $t_0^{\mathrm{ex}}$
  towards the computed range $t\approx15$--$30$.
\item Congruence coverings above the cap (E15) and congruence non-vanishing (E14).
\end{enumerate}

\subsection{Formalisation}\label{subsec:lean}
A Lean~4/Mathlib formalisation is public at \url{https://github.com/telaviv/integer-4e-barrier} (tag \texttt{v1}; the Lake project
is the repository root). It formalises Definition~\ref{def:format}
(with admissible classes), Lemmas~\ref{lem:K}, \ref{lem:light}, \ref{lem:118R}, \ref{lem:bracketH}, the data-gap bound
\eqref{eq:datagap}, the engine (Lemma~\ref{lem:159M}), and the compositions proving Theorems~\ref{thm:B1},
\ref{thm:A1ex} (both ranges, lightness and barrier forms) and the explicit form of Theorem~\ref{thm:B2}. Every numerical
constant in these statements is machine-checked. The remaining inputs enter as explicitly named hypotheses, never as
axioms: Proposition~\ref{prop:107.9}, Theorem~\ref{thm:108.3}, Theorem~\ref{thm:149.1} (with the HCIZ formula),
Lemmas~\ref{lem:156.1}, \ref{lem:N2}, \ref{lem:polya}, \ref{lem:CF}, \ref{lem:Laurent}, \ref{lem:good}, the
Rosser--Schoenfeld bound and the identity behind Remark~\ref{rem:fake}(1); they are proved, or cited, in the text and
the appendices, not in Lean. The development contains no \texttt{sorry} and no axiom, and its top theorems depend only
on the standard axioms (\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}).

\section{Provenance and use of AI tools}\label{sec:provenance}

\subsection*{Provenance}
The results were obtained in one research programme on the integer four exponentials problem: the statements were
first proved as separate units, each checked by an adversarial referee pass, and then composed. The external
mathematical inputs are Laurent's two-logarithm bound \cite[Cor.~2]{Laurent08} (Lemma~\ref{lem:Laurent}, and part (i)
of Remark~\ref{thm:A2}), the Rosser--Schoenfeld estimates \cite{RosserSchoenfeld62}, Rhin's irrationality measure
\cite{Rhin87} as stated in \cite{BHLW24} (only in Remark~\ref{rem:A1Rhin}, the second form of Theorem~\ref{thm:B2} and
the second threshold of Corollary~\ref{cor:B2measure}), and the classical facts cited in the appendices (the HCIZ
integral, the Birkhoff--von Neumann theorem, Descartes' rule of signs, the bialternant formula; the facts about
$p$-orderings are reproved). Nothing in the proofs depends on unpublished work by others. The works
\cite{Roy02,Habsieger07,Waldschmidt22,KhareTao,Floater26} are cited for context and comparison
(Sections~\ref{sec:intro} and \ref{sec:engine}).

\subsection*{Use of AI tools}
This work was carried out with substantial assistance from AI systems (Anthropic's Claude models), which were used to
search and read the literature, to develop the proofs, to write the scripts and produce the interval-arithmetic (Arb)
certificates, to referee the arguments, to formalise the composition and the constants in Lean, and to draft this
text. The referee reports were also produced by Claude models, working adversarially on separate copies of the files;
every verdict was ``pass with fixes'', and the fixes have been applied. These reports are not a substitute for a human
expert's reading, and no human expert has read the proofs. The author directed the project and is responsible for its
content. Exactly the following is verified in a proof assistant: the composition and the numerical constants of
Theorems~\ref{thm:B1}, \ref{thm:A1ex} and \ref{thm:B2} (the last in its explicit form), with the remaining inputs as
named hypotheses (\S\ref{subsec:lean}).

\appendix
\section{Complete proofs for Section~\ref{sec:finite}}\label{apx:finite}

This appendix gives complete proofs of Proposition~\ref{prop:107.9} (capped class bound) and Lemma~\ref{lem:108.1}
(top-row bound). The facts about $p$-orderings that we need are special cases of Bhargava's theory
\cite{Bhargava97} (see also \cite[Ch.~II]{CahenChabert97}); we prove them here, so they are not used as black boxes.
Two inputs are taken from outside:
\begin{itemize}
\item three explicit prime-number estimates of Rosser and Schoenfeld \cite{RosserSchoenfeld62}, stated in
  Lemma~\ref{apx:lem:RS} and used only in Lemmas~\ref{apx:lem:St} and \ref{apx:lem:mertens};
\item a certified finite computation (interval arithmetic in Arb \cite{Arb}), used only in
  Lemmas~\ref{apx:lem:St} and \ref{apx:lem:mertens}. Its input is the list of primes up to $10^6$; it is described in
  Remark~\ref{apx:rem:comp}.
\end{itemize}
Proposition~\ref{prop:107.9} does not use either input. Lemma~\ref{lem:108.1} uses both, through
Lemma~\ref{apx:lem:mertens}, and so does the closed bound \eqref{eq:St}.

\subsection{Conventions}\label{apx:subsec:conv}

Throughout, $p$ is a prime, $v_p$ is the $p$-adic valuation on $\Q_p$, and $v_p(0)=+\infty$. Inequalities between
elements of $[0,+\infty]$ are read in the obvious way. For a nonzero $g\in\Z_p[x_1,x_2]$, $\cont_p(g)$ is the minimum
of the valuations of its coefficients. We call $g$ \emph{primitive at $p$} if $\cont_p(g)=0$. A primitive
$f\in\Z[x_m,x_n]$ is primitive at every $p$. For $e,e'\in\Z^2$ we write $e\le e'$ componentwise, $e\equiv e'\pmod n$
componentwise, and $\abs e:=e_1+e_2$.

\smallskip\noindent\emph{Hasse derivatives and multiplicity.} Let $R$ be a commutative ring and $g\in R[x_1,x_2]$. For
$\alpha\in\N^2$ the Hasse derivative $\partial^{[\alpha]}g\in R[x_1,x_2]$ is defined by
\[
  g(x+u)=\sum_{\alpha\in\N^2}\big(\partial^{[\alpha]}g\big)(x)\,u^\alpha\qquad\text{in }R[x_1,x_2,u_1,u_2].
\]
Explicitly $\partial^{[\alpha]}x^e=\binom{e_1}{\alpha_1}\binom{e_2}{\alpha_2}x^{e-\alpha}$, and $\partial^{[\alpha]}x^e=0$
unless $\alpha\le e$. Hasse derivatives commute with every ring homomorphism applied to the coefficients, in
particular with reduction $\Z_p\to\F_p$, $g\mapsto\bar g$.

\begin{definition}[Multiplicity]\label{apx:def:mult}
For nonzero $\bar g\in\F_p[x_1,x_2]$ and $\bar a\in\F_p^2$, let
$\operatorname{mult}_{\bar a}(\bar g):=\min\{\abs\alpha:(\partial^{[\alpha]}\bar g)(\bar a)\ne0\}$. Equivalently, it is
the least degree of a nonzero homogeneous component of $\bar g(\bar a+u)\in\F_p[u_1,u_2]$. This is finite because
$\bar g(\bar a+u)\ne0$, and it is at most the total degree of $\bar g$.
\end{definition}

For $f$ as in \S\ref{sec:finite} ($f\in\Z[x_m,x_n]$ nonzero and primitive, $e_{\min}=0$) we have $\Pt_f=\pm f$, so
\[
  E_L(f,\rho)=\sum_p\log p\cdot\min_{y\in\mathcal C_p(\rho)}v_p\big(f(y)\big),\qquad
  \fd_p(f)=\min_{y\in(\Z_p^\times)^2}v_p\big(f(y)\big)\ (p\ge5),
\]
and $A^\ast,e^\ast,D_m,D_n,D,\Dtot,d_{\mathrm{tot}}$ are those of $f$; the sign of $A^\ast$ plays no role. We write
$\mu_p(\bar y):=\operatorname{mult}_{\bar y}(f\bmod p)$; here $f\bmod p\ne0$ because $f$ is primitive. The \emph{branch
residues} are the reductions of the branch sets:
\[
  R_2:=B_2\bmod 2=\{(1,1)\},\qquad R_3:=B_3\bmod 3=\{(2,1),(2,2)\}.
\]
Thus, for real $t>0$, $\mu^\ast_t(f)$ is the maximum of $\mu_p(\bar y)$ over the pairs $(p,\bar y)$ with
$p\le 2^{t/2}$ and $\bar y\in(\F_p^\times)^2$, together with the pairs $p\in\{2,3\}$, $\bar y\in R_p$. Likewise
$\mu^\ast_{\ge5,t}(f)$ is the maximum over $5\le p\le 2^{t/2}$ and $\bar y\in(\F_p^\times)^2$, and it is $0$ if
there is no such prime. The parameter $t>0$ is real and fixed throughout; the moduli $L\ge1$ satisfy $L\le2^{t/2}$.
To avoid a clash with the branch sets $B_p$, the $p$-sequence written $B_p(i)$ in the outline after
Lemma~\ref{lem:108.1} is written $\beta_p(i)$ here.

\subsection{\texorpdfstring{$p$}{p}-orderings and Newton interpolation}\label{apx:subsec:pord}

\begin{definition}[$p$-ordering {\cite{Bhargava97}}]\label{apx:def:pord}
Let $S\subseteq\Z_p$. A sequence $(u_k)_{k\ge0}$ of pairwise distinct elements of $S$ is a \emph{$p$-ordering of $S$}
if, with $N_l(x):=\prod_{i<l}(x-u_i)$, we have
\[
  v_p\big(N_l(u)\big)\ \ge\ v_p\big(N_l(u_l)\big)\qquad\text{for all }l\ge0\text{ and all }u\in S.
\]
We write $\beta(l):=v_p(N_l(u_l))$. It is finite because the $u_i$ are distinct. The sequence $(\beta(l))_{l\ge0}$
is the associated \emph{$p$-sequence}.
\end{definition}

This is Bhargava's definition: $u_l$ minimises $v_p(N_l(u))$ over $u\in S$. Bhargava proves that the $p$-sequence
does not depend on the choice of the $p$-ordering \cite{Bhargava97}; we never use this.

\begin{lemma}\label{apx:lem:pordex}
\begin{enumerate}[label=(\alph*)]
\item The sequence $u_k:=k$ $(k\ge0)$ is a $p$-ordering of $\Z_p$, with $\beta(l)=v_p(l!)$.
\item Let $u_0<u_1<u_2<\cdots$ be the positive integers prime to $p$, in increasing order. This is a $p$-ordering of
  $\Z_p^\times$, with
  \[
    \beta(l)=\beta_p(l):=\sum_{e\ge1}\Big\lfloor\frac{l}{(p-1)p^{e-1}}\Big\rfloor .
  \]
\item $v_p(l!)\le l/(p-1)$ and $\beta_p(l)\le lp/(p-1)^2$ for every $l\ge0$. Both $l\mapsto v_p(l!)$ and
  $l\mapsto\beta_p(l)$ are nondecreasing.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $N_l(u)=u(u-1)\cdots(u-l+1)=l!\binom ul$. The polynomial $\binom xl$ maps $\Z$ into $\Z$. Since $\Z$ is dense in
$\Z_p$, $\Z_p$ is closed and polynomials are continuous, it maps $\Z_p$ into $\Z_p$. Hence
$v_p(N_l(u))\ge v_p(l!)=v_p(N_l(l))$ for every $u\in\Z_p$.

(b) For $e\ge1$ put $\varphi_e:=(p-1)p^{e-1}$. For $z\in\Z_p$ we have $v_p(z)=\#\{e\ge1:p^e\mid z\}$. Hence, for
$u\in\Z_p^\times$,
\[
  v_p\big(N_l(u)\big)=\sum_{i<l}v_p(u-u_i)=\sum_{e\ge1}n_e(u),\qquad n_e(u):=\#\{i<l:\ u_i\equiv u\pmod{p^e}\},
\]
with both sides $+\infty$ if $u$ is one of $u_0,\dots,u_{l-1}$. Fix $e$ and write $l=q\varphi_e+r$ with
$0\le r<\varphi_e$. Each interval $(jp^e,(j+1)p^e]$, $j\ge0$, contains exactly $\varphi_e$ integers prime to $p$, one in
each unit class modulo $p^e$. So $u_0,\dots,u_{q\varphi_e-1}$ are the integers prime to $p$ in $(0,qp^e]$, and they
contain exactly $q$ elements of each unit class modulo $p^e$. Next, $u_{q\varphi_e},\dots,u_l$ are the $r+1$ smallest
integers prime to $p$ in $(qp^e,(q+1)p^e]$; there are $\varphi_e\ge r+1$ of them, and they are pairwise incongruent
modulo $p^e$. Hence $n_e(u_l)=q$, while $n_e(u)\ge q$ for every $u\in\Z_p^\times$. Summing over $e$ gives
$v_p(N_l(u))\ge\sum_e\lfloor l/\varphi_e\rfloor=v_p(N_l(u_l))$. The sum is finite, since $\lfloor l/\varphi_e\rfloor=0$
once $\varphi_e>l$.

(c) By Legendre, $v_p(l!)=\sum_{e\ge1}\lfloor l/p^e\rfloor\le l\sum_{e\ge1}p^{-e}=l/(p-1)$. Similarly
$\beta_p(l)\le\sum_{e\ge1}l/((p-1)p^{e-1})=lp/(p-1)^2$. Monotonicity is clear from the floor sums.
\end{proof}

\begin{lemma}[Newton interpolation along a $p$-ordering]\label{apx:lem:newton}
Let $(u_k)$ be a $p$-ordering of $S\subseteq\Z_p$ with $p$-sequence $\beta$. Let $g\in\Q_p[x_1,x_2]$ and write
$g=\sum_{i,j}c_{ij}N_i(x_1)N_j(x_2)$ (a finite sum, $c_{ij}\in\Q_p$; this expansion exists and is unique because
$\deg N_k=k$). Then
\[
  \inf_{(u,u')\in S^2}v_p\big(g(u,u')\big)=\min_{i,j}\big(v_p(c_{ij})+\beta(i)+\beta(j)\big).
\]
In particular $v_p(c_{ij})+\beta(i)+\beta(j)\ge\inf_{S^2}v_p(g)$ for every $(i,j)$.
\end{lemma}

\begin{proof}
``$\ge$'': at $(u,u')\in S^2$ each term satisfies $v_p(c_{ij}N_i(u)N_j(u'))\ge v_p(c_{ij})+\beta(i)+\beta(j)$ by the
defining property of a $p$-ordering. Now use the ultrametric inequality.

``$\le$'': let $M:=\inf_{S^2}v_p(g)$. By ``$\ge$'', $M>-\infty$, and if $M=+\infty$ there is nothing to prove, so
assume $M$ is finite. We first prove the one-variable statement.

\emph{Claim.} If $h=\sum_{k\le K}b_kN_k\in\Q_p[x]$ and $v_p(h(u))\ge M'$ for all $u\in S$, then
$v_p(b_k)+\beta(k)\ge M'$ for all $k$.

We argue by induction on $k$. Since $N_l(u_k)=0$ for $l>k$, we have $h(u_k)=\sum_{l\le k}b_lN_l(u_k)$, so
\[
  b_kN_k(u_k)=h(u_k)-\sum_{l<k}b_lN_l(u_k).
\]
For $l<k$ the induction hypothesis and the $p$-ordering property give
$v_p(b_lN_l(u_k))\ge(M'-\beta(l))+\beta(l)=M'$. Also $v_p(h(u_k))\ge M'$. Hence $v_p(b_k)+\beta(k)\ge M'$, which
proves the claim.

Now fix $u'\in S$ and put $h_i(y):=\sum_jc_{ij}N_j(y)$, so that $g(x,u')=\sum_ih_i(u')N_i(x)$. The claim, applied in
$x$ with $M'=M$, gives $v_p(h_i(u'))\ge M-\beta(i)$ for every $u'\in S$. The claim, applied in $y$ with
$M'=M-\beta(i)$, gives $v_p(c_{ij})\ge M-\beta(i)-\beta(j)$.
\end{proof}

\begin{remark}\label{apx:rem:regular}
Lemma~\ref{apx:lem:newton} is the two-variable form of Bhargava's theorem that the polynomials $N_k(x)/N_k(u_k)$ form
a regular $\Z_p$-basis of the integer-valued polynomials $\mathrm{Int}(S,\Z_p)$ \cite{Bhargava97},
\cite[Ch.~II]{CahenChabert97}. For $S=\Z_p^\times$ and the ordering of Lemma~\ref{apx:lem:pordex}(b) it gives
$\fd_p(f)=\min_{i,j}(v_p(c_{ij})+\beta_p(i)+\beta_p(j))$, the identity stated in the outline after
Lemma~\ref{lem:108.1}.
\end{remark}

\begin{lemma}[Change of basis]\label{apx:lem:basis}
Let $(u_k)$ be a sequence of integers and $N_k(x)=\prod_{i<k}(x-u_i)$.
\begin{enumerate}[label=(\alph*)]
\item For every $j\ge0$, $x^j=\sum_{k\le j}s_{j,k}N_k(x)$ with $s_{j,k}\in\Z$ and $s_{j,j}=1$.
\item For $g=\sum_e\kappa_ex_1^{e_1}x_2^{e_2}\in\Z_p[x_1,x_2]$ the coefficients in
  Lemma~\ref{apx:lem:newton} are
  \[
    c_{ij}=\sum_{e:\ e_1\ge i,\ e_2\ge j}\kappa_e\,s_{e_1,i}\,s_{e_2,j}\ \in\Z_p .
  \]
  Hence $c_{ij}=0$ unless $i\le\deg_{x_1}g$ and $j\le\deg_{x_2}g$.
\item If $g$ is primitive at $p$, some $c_{ij}$ is a $p$-adic unit.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Induction on $j$: $N_j$ is monic with integer coefficients, so $x^j-N_j(x)\in\Z[x]$ has degree $<j$. (b) Substitute
(a) into $g$. (c) Conversely, each product $N_i(x_1)N_j(x_2)$ is an integer combination of monomials, so every
$\kappa_e$ is a $\Z$-linear combination of the $c_{ij}$. If all $c_{ij}$ lay in $p\Z_p$, so would all $\kappa_e$.
\end{proof}

\begin{lemma}[Fixed divisors; Bhargava {\cite{Bhargava97}}]\label{apx:lem:fd}
Let $g\in\Z_p[x_1,x_2]$ be primitive at $p$, with $\deg_{x_1}g\le D_1$ and $\deg_{x_2}g\le D_2$. Then
\begin{enumerate}[label=(\alph*)]
\item $\min_{z\in\Z_p^2}v_p(g(z))\le v_p(D_1!)+v_p(D_2!)\le(D_1+D_2)/(p-1)$;
\item $\min_{z\in(\Z_p^\times)^2}v_p(g(z))\le\beta_p(D_1)+\beta_p(D_2)$.
\end{enumerate}
The minima are attained, e.g.\ at integer points.
\end{lemma}

\begin{proof}
Take the $p$-ordering of Lemma~\ref{apx:lem:pordex}(a), resp.\ (b). By Lemma~\ref{apx:lem:basis} some $c_{ij}$ with
$i\le D_1$, $j\le D_2$ is a unit. By Lemma~\ref{apx:lem:newton} and the monotonicity in
Lemma~\ref{apx:lem:pordex}(c), the infimum of $v_p(g)$ over $S^2$ is at most $\beta(i)+\beta(j)\le\beta(D_1)+\beta(D_2)$.
The infimum is a minimum: the values lie in $\N\cup\{\infty\}$, and the inequality shows that the infimum is
finite. The second inequality in (a) is Lemma~\ref{apx:lem:pordex}(c). The proof of Lemma~\ref{apx:lem:newton}
shows that the points $(u_i,u_j)$, $i\le D_1$, $j\le D_2$, already realise the bound.
\end{proof}

\subsection{Residue classes and adelic cells}\label{apx:subsec:class}

\begin{lemma}[Class bound]\label{apx:lem:class}
Let $g\in\Z_p[x_1,x_2]$ be primitive at $p$, with $\deg_{x_1}g\le D_1$ and $\deg_{x_2}g\le D_2$. Let $a\in\Z_p^2$ have
reduction $\bar a$, let $\mu:=\operatorname{mult}_{\bar a}(\bar g)$, and let $k\ge0$. Then
\[
  \min_{y\in a+p^k\Z_p^2}v_p\big(g(y)\big)\ \le\ k\mu+v_p(D_1!)+v_p(D_2!).
\]
\end{lemma}

\begin{proof}
Put $h(z):=g(a+p^kz)\in\Z_p[z_1,z_2]$. By the definition of Hasse derivatives,
\[
  h(z)=\sum_{\alpha}\big(\partial^{[\alpha]}g\big)(a)\,p^{k\abs\alpha}z^\alpha .
\]
Since $\partial^{[\alpha]}g=0$ unless $\alpha\le(D_1,D_2)$, $h$ has $\deg_{z_1}h\le D_1$ and $\deg_{z_2}h\le D_2$. By
Definition~\ref{apx:def:mult} there is $\alpha_0$ with $\abs{\alpha_0}=\mu$ and
$(\partial^{[\alpha_0]}g)(a)\bmod p=(\partial^{[\alpha_0]}\bar g)(\bar a)\ne0$. So the coefficient of $z^{\alpha_0}$ in
$h$ has valuation exactly $k\mu$, and $\gamma:=\cont_p(h)\le k\mu$. Write $h=p^\gamma h_0$, where $h_0$ is primitive
at $p$ and has the same degree bounds. As $z$ runs over $\Z_p^2$, $a+p^kz$ runs over $a+p^k\Z_p^2$. Hence, by
Lemma~\ref{apx:lem:fd}(a),
\[
  \min_{y\in a+p^k\Z_p^2}v_p(g(y))=\gamma+\min_{z\in\Z_p^2}v_p(h_0(z))\le k\mu+v_p(D_1!)+v_p(D_2!).\qedhere
\]
\end{proof}

For $k\ge0$ and $\rho\in\Z^2$ write $(\rho\bmod p^k):=\{y\in\Z_p^2:y\equiv\rho\pmod{p^k}\}$, which is all of $\Z_p^2$
when $k=0$. So $\mathcal C_p(\rho)=B_p\cap(\rho\bmod p^{v_p(L)})$.

\begin{lemma}[Shape of the cells]\label{apx:lem:cells}
Let $\rho$ be an admissible class modulo $L\ge1$ and $k_p:=v_p(L)$.
\begin{enumerate}[label=(\alph*)]
\item If $p\ge5$ and $p\nmid L$, then $\mathcal C_p(\rho)=(\Z_p^\times)^2$.
\item If $p\ge5$ and $p\mid L$, then $\mathcal C_p(\rho)\ne\emptyset$, and for every $a\in\mathcal C_p(\rho)$ we have
  $\mathcal C_p(\rho)=a+p^{k_p}\Z_p^2$ and $\bar a\in(\F_p^\times)^2$.
\item $\mathcal C_2(\rho)\ne\emptyset$, and for every $a\in\mathcal C_2(\rho)$ we have
  $a+2^{k'_2}\Z_2^2\subseteq\mathcal C_2(\rho)$, where $k'_2:=\max(k_2,3)$, and $\bar a\in R_2$.
\item $\mathcal C_3(\rho)\ne\emptyset$, and for every $a\in\mathcal C_3(\rho)$ we have
  $a+3^{k'_3}\Z_3^2\subseteq\mathcal C_3(\rho)$, where $k'_3:=\max(k_3,2)$, and $\bar a\in R_3$.
\end{enumerate}
With $k'_p:=k_p$ for $p\ge5$, we have $\sum_{p\mid 6L}k'_p\log p\le\log(72L)$.
\end{lemma}

\begin{proof}
(a) Here $(\rho\bmod p^0)=\Z_p^2$ and $B_p=(\Z_p^\times)^2$.

(b) By admissibility $(\rho\bmod p^{k_p})$ meets $(\Z_p^\times)^2$, so both components of $\rho$ are prime to $p$. Since
$k_p\ge1$, every $y\equiv\rho\pmod{p^{k_p}}$ then has unit components. So
$\mathcal C_p(\rho)=(\rho\bmod p^{k_p})=a+p^{k_p}\Z_p^2$ for any $a$ in it, and $\bar a\in(\F_p^\times)^2$.

(c) If $k_2\ge1$, $\mathcal C_2(\rho)\ne\emptyset$ by admissibility. If $k_2=0$, then $\mathcal C_2(\rho)=B_2\ne\emptyset$.
Let $a\in\mathcal C_2(\rho)$ and $y\in a+2^{k'_2}\Z_2^2$. Since $k'_2\ge k_2$, $y\equiv a\equiv\rho\pmod{2^{k_2}}$.
Since $k'_2\ge1$, $y_1\equiv a_1\pmod 2$ is odd. Since $k'_2\ge3$, $y_2\equiv a_2\equiv3\pmod8$. So
$y\in B_2\cap(\rho\bmod 2^{k_2})=\mathcal C_2(\rho)$. Finally, $\bar a\in B_2\bmod 2=R_2$.

(d) Nonemptiness is as in (c). Let $a\in\mathcal C_3(\rho)$ and $y\in a+3^{k'_3}\Z_3^2$. Then
$y\equiv\rho\pmod{3^{k_3}}$. Next, $y_1\equiv a_1\pmod9$ with $a_1\in\{2,5\}+9\Z_3$, so $y_1\in\{2,5\}+9\Z_3$.
Finally, $y_2\equiv a_2\not\equiv0\pmod3$. So $y\in\mathcal C_3(\rho)$, and $\bar a\in B_3\bmod3=R_3$.

For the last claim, $k'_2\le k_2+3$ and $k'_3\le k_3+2$, so
$\sum_{p\mid6L}k'_p\log p\le\sum_pk_p\log p+3\log2+2\log3=\log(72L)$.
\end{proof}

\subsection{The prime sums \texorpdfstring{$S_t$}{S\_t}}\label{apx:subsec:St}

For real $X\ge6$ let $P(X)$ be the largest prime $P$ with $\theta(P)\le\log X$. It exists and is at least $3$, because
$\theta(3)=\log6$. In this notation $S_t=\sum_{p\le P(6\cdot2^{t/2})}\log p/(p-1)$.

\begin{lemma}\label{apx:lem:Ssum}
Let $X\ge6$ and let $r\le X$ be a squarefree positive integer. Then
$\sum_{p\mid r}\frac{\log p}{p-1}\le\sum_{p\le P(X)}\frac{\log p}{p-1}$. In particular, for $t>0$ and $1\le L\le2^{t/2}$,
\[
  \sum_{p\mid 6L}\frac{\log p}{p-1}\ \le\ S_t .
\]
\end{lemma}

\begin{proof}
The function $u\mapsto\log u/(u-1)$ is strictly decreasing on $(1,\infty)$: its derivative is
$((u-1)/u-\log u)/(u-1)^2$, which is negative because $\log u>1-1/u$ for $u>1$. Let $r=q_1\cdots q_s$ with
$q_1<\dots<q_s$, and let $p_i$ be the $i$-th prime. Then $q_i\ge p_i$, so
$\sum_i\log q_i/(q_i-1)\le\sum_{i\le s}\log p_i/(p_i-1)$. Moreover $\theta(p_s)=\sum_{i\le s}\log p_i\le\log r\le\log X$,
so $p_s\le P(X)$. This proves the first claim; it is trivial when $s=0$. For the second claim apply it to
$r=\operatorname{rad}(6L)$, which satisfies $r\le6L\le6\cdot2^{t/2}$, and to $X=6\cdot2^{t/2}\ge6$.
\end{proof}

\begin{lemma}[Rosser--Schoenfeld {\cite{RosserSchoenfeld62}}]\label{apx:lem:RS}
Let $E:=-\gamma-\sum_p\frac{\log p}{p(p-1)}=-1.3325822757\ldots$. Then
\begin{align}
  \theta(x)&>x\Big(1-\frac1{\log x}\Big)\qquad(x\ge41), \tag{RS1}\label{apx:RS1}\\
  \sum_{p\le x}\frac{\log p}{p}&<\log x+E+\frac1{2\log x}\qquad(x>1), \tag{RS2}\label{apx:RS2}
\end{align}
and hence, since $E+1/(2\log x)<0$ for $x\ge2$ and the sum is empty for $x<2$,
\begin{equation}\tag{RS3}\label{apx:RS3}
  \sum_{p\le x}\frac{\log p}{p}<\log x\qquad(x>1).
\end{equation}
\end{lemma}
These are \cite[(3.16), (3.22), (3.24)]{RosserSchoenfeld62}.

\begin{lemma}[The closed bound \eqref{eq:St}]\label{apx:lem:St}
For every $t>0$, $S_t<\log\big(2\log(6\cdot2^{t/2})\big)+0.7554=\log(2\log6+t\log2)+0.7554$.
\end{lemma}

\begin{proof}
Let $P:=P(6\cdot2^{t/2})\ge3$. Then
\[
  S_t=\sum_{p\le P}\frac{\log p}{p}+\sum_{p\le P}\frac{\log p}{p(p-1)}<\log P+\sum_p\frac{\log p}{p(p-1)}
  =\log P-E-\gamma,
\]
by \eqref{apx:RS3}. Here $-E-\gamma=0.75536661\ldots<0.7554$. Independently of the value of $E$, the certified
computation of Remark~\ref{apx:rem:comp} gives $\sum_p\log p/(p(p-1))\le0.755381$. Next, $P\le2\theta(P)$. For
$P\ge41$ this follows from \eqref{apx:RS1}, because $1-1/\log P\ge\frac12$. For the primes $3\le P\le37$ it is a
direct check; the tightest cases are $\theta(3)=1.79>1.5$ and $\theta(37)=29.6>18.5$. Hence
$\log P\le\log(2\theta(P))\le\log(2\log(6\cdot2^{t/2}))$.
\end{proof}

\subsection{Proof of Proposition~\ref{prop:107.9}}\label{apx:subsec:prop}

\begin{proposition}[= Proposition~\ref{prop:107.9}]\label{apx:prop:107.9}
Let $t>0$ be real. For every nonzero integer polynomial $f$ (normalised as above), every $L\le 2^{t/2}$ and every
admissible class $\rho$ modulo $L$,
\[
  E_L(f,\rho)\ \le\ X^\flat_t(f):=\mu^\ast_t(f)\log(72\cdot2^{t/2})+\Dtot(f)\,S_t+FE_{\ge5}(f).
\]
On the classes whose $2$- and $3$-components contain $y_0:=(5,11)$,
\[
  E_L(f,\rho)\ \le\ Y^\flat_t(f):=\mu^\ast_{\ge5,t}(f)\,\tfrac t2\log2+\Dtot(f)\,S^{\ge5}_t+FE_{\ge5}(f)
   +v_2(f(y_0))\log2+v_3(f(y_0))\log3,
\]
where $\mu^\ast_{\ge5,t}$ is $\mu^\ast_t$ restricted to $5\le p\le2^{t/2}$ and $S^{\ge5}_t$ is the maximum of
$\sum_{p\mid r}\log p/(p-1)$ over squarefree $r\le 2^{t/2}$ with prime factors $\ge5$.
\end{proposition}

Here ``the classes whose $2$- and $3$-components contain $y_0$'' are the admissible classes $\rho$ modulo $L$ with
$y_0\in\mathcal C_2(\rho)\subseteq\Z_2^2$ and $y_0\in\mathcal C_3(\rho)\subseteq\Z_3^2$. Since $y_0\in B_2$
($5$ odd, $11\equiv3\bmod8$) and $y_0\in B_3$ ($5\in\{2,5\}+9\Z_3$, $3\nmid11$), this is the same as
$y_0\equiv\rho\pmod{2^{v_2(L)}3^{v_3(L)}}$.

\begin{proof}
Fix $L\le2^{t/2}$ and an admissible class $\rho$ modulo $L$. For each prime $p$ put
\[
  m_p:=\min_{y\in\mathcal C_p(\rho)}v_p\big(f(y)\big)\in[0,+\infty],\qquad\text{so that}\qquad
  E_L(f,\rho)=\sum_pm_p\log p .
\]
Each $m_p$ is $\ge0$ because $f$ has integer coefficients and $\mathcal C_p(\rho)\subseteq\Z_p^2$.

\emph{Step 1: primes $p\ge5$ with $p\nmid L$.} By Lemma~\ref{apx:lem:cells}(a), $m_p=\fd_p(f)$.

\emph{Step 2: primes $p\mid 6L$.} These are $p=2$, $p=3$ and the primes $p\ge5$ dividing $L$. Choose
$a\in\mathcal C_p(\rho)$ as in Lemma~\ref{apx:lem:cells}(b)--(d). Then $a+p^{k'_p}\Z_p^2\subseteq\mathcal C_p(\rho)$. The
minimum over a larger set is smaller, so Lemma~\ref{apx:lem:class}, applied to $g=f$ (primitive at $p$) with
$(D_1,D_2)=(D_m,D_n)$ and $k=k'_p$, gives
\[
  m_p\ \le\ k'_p\,\mu_p(\bar a)+v_p(D_m!)+v_p(D_n!).
\]
If $p\ge5$, then $\bar a\in(\F_p^\times)^2$ and $p\le L\le2^{t/2}$. If $p\in\{2,3\}$, then $\bar a\in R_p$. In both cases
$\mu_p(\bar a)\le\mu^\ast_t(f)$ by the definition of $\mu^\ast_t$. By Lemma~\ref{apx:lem:pordex}(c),
$v_p(D_m!)+v_p(D_n!)\le\Dtot/(p-1)$. Hence
\[
  m_p\ \le\ k'_p\,\mu^\ast_t(f)+\frac{\Dtot}{p-1}\qquad(p\mid6L).
\]

\emph{Step 3: summation.} By Steps 1 and 2, Lemma~\ref{apx:lem:cells} and Lemma~\ref{apx:lem:Ssum},
\begin{align*}
  E_L(f,\rho)&\le\mu^\ast_t(f)\sum_{p\mid6L}k'_p\log p+\Dtot\sum_{p\mid6L}\frac{\log p}{p-1}
  +\sum_{p\ge5,\ p\nmid L}\fd_p(f)\log p\\
  &\le\mu^\ast_t(f)\log(72L)+\Dtot S_t+FE_{\ge5}(f).
\end{align*}
In the last step we used $\mu^\ast_t(f)\ge0$, and that $FE_{\ge5}(f)$ is a sum of nonnegative terms that contains the
terms $p\ge5$, $p\nmid L$. Since $L\le2^{t/2}$, the right side is at most $X^\flat_t(f)$.

\emph{Step 4: the bound $Y^\flat_t$.} Assume in addition that $y_0\in\mathcal C_2(\rho)$ and $y_0\in\mathcal C_3(\rho)$.
Then $m_2\le v_2(f(y_0))$ and $m_3\le v_3(f(y_0))$; if $f(y_0)=0$, then $Y^\flat_t(f)=+\infty$ and there is nothing to
prove. For a prime $p\ge5$ dividing $L$, Step 2 gives $m_p\le k_p\mu_p(\bar a)+\Dtot/(p-1)$ with
$\bar a\in(\F_p^\times)^2$ and $5\le p\le2^{t/2}$, so $\mu_p(\bar a)\le\mu^\ast_{\ge5,t}(f)$. Let
$L':=\prod_{p\ge5}p^{k_p}$ be the part of $L$ prime to $6$ and $r:=\operatorname{rad}(L')$. Then
$\sum_{p\ge5,\,p\mid L}k_p\log p=\log L'\le\log L\le\frac t2\log2$. Also $r$ is squarefree, $r\le L\le2^{t/2}$, and its
prime factors are $\ge5$, so $\sum_{p\mid r}\log p/(p-1)\le S^{\ge5}_t$; this includes $r=1$, where the sum is $0$.
With Step 1,
\[
  E_L(f,\rho)\le v_2(f(y_0))\log2+v_3(f(y_0))\log3+\mu^\ast_{\ge5,t}(f)\tfrac t2\log2+\Dtot S^{\ge5}_t+FE_{\ge5}(f)
  =Y^\flat_t(f).\qedhere
\]
\end{proof}

\begin{remark}\label{apx:rem:prop}
(1) The proof uses neither $e_{\min}=0$ nor any property of $t$ beyond $L\le2^{t/2}$; at $p=2,3$ it uses exactly the
branch depths $3$ and $2$ of $B_2,B_3$, and these give the constant $72=2^3\cdot3^2$. If $B_p$ for some $p\ge5$ were a
proper subset of $(\Z_p^\times)^2$, Step 1 would still read $m_p=\min_{B_p}v_p(f)$, but this is no longer $\fd_p(f)$.
(2) $E_L(f,\rho)$ is finite. By Steps 1--3 it is at most $X^\flat_t(f)$, and $FE_{\ge5}(f)<\infty$ by
Remark~\ref{apx:rem:top}(2) below.
\end{remark}

\subsection{Proof of Lemma~\ref{lem:108.1}}\label{apx:subsec:top}

In this subsection $f=\sum_e\kappa_ex_m^{e_1}x_n^{e_2}\in\Z[x_m,x_n]$ is nonzero and primitive, with support
$\operatorname{supp}f=\{e:\kappa_e\ne0\}\subseteq[0,D_m]\times[0,D_n]$. The exponent $e^\ast$ maximises
$w(e)=e_1\log2+e_2\log3$ on $\operatorname{supp}f$; it is unique because $w$ is injective on $\Z^2$. We write
$A^\ast=\kappa_{e^\ast}$.

\begin{lemma}\label{apx:lem:pareto}
$e^\ast$ is Pareto-maximal in $\operatorname{supp}f$: no $e\in\operatorname{supp}f\smallsetminus\{e^\ast\}$ satisfies
$e\ge e^\ast$.
\end{lemma}
\begin{proof}
If $e\ge e^\ast$ and $e\ne e^\ast$, then $w(e)-w(e^\ast)=(e_1-e^\ast_1)\log2+(e_2-e^\ast_2)\log3>0$, which contradicts
the maximality of $w(e^\ast)$.
\end{proof}

\begin{lemma}[Top Newton coefficient]\label{apx:lem:topnewton}
Let $p\ge5$ and let $e\in\operatorname{supp}f$ be Pareto-maximal. Then
$\fd_p(f)\le v_p(\kappa_e)+\beta_p(e_1)+\beta_p(e_2)$. In particular
$\fd_p(f)\le v_p(A^\ast)+\beta_p(e^\ast_1)+\beta_p(e^\ast_2)$.
\end{lemma}
\begin{proof}
We use the $p$-ordering $(u_k)$ of Lemma~\ref{apx:lem:pordex}(b); its terms are integers. Then
Lemma~\ref{apx:lem:basis}(b) gives
\[
  c_e=\sum_{e'\ge e}\kappa_{e'}\,s_{e'_1,e_1}\,s_{e'_2,e_2}.
\]
Since $e$ is Pareto-maximal, the
only $e'\in\operatorname{supp}f$ with $e'\ge e$ is $e$ itself, so $c_e=\kappa_e s_{e_1,e_1}s_{e_2,e_2}=\kappa_e$.
Lemma~\ref{apx:lem:newton} with $S=\Z_p^\times$ (here $B_p=(\Z_p^\times)^2$) gives
$\fd_p(f)=\min_{S^2}v_p(f)\le v_p(c_e)+\beta_p(e_1)+\beta_p(e_2)$. The last claim is Lemma~\ref{apx:lem:pareto}.
\end{proof}

\begin{lemma}[Teichmüller averaging]\label{apx:lem:teich}
Let $p\ge5$ and $c\in\Z^2$. Then
\[
  \fd_p(f)\ \le\ v_p\Big(\sum_{e\in\operatorname{supp}f,\ e\equiv c\ (\mathrm{mod}\ p-1)}\kappa_e\Big).
\]
\end{lemma}
\begin{proof}
Let $T\subset\Z_p^\times$ be the group of $(p-1)$-th roots of unity. The polynomial $x^{p-1}-1$ has $p-1$ distinct roots
in $\F_p$, all simple, and each lifts to $\Z_p$ by Hensel's lemma; so $\abs T=p-1$. $T$ is cyclic, being a finite
subgroup of $\Q_p^\times$. For $n\in\Z$ we therefore have $\sum_{\zeta\in T}\zeta^n=p-1$ if $(p-1)\mid n$, and $0$
otherwise: if $\zeta_0$ generates $T$ and $\zeta_0^n\ne1$, the sum is $(\zeta_0^{n(p-1)}-1)/(\zeta_0^n-1)=0$. Hence
\[
  \sum_{\zeta,\eta\in T}\zeta^{-c_1}\eta^{-c_2}f(\zeta,\eta)
  =\sum_e\kappa_e\Big(\sum_{\zeta}\zeta^{e_1-c_1}\Big)\Big(\sum_{\eta}\eta^{e_2-c_2}\Big)
  =(p-1)^2\sum_{e\equiv c}\kappa_e .
\]
Every summand on the left has valuation $\ge\fd_p(f)$, because $(\zeta,\eta)\in(\Z_p^\times)^2$ and $\zeta^{-c_1}\eta^{-c_2}$
is a unit. Also $(p-1)^2$ is a unit.
\end{proof}

\begin{corollary}\label{apx:cor:singleton}
Let $p\ge5$. If no $e\in\operatorname{supp}f\smallsetminus\{e^\ast\}$ satisfies $e\equiv e^\ast\pmod{p-1}$, then
$\fd_p(f)\le v_p(A^\ast)$. Such an $e$ can exist only if $p-1\le D$. Hence the set
\[
  \mathcal P_{\mathrm{cls}}(f):=\{p\ge5:\ e\equiv e^\ast\ (\mathrm{mod}\ p-1)\text{ for some }e\in\operatorname{supp}f
  \smallsetminus\{e^\ast\}\}
\]
is contained in $[5,D+1]$, and $\fd_p(f)\le v_p(A^\ast)$ for every prime $p\ge5$ outside it.
\end{corollary}
\begin{proof}
Apply Lemma~\ref{apx:lem:teich} with $c=e^\ast$: the class sum is $\kappa_{e^\ast}=A^\ast$. If $e\ne e^\ast$ and
$e\equiv e^\ast\pmod{p-1}$, then some coordinate satisfies $e_i\ne e^\ast_i$, so
$p-1\le\abs{e_i-e^\ast_i}\le D$, because both exponents lie in $[0,D]$.
\end{proof}

\begin{lemma}\label{apx:lem:mertens}
For every real $x\ge2$, $\displaystyle\sum_{5\le p\le x}\frac{p\log p}{(p-1)^2}\le\log x-\log2$.
\end{lemma}
\begin{proof}
Let $G(x):=\log2-\log x+\sum_{5\le p\le x}p\log p/(p-1)^2$. On $[2,5)$ the sum is empty and $G(x)=\log(2/x)\le0$. On
each interval between consecutive primes $G$ is decreasing, so on $[5,X]$ the supremum of $G$ is attained at a prime.

\emph{(i) $5\le x\le10^6$.} By the certified computation of Remark~\ref{apx:rem:comp}, $G(p)<0$ for every prime
$5\le p\le10^6$. The maximum is $G(7)=\log\frac27+\frac{5\log5}{16}+\frac{7\log7}{36}=-0.37144\ldots$; also
$G(5)=-0.4134\ldots$.

\emph{(ii) $x>10^6$.} We have $\frac{p}{(p-1)^2}=\frac1p+\frac{2p-1}{p(p-1)^2}$. By \eqref{apx:RS2},
\[
  \sum_{5\le p\le x}\frac{p\log p}{(p-1)^2}<\log x+E+\frac1{2\log x}-\frac{\log2}2-\frac{\log3}3+T,\qquad
  T:=\sum_{p\ge5}\frac{(2p-1)\log p}{p(p-1)^2}.
\]
Remark~\ref{apx:rem:comp} gives $T\le0.484888$. We also have $1/(2\log x)<0.036192$ and
$E-\frac{\log2}2-\frac{\log3}3=-2.045354\ldots$. So the right side is $<\log x-1.5242<\log x-\log2$.
\end{proof}

\begin{remark}[The certified computation]\label{apx:rem:comp}
The computation behind Lemmas~\ref{apx:lem:St} and \ref{apx:lem:mertens} uses Arb \cite{Arb} ball arithmetic at
$200$ bits. The script (\texttt{scripts/appA\_primes\_certificate.py} in the repository of \S\ref{subsec:lean}) runs
in about one second. It evaluates the following.
\begin{itemize}
\item $G(p)$ for all primes $5\le p\le10^6$. The maximum is $G(7)=-0.3714422\ldots$, and no ball meets $[0,\infty)$.
\item The partial sums of $\sum_p\log p/(p(p-1))$ and of $T$ over $p\le10^6$, with the tails over $n>N=10^6$ bounded
  by integrals of decreasing majorants:
  \begin{gather*}
    \sum_{n>N}\frac{\log n}{n(n-1)}\le\frac{\log N+1}{N-1},\\
    \sum_{n>N}\frac{(2n-1)\log n}{n(n-1)^2}\le\sum_{n>N}\frac{2\log n}{(n-1)^2}\le\frac{2(\log(N-1)+1)}{N-1}+\frac1{(N-1)^2}.
  \end{gather*}
  The results are $\sum_p\log p/(p(p-1))\in[0.7553656,\,0.7553805]$ and $T\le0.4848872$.
\item The inequality $P<2\theta(P)$ for all primes $3\le P\le10^5$, a redundant check of the step in
  Lemma~\ref{apx:lem:St}.
\end{itemize}
An independent computation of the same kind, up to $10^7$, agrees. If \eqref{apx:RS2}
is used down to $x=5$, part (i) of Lemma~\ref{apx:lem:mertens} is not needed: the bound in (ii) then reads
$<\log x-1.2498$ for all $x\ge5$.
\end{remark}

\begin{lemma}[= Lemma~\ref{lem:108.1}]\label{apx:lem:108.1}
For every primitive $f$ with $e_{\min}=0$,
$FE_{\ge5}(f)\le\log\abs{A^\ast}+\abs{e^\ast}\big(\log(D+1)-\log2\big)$, $\abs{e^\ast}:=e^\ast_1+e^\ast_2\le d_{\mathrm{tot}}$.
\end{lemma}

\begin{proof}
If $D=0$, then $f=\pm1$, $e^\ast=0$, $\abs{A^\ast}=1$ and $FE_{\ge5}(f)=0$, so the claim holds. Assume $D\ge1$. For
$p\ge5$, $p\notin\mathcal P_{\mathrm{cls}}(f)$, Corollary~\ref{apx:cor:singleton} gives $\fd_p(f)\le v_p(A^\ast)$. For
$p\in\mathcal P_{\mathrm{cls}}(f)$, Lemmas~\ref{apx:lem:topnewton} and \ref{apx:lem:pordex}(c) give
\[
  \fd_p(f)\le v_p(A^\ast)+\beta_p(e^\ast_1)+\beta_p(e^\ast_2)\le v_p(A^\ast)+\abs{e^\ast}\frac{p}{(p-1)^2}.
\]
Since $A^\ast\in\Z\smallsetminus\{0\}$, we have $\sum_{p\ge5}v_p(A^\ast)\log p\le\log\abs{A^\ast}$. Since
$\mathcal P_{\mathrm{cls}}(f)\subseteq[5,D+1]$ (Corollary~\ref{apx:cor:singleton}), Lemma~\ref{apx:lem:mertens} with
$x=D+1\ge2$ gives
\[
  FE_{\ge5}(f)=\sum_{p\ge5}\fd_p(f)\log p\le\log\abs{A^\ast}+\abs{e^\ast}\sum_{5\le p\le D+1}\frac{p\log p}{(p-1)^2}
  \le\log\abs{A^\ast}+\abs{e^\ast}\big(\log(D+1)-\log2\big).
\]
Finally, $\abs{e^\ast}\le d_{\mathrm{tot}}$ because $e^\ast\in\operatorname{supp}f$.
\end{proof}

\begin{remark}\label{apx:rem:top}
(1) The proof gives the sharper bound
$FE_{\ge5}(f)\le\log\abs{A^\ast}+\sum_{p\in\mathcal P_{\mathrm{cls}}(f)}(\beta_p(e^\ast_1)+\beta_p(e^\ast_2))\log p$.
Neither $e_{\min}=0$ nor the choice of $e^\ast$ among the Pareto-maximal exponents is essential:
Lemma~\ref{apx:lem:topnewton} holds at every Pareto-maximal exponent. Corollary~\ref{apx:cor:singleton} needs the
chosen exponent to be alone in its class modulo $p-1$.
(2) Corollary~\ref{apx:cor:singleton} shows that $\fd_p(f)=0$ for all $p>D+1$ with $p\nmid A^\ast$, so $FE_{\ge5}(f)$ is
a finite sum.
(3) In Theorem~\ref{thm:108.3} the factor $\abs{e^\ast}$ is replaced by $d_{\mathrm{tot}}$. This is valid because
$\log(D+1)-\log2\ge0$ for $D\ge1$, and both sides vanish for $D=0$.
\end{remark}

\section{Complete proof of Theorem~\ref{thm:149.1} and Proposition~\ref{prop:156B}}\label{apx:engine}

This appendix proves Theorem~\ref{thm:149.1} and Proposition~\ref{prop:156B} in full. Besides elementary analysis, the proofs use four classical facts, stated in
\S\ref{apx:cited}: Descartes' rule of signs for generalised polynomials, the Harish-Chandra--Itzykson--Zuber (HCIZ)
integral, the Birkhoff--von Neumann theorem, and the bialternant formula for Schur polynomials. The numerical constants
are certified in \S\ref{apx:consts}.

\subsection{Notation}\label{apx:notation}
Fix a frame $(R,K)$ with $\abs R=\abs K=N\ge2$ and a real $t$ at which the positions are distinct. The rows
$r_i=(a_i,b_i)$ are labelled so that $w_1<\dots<w_N$, $w_i=a_i\log2+b_i\log3$ ($w$ is injective on $\Z^2$), and
$y_i:=e^{w_i}$. A column $(c_k,d_k)$ has position $s_k:=c_k+d_kt$. The lines are $j=0,\dots,K'-1$ with
$d_0<\dots<d_{K'-1}$; line $j$ has column set $C_j$, size $n_j:=\abs{C_j}$, and position set $X_j:=\{s_k:k\in C_j\}$.
All positions of line $j$ are congruent to $d_jt$ modulo $1$. Put $\delta d_k:=d_k-d_{k-1}\ge1$ $(1\le k\le K'-1)$,
\[
  \gamma_{jl}:=\norm{(d_j-d_l)t},\qquad g_0=\min_{j\ne l}\gamma_{jl},\qquad \delta_{\min}=\min_{i\ne i'}\abs{w_i-w_{i'}},
\]
with $\norm\cdot$ the distance to the nearest integer. If $g_0=0$ the bound of Theorem~\ref{thm:149.1} is $+\infty$,
so we assume $g_0>0$.

\emph{Absolute determinants.} For a finite set $Y\subset(0,\infty)$ and a set $X\subset\R$ with $\abs X=\abs Y$ put
$M(Y;X):=\abs{\det[y^x]_{y\in Y,\,x\in X}}$ (independent of the orderings). For a set $I$ of rows, $M(I;X)$ means
$M(\{y_i:i\in I\};X)$. At $x=(2^t,3^t)$ the frame determinant has $\abs{\Delta(x)}=M(R;X_0\cup\dots\cup X_{K'-1})$
(Definition~\ref{def:frames}).

\emph{Row partitions.} $\Pi$ is the set of ordered partitions $\pi=(R_0,\dots,R_{K'-1})$ of the rows with
$\abs{R_j}=n_j$; $\#\Pi=N!/\prod_jn_j!$. The \emph{Laplace term} of $\pi$ is $LT_\pi:=\prod_jM(R_j;X_j)$, and
$W_\pi(j):=\sum_{i\in R_j}w_i$.

\emph{Splits.} For $1\le k\le K'-1$ (the split between lines $k-1$ and $k$) put $P_k:=n_0+\dots+n_{k-1}$ and
$m'_k:=\min(P_k,N-P_k)\in[1,N_2]$, where $N_2:=\lfloor N/2\rfloor$. Let $a_{(1)}\le\dots\le a_{(N)}$ be the $a_i$ in
increasing order (with repetitions), and likewise $b_{(\cdot)}$. For integers $0\le m\le N_2$,
\[
  E_a(m):=\sum_{q=1}^{m}\big(a_{(N+1-q)}-a_{(q)}\big),\qquad E_b(m):=\sum_{q=1}^{m}\big(b_{(N+1-q)}-b_{(q)}\big),\qquad
  E:=E_a+E_b,
\]
and $\widetilde E(m):=E(\min(m,N_2))$ for every integer $m\ge0$. The increments $a_{(N+1-q)}-a_{(q)}$ $(q\le N_2)$ are
$\ge0$ and nonincreasing in $q$, so $E_a,E_b,E$ vanish at $0$ and are nondecreasing and concave on $\{0,\dots,N_2\}$. For
$0\le M\le N$ the sum of the $M$ largest $a_i$ minus the sum of the $M$ smallest is (the middle terms cancel)
\begin{equation}\label{apx:eq:topbot}
  \mathrm{top}_M(a)-\mathrm{bot}_M(a)=E_a(\min(M,N-M)),
\end{equation}
and likewise for $b$. Put $E_k:=E(m'_k)$, $\Sigma_E:=\sum_kE_k$ and $\Sigma_m:=\sum_km'_k$.

\emph{Base line and tails.} Fix a base line $b$ with $n_b=\max_jn_j$, put $S:=N-n_b$, let
$\nu_1\le\dots\le\nu_{K'-1}$ be the sizes of the non-base lines in increasing order, and $\tau_r:=\nu_1+\dots+\nu_r$.

\emph{Gap sums.} $\varphi(x):=\log\coth(x/2)=\log\frac{1+e^{-x}}{1-e^{-x}}$ for $x>0$. It is positive and decreasing,
\begin{equation}\label{apx:eq:phi}
  \varphi(x)=\log\Big(1+\frac{2}{e^x-1}\Big)\le\log\Big(1+\frac2x\Big),\qquad
  \int_0^\infty\varphi(x)\,dx=\zeta(2)+\big(1-2^{-1}\big)\zeta(2)=\frac{\pi^2}{4}.
\end{equation}
For a row $\rho$, a set $I$ of rows and $\gamma>0$, $\Theta^{(\gamma)}_\rho(I):=\sum_{i\in I\smallsetminus\{\rho\}}
\varphi(\gamma\abs{w_\rho-w_i})$; it increases with $I$ and decreases in $\gamma$.

\subsection{Cited facts}\label{apx:cited}
\begin{enumerate}[label=(F\arabic*)]
\item\label{apx:F:desc} \emph{Descartes' rule} \cite[Part~V, Ch.~1]{PolyaSzego}. If $e_1<\dots<e_n$ are real and
  $(\alpha_1,\dots,\alpha_n)\in\R^n\smallsetminus0$, then $u\mapsto\sum_k\alpha_ku^{e_k}$ has at most as many zeros in
  $(0,\infty)$, counted with multiplicity, as the sequence $(\alpha_k)$ has sign changes (zero terms deleted). In
  particular it has at most $n-1$ positive zeros, so $\det[x_i^{e_k}]\ne0$ for distinct $x_i>0$ and distinct real $e_k$.
\item\label{apx:F:hciz} \emph{HCIZ} \cite{HarishChandra57,ItzyksonZuber80}. For $a,b\in\R^N$ with distinct entries,
  \[
    \det[e^{a_ib_k}]_{i,k=1}^N=\Big(\prod_{p=1}^{N-1}p!\Big)^{-1}V(a)V(b)\int_{U(N)}\exp\Big(\sum_{i,k}a_ib_k
    \abs{U_{ik}}^2\Big)\,dU,
  \]
  $V(a)=\prod_{i<k}(a_k-a_i)$, $dU$ the normalised Haar measure.
\item\label{apx:F:birk} \emph{Birkhoff--von Neumann} \cite{Birkhoff46}. Every doubly stochastic matrix is a convex
  combination of permutation matrices.
\item\label{apx:F:bialt} \emph{Bialternant formula} \cite[Ch.~I, (3.1)]{Macdonald95}. For integers
  $0\le\beta_1<\dots<\beta_N$ and indeterminates $u_1,\dots,u_N$,
  $\det[u_k^{\beta_i}]_{i,k}=\prod_{k<l}(u_l-u_k)\cdot s_\lambda(u_1,\dots,u_N)$ with
  $\lambda_i=\beta_{N+1-i}-(N-i)$, and the Schur polynomial $s_\lambda$ has nonnegative integer coefficients.
\end{enumerate}

\subsection{Laplace terms and degree}\label{apx:degree}

\begin{lemma}\label{apx:lem:laplace}
\lab{Proved}
\begin{enumerate}[label=(\alph*)]
\item With $\epsilon_\pi=\pm1$ and $e(\pi):=\sum_jd_j\sum_{i\in R_j}r_i$,
  \[
    \Delta(R,K)=\sum_{\pi\in\Pi}\epsilon_\pi\prod_j\det[2^{a_ic_k}3^{b_ic_k}]_{i\in R_j,k\in C_j}\cdot x^{e(\pi)},
  \]
  and the $\pi$-term has absolute value $LT_\pi$ at $x=(2^t,3^t)$.
\item $\khat_\Delta(t)\le\log\#\Pi+\max_{\pi\in\Pi}\log\big(LT_\pi/\abs{\Delta(x)}\big)$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Expand along the column blocks $C_0,\dots,C_{K'-1}$ (generalised Laplace expansion). In block $j$ the entry in row
$i$ is $2^{a_ic_k}3^{b_ic_k}x^{d_jr_i}$; take $x^{d_jr_i}$ out of each row of the block. At $x$,
$2^{a_ic_k}3^{b_ic_k}(2^t)^{a_id_k}(3^t)^{b_id_k}=e^{w_is_k}=y_i^{s_k}$, so the $\pi$-term has absolute value
$\prod_jM(R_j;X_j)$.
(b) $\Pt_\Delta=\Delta(R,K)/(c\,x^{e_{\min}})$, and the common factor cancels in $\khat$. Each coefficient of
$\Delta(R,K)$ is the sum of the coefficients of the $\pi$ with that exponent, so by the triangle inequality and
$\ell^2\le\ell^1$ the $\ell^2$ norm of the terms at $x$ is $\le\sum_\pi LT_\pi\le\#\Pi\cdot\max_\pi LT_\pi$.
\end{proof}

\begin{lemma}[Degree]\label{apx:lem:degree}
\lab{Proved}
\begin{enumerate}[label=(\alph*)]
\item $\Dtot(\Pt_\Delta)=\sum_{k=1}^{K'-1}\delta d_k\,E_k\ \ge\ \Sigma_E$.
\item $E_k\ge1$ and $m'_k\le2E_k+\frac12\le\frac52E_k$ for every split; hence $\Sigma_m\le\frac52\Sigma_E$ and
  $K'-1\le\Sigma_E$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) For a linear form $\ell$ on $\Z^2$ and $\pi\in\Pi$, put $U_k(\pi):=R_k\cup\dots\cup R_{K'-1}$ (so
$\abs{U_k}=N-P_k$) and $\ell(U):=\sum_{i\in U}\ell(r_i)$. Abel summation gives
\begin{equation}\label{apx:eq:abel}
  \ell(e(\pi))=d_0\sum_i\ell(r_i)+\sum_{k=1}^{K'-1}\delta d_k\,\ell(U_k(\pi)).
\end{equation}
Since $\delta d_k>0$, $\ell(e(\pi))\le d_0\sum_i\ell(r_i)+\sum_k\delta d_k\,\mathrm{top}_{N-P_k}(\ell)$. If $\ell$ is
injective on the rows, equality holds iff every $U_k(\pi)$ is the set of the $N-P_k$ rows with the largest $\ell$; these
sets are nested, so equality holds for exactly one $\pi_\ell\in\Pi$. If $e(\pi)=e(\pi_\ell)$ then $\ell(e(\pi))$ is maximal and $\pi=\pi_\ell$. So the
coefficient of $x^{e(\pi_\ell)}$ in Lemma~\ref{apx:lem:laplace}(a) is the single term
$\pm\prod_j\det[y_i^{c_k}]_{i\in R_j,k\in C_j}$ (as $2^{a_ic_k}3^{b_ic_k}=y_i^{c_k}$), nonzero by \ref{apx:F:desc}:
$e(\pi_\ell)$ lies in the support of $\Delta(R,K)$.
Take $\ell_\pm:=(\pm1,\varepsilon)$ with $\varepsilon>0$ irrational and $\varepsilon\max_{i,i'}\abs{b_i-b_{i'}}<1$.
Then $\ell_+$ ($\ell_-$) orders rows with different $a$ by increasing (decreasing) $a$, so its top-$M$ set has $a$-sum
$\mathrm{top}_M(a)$ (resp.\ $\mathrm{bot}_M(a)$). By \eqref{apx:eq:abel} with $\ell(r)=a$ and the same inequality,
$e(\pi_{\ell_+})_1=d_0\sum a_i+\sum_k\delta d_k\mathrm{top}_{N-P_k}(a)$ is the largest first coordinate of any $e(\pi)$,
and $e(\pi_{\ell_-})_1=d_0\sum a_i+\sum_k\delta d_k\mathrm{bot}_{N-P_k}(a)$ the smallest. The support of
$\Delta(R,K)$ lies in $\{e(\pi)\}$ and contains both, and dividing by $c\,x^{e_{\min}}$ does not change spans; so by
\eqref{apx:eq:topbot} $D_m(\Pt_\Delta)=\sum_k\delta d_kE_a(m'_k)$. The same with $(\varepsilon,\pm1)$ gives
$D_n=\sum_k\delta d_kE_b(m'_k)$. Add, and use $\delta d_k\ge1$.
(b) Each summand of $E(m)$ is a nonnegative integer, nonincreasing in $q$. If the $q$-th summand vanishes, the
$N+2-2q$ rows of $a$-rank $q,\dots,N+1-q$ share one value of $a$, and $N+2-2q$ rows share one value of $b$; two
distinct rows cannot share both, so $2(N+2-2q)-N\le1$, i.e.\ $4q\ge N+3$. Hence $E(m)\ge\min(m,\lceil(N+3)/4\rceil-1)$.
For $m=m'_k\ge1$ this gives $E_k\ge1$ (as $N\ge2$), and $E_k\ge(2m'_k-1)/4$: if $m'_k\le\lceil(N+3)/4\rceil-1$ then
$E_k\ge m'_k$, and otherwise $E_k\ge(N+3)/4-1\ge(2m'_k-1)/4$ because $m'_k\le N/2$. So
$m'_k\le2E_k+\frac12\le\frac52E_k$. Finally $\Sigma_E\ge K'-1$ since each $E_k\ge1$.
\end{proof}

\subsection{Adding one column}\label{apx:onecol}

Throughout this subsection $x_1<\dots<x_n$ are positive \emph{nodes} ($n\ge1$), $X$ is a set of $n$ distinct reals and
$\sigma\in\R\smallsetminus X$.

\begin{lemma}[Interpolation remainder]\label{apx:lem:interp}
\lab{Proved}
\begin{enumerate}[label=(\alph*)]
\item There is a unique $P_X\in\operatorname{span}\{u^x:x\in X\}$ with $P_X(x_i)=x_i^\sigma$ $(i\le n)$. The remainder
  $\mathcal E_X(u):=u^\sigma-P_X(u)$ has $n+1$ nonzero coefficients, alternating in sign in the order of the exponents;
  its positive zeros are exactly $x_1,\dots,x_n$, all simple. Hence, for $u>0$ not a node,
  $\operatorname{sgn}\mathcal E_X(u)=\varepsilon_X(-1)^{\#\{i:\,x_i>u\}}$, where
  $\varepsilon_X:=(-1)^{\#\{x\in X:\,x>\sigma\}}$ is the sign of the coefficient of the largest exponent.
\item For every $y>0$ that is not a node,
  $M(\{x_1,\dots,x_n,y\};X\cup\{\sigma\})=M(\{x_1,\dots,x_n\};X)\cdot\abs{\mathcal E_X(y)}$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Existence and uniqueness: $\det[x_i^x]\ne0$ by \ref{apx:F:desc}. $\mathcal E_X$ is a generalised polynomial with
exponents $X\cup\{\sigma\}$, not identically zero (its $u^\sigma$-coefficient is $1$), with the $n$ zeros $x_i$. By
\ref{apx:F:desc} its $n+1$ coefficients have at least $n$ sign changes, so all are nonzero and they alternate; and it
has at most $n$ positive zeros with multiplicity, so it has no others and each $x_i$ is simple. A continuous function
with only simple zeros changes sign exactly at them; as $u\to\infty$ the sign is that of the coefficient of the largest
exponent, which by alternation is $(-1)^{\#\{x\in X:x>\sigma\}}$ times the sign $+1$ at $u^\sigma$.
(b) Order the rows $x_1,\dots,x_n,y$ and the columns $X,\sigma$, and let $A=[x_i^x]$, $\beta=(x_i^\sigma)_i$,
$c=(y^x)_x$. The coefficient vector of $P_X$ is $A^{-1}\beta$, and the bordered determinant is
$\det A\cdot(y^\sigma-c^{\mathsf T}A^{-1}\beta)=\det A\cdot\mathcal E_X(y)$.
\end{proof}

\begin{lemma}[Diagonal bound]\label{apx:lem:hadamard}
\lab{Proved} If $x_1<\dots<x_n$ are positive and $e_1<\dots<e_n$ real, then $M(\{x_i\};\{e_k\})\le\prod_ix_i^{e_i}$.
\end{lemma}
\begin{proof}
Induction on $n$; $n=1$ is trivial. For $n\ge2$ apply Lemma~\ref{apx:lem:interp} with nodes $x_1,\dots,x_{n-1}$,
$X=\{e_1,\dots,e_{n-1}\}$, $\sigma=e_n$ and $y=x_n$: it suffices to show $0<\mathcal E_X(x_n)<x_n^{e_n}$. Write
$\mathcal E_X(u)=u^{e_n}-\sum_{k<n}\alpha_ku^{e_k}$ (all $\alpha_k\ne0$) and $H(v):=v^{e_n}\mathcal E_X(1/v)=1-\sum_{k<n}
\alpha_kv^{f_k}$, $f_k:=e_n-e_k>0$. Then $H(v)\to1$ as $v\to0^+$, and $H$ vanishes at $v_i:=1/x_i$ ($i<n$), the
smallest of which is $v_{n-1}$. By Rolle, $H'$ has a zero between any two consecutive $v_i$, i.e.\ at least $n-2$
zeros in $(v_{n-1},v_1)$; $H'(v)=-\sum_{k<n}\alpha_kf_kv^{f_k-1}$ has $n-1$ nonzero terms, so by \ref{apx:F:desc} it
has no other positive zero. Hence $H$ is strictly monotone on $(0,v_{n-1}]$, from $1$ down to $0$, and
$H(1/x_n)\in(0,1)$ since $1/x_n<v_{n-1}$. This is $0<\mathcal E_X(x_n)<x_n^{e_n}$.
\end{proof}

\begin{lemma}[Compression at every node]\label{apx:lem:compress}
\lab{Proved; it is a pointwise case of the Pinkus--Smith comparison lemma} Let $c\in X$, let $c'\notin X\cup\{\sigma\}$
lie strictly between $c$ and $\sigma$, and $X':=(X\smallsetminus\{c\})\cup\{c'\}$. Then
$\abs{\mathcal E_{X'}(y)}<\abs{\mathcal E_X(y)}$ for every $y>0$ that is not a node.
\end{lemma}
\begin{proof}
$D:=\mathcal E_X-\mathcal E_{X'}=P_{X'}-P_X$ lies in $\operatorname{span}\{u^x:x\in X\cup\{c'\}\}$ ($n+1$ exponents)
and vanishes at the $n$ nodes. It is not identically zero: otherwise $P_X=P_{X'}$ would lie in the span of
$X\smallsetminus\{c\}$, and $u^\sigma-P_X$ would be a generalised polynomial with $n$ terms and $n$ positive zeros,
contradicting \ref{apx:F:desc}. As in Lemma~\ref{apx:lem:interp}(a), the coefficients of $D$ alternate and are nonzero, its
positive zeros are exactly the nodes and are simple, and $\operatorname{sgn}D(u)=\varepsilon_D(-1)^{\#\{i:x_i>u\}}$
off the nodes, $\varepsilon_D$ the sign of its top coefficient. Likewise for $\mathcal E_{X'}$, with
$\varepsilon_{X'}=\varepsilon_X$ because $c'$ and $c$ lie on the same side of $\sigma$. We show $\varepsilon_D=\varepsilon_X$.
The coefficient of $u^c$ in $D$ equals that in $\mathcal E_X$ ($P_{X'}$ has no $u^c$ term), whose sign is
$\varepsilon_X(-1)^{\#\{x\in X\cup\{\sigma\}:x>c\}}$. By alternation in $D$,
$\varepsilon_D=\varepsilon_X(-1)^{\#\{x\in X\cup\{\sigma\}:x>c\}+\#\{x\in X\cup\{c'\}:x>c\}}$. The two sets differ only in
$\sigma$ versus $c'$, and $\sigma>c$ iff $c'>c$. So $\varepsilon_D=\varepsilon_X=\varepsilon_{X'}$: at every $y$ off the
nodes $D(y)$ and $\mathcal E_{X'}(y)$ have the same sign, and
$\abs{\mathcal E_X(y)}=\abs{\mathcal E_{X'}(y)}+\abs{D(y)}>\abs{\mathcal E_{X'}(y)}$ (here $D(y)\ne0$).
\end{proof}

\begin{lemma}[Stieltjes representation]\label{apx:lem:stieltjes}
\lab{Proved} Let $0<z_1<\dots<z_n$, $\omega(u):=\prod_i(u-z_i)$ and $-1<\sigma<n-1$. Then
\[
  \sum_{r=1}^n\frac{z_r^\sigma}{\omega'(z_r)}=(-1)^n\,\frac{\sin\pi\sigma}{\pi}\int_0^\infty\frac{v^\sigma\,dv}{\prod_i(v+z_i)}.
\]
\end{lemma}
\begin{proof}
$F(z):=z^\sigma/\omega(z)$ (principal branch) is meromorphic on $\C\smallsetminus(-\infty,0]$ with simple poles at the
$z_r$, of residues $z_r^\sigma/\omega'(z_r)$. Integrate over the boundary of
$\{\epsilon<\abs z<\varrho\}\smallsetminus(-\infty,0]$. The circle $\abs z=\varrho$ contributes $O(\varrho^{\sigma+1-n})\to0$
($\sigma<n-1$) and the circle $\abs z=\epsilon$ contributes $O(\epsilon^{\sigma+1})\to0$ ($\sigma>-1$). On the two banks
$z=ve^{\pm i\pi}$ the contributions add up to $(e^{i\pi\sigma}-e^{-i\pi\sigma})\int_\epsilon^\varrho v^\sigma/\omega(-v)\,dv$.
Dividing by $2\pi i$ and using $\omega(-v)=(-1)^n\prod_i(v+z_i)$ gives the identity.
\end{proof}

\begin{lemma}[Bound at one node]\label{apx:lem:node}
\lab{Proved} Let $0<z_1<\dots<z_n$ $(n\ge2)$, $X=\{0,1,\dots,n-2\}$, $\sigma\in(-1,n-1)\smallsetminus\Z$, and $r\le n$. With
the nodes $\{z_i:i\ne r\}$,
\[
  \abs{\mathcal E_X(z_r)}\ \ge\ \frac{\abs{\sin\pi\sigma}}{\pi n}\,e^{-\Theta_r}\,z_r^\sigma,\qquad
  \Theta_r:=\sum_{i\ne r}\varphi\big(\abs{\log z_r-\log z_i}\big).
\]
\end{lemma}
\begin{proof}
Let $D(\sigma):=\det[z_i^0,\dots,z_i^{n-2},z_i^\sigma]_{i\le n}$ and $T_q:=z_q^\sigma/\omega'(z_q)$, where
$\omega(u):=\prod_i(u-z_i)$. Expanding along the last column and using
$(-1)^{r+n}V(z\smallsetminus z_r)=V(z)/\omega'(z_r)$ gives $D(\sigma)=V(z)\sum_qT_q$.
By Lemma~\ref{apx:lem:interp}(b) and Lemma~\ref{apx:lem:stieltjes} (substituting $v=e^\xi$),
\[
  \abs{\mathcal E_X(z_r)}=\frac{\abs{D(\sigma)}}{\abs{V(z\smallsetminus z_r)}}=\abs{\omega'(z_r)}\Big|\sum_qT_q\Big|,\qquad
  \Big|\sum_qT_q\Big|=\frac{\abs{\sin\pi\sigma}}{\pi}\int_\R e^{G(\xi)}d\xi,
\]
with $G(\xi):=(\sigma+1)\xi-\sum_i\log(e^\xi+z_i)$.
Since $G'(\xi)=\sigma+1-\sum_ie^\xi/(e^\xi+z_i)\in(\sigma+1-n,\sigma+1)\subset(-n,n)$, we have
$G(\xi)\ge G(\xi_r)-n\abs{\xi-\xi_r}$ for $\xi_r:=\log z_r$, hence $\int e^G\ge\frac2ne^{G(\xi_r)}$. Finally
\[
  e^{G(\xi_r)}=\frac{z_r^{\sigma+1}}{\prod_i(z_r+z_i)}=\frac{z_r^\sigma}{2\prod_{i\ne r}\abs{z_r-z_i}}
  \prod_{i\ne r}\frac{\abs{z_r-z_i}}{z_r+z_i}=\frac{\abs{T_r}}2\,e^{-\Theta_r},
\]
because $\abs{z_r-z_i}/(z_r+z_i)=\tanh(\abs{\log z_r-\log z_i}/2)$. Multiply by $\abs{\omega'(z_r)}$:
$\abs{\omega'(z_r)}\abs{T_r}=z_r^\sigma$.
\end{proof}

\begin{proposition}[Telescoping]\label{apx:prop:telescope}
\lab{Proved} Let $X_0,\dots,X_{K'-1}$ be disjoint finite sets of reals with $\abs{X_j}=n_j$, let $\pi\in\Pi$, let $b$ be
an index and $j_1,\dots,j_{K'-1}$ an ordering of the other indices. Starting from $(R_b,X_b)$, add for
$i=1,\dots,K'-1$ and $m=1,\dots,n_{j_i}$ the $m$-th smallest row of $R_{j_i}$ (in $w$) together with the $m$-th
smallest element of $X_{j_i}$. At a step adding $(\rho,s)$ to the current rows $R'$ and exponents $X'$, let $N':=
\abs{R'}+1$, let $d_\mp$ be the distances from $s$ to the nearest element of $X'$ below and above ($+\infty$ if none),
\[
  \gamma':=\min\big(1,\ \min\{\abs{x-x'}:x\ne x'\in X'\},\ d_-+d_+\big),
\]
and let $\vartheta$ be the point of $[\max(0,1-d_+/\gamma'),\min(1,d_-/\gamma')]$ nearest to $\frac12$. Then
\[
  M\Big(R;\bigcup_jX_j\Big)\ \ge\ \prod_jM(R_j;X_j)\cdot\prod_{\text{steps}}\frac{\sin\pi\vartheta}{\pi N'}\,
  e^{-\Theta^{(\gamma')}_\rho(R')}.
\]
\end{proposition}
\begin{proof}
\emph{Telescoping.} By Lemma~\ref{apx:lem:interp}(b) with the nodes $\{y_i:i\in R'\}$, each step multiplies $M$ by
$\abs{\mathcal E_{X'}(y_\rho)}$ (remainder of $u^s$), so $M(R;\cup_jX_j)=M(R_b;X_b)\prod_{\text{steps}}
\abs{\mathcal E_{X'}(y_\rho)}$.

\emph{One step.} The interval defining $\vartheta$ is nonempty because $\gamma'\le d_-+d_+$, and $\vartheta\in(0,1)$
because $d_\mp>0$. Let $e_1>e_2>\dots>e_{n_-}$ be the elements of $X'$ below $s$ and $f_1<\dots<f_{n_+}$ those above,
and set $e^\ast_q:=s-\gamma'\vartheta-\gamma'(q-1)$, $f^\ast_q:=s+\gamma'(1-\vartheta)+\gamma'(q-1)$. Then
$e_q\le e_q^\ast<s<f_q^\ast\le f_q$: indeed $e_1=s-d_-\le s-\gamma'\vartheta$ (as $\vartheta\le d_-/\gamma'$), and
$e_q\le e_{q-1}-\gamma'\le e^\ast_{q-1}-\gamma'=e^\ast_q$ since the gaps of $X'$ are $\ge\gamma'$; symmetrically above,
using $\vartheta\ge1-d_+/\gamma'$. Move $e_1,e_2,\dots$ and then $f_1,f_2,\dots$ to their targets, one at a time. When $e_q$
moves (if $e_q\ne e_q^\ast$), the current exponents are $e^\ast_1,\dots,e^\ast_{q-1},e_q,\dots,e_{n_-},f_1,\dots$, and
$e^\ast_q$ lies strictly between $e_q$ and $s$ and is not among them; likewise for the $f_q$. By
Lemma~\ref{apx:lem:compress} at $y=y_\rho$, $\abs{\mathcal E_{X'}(y_\rho)}\ge\abs{\mathcal E_{X''}(y_\rho)}$ for the final set
\[
  X''=\{L+\gamma'k:\ 0\le k\le n-1\},\qquad L:=s-\gamma'\vartheta-\gamma'(n_--1),\quad n:=\abs{X'}=N'-1,
\]
and $s=L+\gamma'\sigma'$ with $\sigma':=n_--1+\vartheta\in(-1,N'-1)\smallsetminus\Z$, $\abs{\sin\pi\sigma'}=\sin\pi\vartheta$.
Put $z_i:=y_i^{\gamma'}$. Since $y^{L+\gamma'k}=y^Lz^k$, dividing the interpolation conditions by $y_i^L$ shows
$\mathcal E_{X''}(y)=y^L\mathcal E^{z}(y^{\gamma'})$, where $\mathcal E^z$ is the remainder of $z^{\sigma'}$ for the exponents
$\{0,\dots,N'-2\}$ at the nodes $\{z_i:i\in R'\}$. Lemma~\ref{apx:lem:node} with the $N'$ points
$\{z_i:i\in R'\cup\{\rho\}\}$ and $r=\rho$ gives
\[
  \abs{\mathcal E_{X'}(y_\rho)}\ge y_\rho^L\,\frac{\sin\pi\vartheta}{\pi N'}e^{-\Theta^{(\gamma')}_\rho(R')}z_\rho^{\sigma'}
  =\frac{\sin\pi\vartheta}{\pi N'}e^{-\Theta^{(\gamma')}_\rho(R')}\,y_\rho^{s},
\]
because $\varphi(\abs{\log z_\rho-\log z_i})=\varphi(\gamma'\abs{w_\rho-w_i})$.

\emph{Diagonal terms.} For $j\ne b$ the steps of line $j$ contribute $\prod_my_{\rho_m}^{s_m}$, with $\rho_m$, $s_m$
the $m$-th smallest row and exponent of line $j$; this is $\ge M(R_j;X_j)$ by Lemma~\ref{apx:lem:hadamard}.
\end{proof}

\subsection{Shifting all lines at once}\label{apx:shift}

For $\mu\in\R^{K'}$ let $s_k(\mu):=s_k+\mu_j$ for $k\in C_j$, $X_j(\mu):=X_j+\mu_j$, and assume that the positions are
distinct at $\mu$ (as at $0$). Write $M(\mu):=M(R;\cup_jX_j(\mu))$ and $LT_\pi(\mu):=\prod_jM(R_j;X_j(\mu))$.

\begin{lemma}[One-shot shift]\label{apx:lem:shift}
\lab{Proved; Lit: HCIZ, Birkhoff--von Neumann} For every $\pi\in\Pi$,
\[
  \log\frac{LT_\pi(0)}{M(0)}\le\log\frac{LT_\pi(\mu)}{M(\mu)}+\sum_{\{k,k'\}}\log\frac{\abs{s_k(\mu)-s_{k'}(\mu)}}
  {\abs{s_k-s_{k'}}}+\mathcal W_\pi(\mu),
\]
the sum over unordered pairs of columns on different lines, where the quantity
$\mathcal W_\pi(\mu):=\max_{\pi'\in\Pi}\sum_j\mu_jW_{\pi'}(j)-\sum_j\mu_jW_\pi(j)$ satisfies
\[
  0\le\mathcal W_\pi(\mu)\le\sum_{k=1}^{K'-1}\abs{\mu_k-\mu_{k-1}}\big(\log2\cdot E_a(m'_k)+\log3\cdot E_b(m'_k)\big).
\]
\end{lemma}
\begin{proof}
By \ref{apx:F:hciz} with $a=w$ and $b=s(\mu)$, $M(\mu)=c_N\abs{V(w)}\abs{V(s(\mu))}\,I(\mu)$ with $c_N>0$ and
$I(\mu):=\int_{U(N)}\exp(\sum_{i,k}w_is_k(\mu)q_{ik})\,dU>0$, $q_{ik}:=\abs{U_{ik}}^2$. Now
$\sum_{i,k}w_is_k(\mu)q_{ik}=\sum_{i,k}w_is_kq_{ik}+\Lambda(q)$ with $\Lambda(q):=\sum_{i,k}\mu_{j(k)}w_iq_{ik}$, $j(k)$
the line of $k$. The matrix $q$ is doubly stochastic ($U$ is unitary), so by \ref{apx:F:birk} $q=\sum_\varpi
\theta_\varpi P_\varpi$, a convex combination of permutation matrices ($P_\varpi$ has its ones at $(i,\varpi(i))$). For
a permutation $\varpi$ of $\{1,\dots,N\}$, $\Lambda(P_\varpi)=\sum_i\mu_{j(\varpi(i))}w_i=\sum_j\mu_jW_{\pi'}(j)$ for the
row partition $\pi'$ with $R'_j:=\varpi^{-1}(C_j)$, which lies in $\Pi$. Hence $\Lambda(q)\le\widehat W:=\max_{\pi'}\sum_j\mu_jW_{\pi'}(j)$
pointwise in $U$, and $I(\mu)\le e^{\widehat W}I(0)$. Same-line differences of positions do not change, so
$\abs{V(s(\mu))}/\abs{V(s)}=\prod_{\{k,k'\}}\abs{s_k(\mu)-s_{k'}(\mu)}/\abs{s_k-s_{k'}}$ over cross pairs. Therefore
$M(\mu)/M(0)\le e^{\widehat W}\prod_{\{k,k'\}}(\cdots)$. On the other side each block of $LT_\pi$ has all its columns
moved by $\mu_j$, and row $i\in R_j$ of the block acquires the factor $e^{w_i\mu_j}$: $LT_\pi(\mu)=LT_\pi(0)
e^{\sum_j\mu_jW_\pi(j)}$. Combining the two gives the inequality.

For the bound on $\mathcal W$, write $\mu_j=\mu_0+\sum_{k\le j}(\mu_k-\mu_{k-1})$. For every $\pi'$, as in
\eqref{apx:eq:abel}, $\sum_j\mu_jW_{\pi'}(j)=\mu_0\sum_iw_i+\sum_k(\mu_k-\mu_{k-1})W(U_k(\pi'))$ with $\abs{U_k(\pi')}=
N-P_k$. So $\sum_j\mu_j(W_{\pi'}(j)-W_\pi(j))\le\sum_k\abs{\mu_k-\mu_{k-1}}(\mathrm{top}_{N-P_k}(w)-\mathrm{bot}_{N-P_k}(w))$,
and by the analogue of \eqref{apx:eq:topbot} for $w$, $\mathrm{top}_M(w)-\mathrm{bot}_M(w)=\sum_{q\le m}(w_{(N+1-q)}-w_{(q)})$,
$m=\min(M,N-M)$. The sum of the $m$ largest $w_i$ is at most $\log2\cdot\mathrm{top}_m(a)+\log3\cdot\mathrm{top}_m(b)$, and
the sum of the $m$ smallest is at least $\log2\cdot\mathrm{bot}_m(a)+\log3\cdot\mathrm{bot}_m(b)$, whence the bound.
\end{proof}

\begin{remark}
The extremality of a linear function of $(\abs{U_{ik}}^2)$ at permutation matrices is the device of
\cite[proof of Prop.~5.10]{KhareTao} and \cite[\S2]{Floater26}. The bound on $I(\mu)/I(0)$ does not depend on $\pi$;
$\pi$ enters only through the exact identity for $LT_\pi(\mu)$. Only the endpoint configurations need distinct positions.
\end{remark}

\begin{lemma}[Pair term]\label{apx:lem:pair}
\lab{Proved} If $\abs{\mu_j-\mu_l}<1$, then for the lines $j\ne l$,
\[
  \sum_{k\in C_j,\,k'\in C_l}\log\frac{\abs{s_k(\mu)-s_{k'}(\mu)}}{\abs{s_k-s_{k'}}}\le\min(n_j,n_l)\Big[2\log
  \Big(1+\frac1{\gamma_{jl}}\Big)+2\log\max(n_j,n_l)\Big].
\]
\end{lemma}
\begin{proof}
Each term is $\le\log((\abs D+1)/\abs D)=\log(1+1/\abs D)$, $D:=s_k-s_{k'}$. By symmetry let $n_j\le n_l$, and fix
$k\in C_j$. The differences $D=s_k-s_{k'}$, $k'\in C_l$, lie in one coset $\theta+\Z$ with $\theta\equiv(d_j-d_l)t$, at
distinct points; so the positive ones are $\ge\theta_0,\theta_0+1,\dots$ and the negative ones $\le-(1-\theta_0),-(2-\theta_0),\dots$,
with $\min(\theta_0,1-\theta_0)=\gamma_{jl}$. Each side has at most $n_l$ terms, so the sum over $k'$ is
$\le2[\log(1+1/\gamma_{jl})+\sum_{q=1}^{n_l-1}\log(1+1/q)]=2\log(1+1/\gamma_{jl})+2\log n_l$. Sum over the $n_j$
columns $k\in C_j$.
\end{proof}

\subsection{Two counting lemmas}\label{apx:count}

\begin{lemma}[Tails against splits]\label{apx:lem:tails}
\lab{Proved} With the notation of \S\ref{apx:notation} ($K'\ge2$):
\begin{enumerate}[label=(\alph*)]
\item for every $c\in[0,\infty]$,
  $\displaystyle\sum_{r=1}^{K'-1}\min(\tau_r,c,N_2)\le\frac{10}3\sum_{k=1}^{K'-1}\min(m'_k,c)$;
\item if $F:\{0,\dots,N_2\}\to\R$ is nondecreasing and concave with $F(0)=0$, then
  \[
    \sum_rF(\min(\tau_r,N_2))\le\frac{10}3\sum_kF(m'_k);\qquad\text{in particular}\quad
    \sum_r\widetilde E(\tau_r)\le\frac{10}3\Sigma_E;
  \]
\item $\sum_{j<l}\min(n_j,n_l)=\sum_{r=1}^{K'-1}\tau_r\le10\,\Sigma_m$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Put $c':=\min(c,N_2)$. For $\theta\in(0,N_2]$ let $A(\theta):=\#\{r:\tau_r\ge\theta\}$ and
$B(\theta):=\#\{k:2m'_k\ge\theta\}$. Then $\sum_r\min(\tau_r,c')=\int_0^{c'}A$ and
$\int_0^{c'}B=\sum_k\min(2m'_k,c')\le2\sum_k\min(m'_k,c)$. Fix $\theta$. The splits with $2m'_k<\theta$ are those with
$P_k<\theta/2$, an initial run $k=1,\dots,\alpha$, and those with $N-P_k<\theta/2$, a final run of length $\alpha'$;
the runs are disjoint since $N\ge2\theta$. So $B(\theta)=K'-1-\alpha-\alpha'$. The lines $0,\dots,\alpha-1$ have total
size $P_\alpha<\theta/2$ (if $\alpha\ge1$), and the last $\alpha'$ lines have total size $<\theta/2$; these
$\alpha+\alpha'$ lines are distinct.
\emph{If $b$ is not among them,} they are $\alpha+\alpha'$ non-base lines of total size $<\theta$, so $\tau_{\alpha+\alpha'}<
\theta$, $\#\{r:\tau_r<\theta\}\ge\alpha+\alpha'$ and $A(\theta)\le B(\theta)$.
\emph{If $b$ is among them,} then $n_b<\theta/2$ and the other $\alpha+\alpha'-1$ lines give $A(\theta)\le B(\theta)+1$.
This case needs $2n_b<\theta\le N_2\le N/2$, so it occurs only if $n_b<N/4$, and then contributes at most
$(c'-2n_b)^+\le\min(c,N/2)$ to $\int_0^{c'}A-\int_0^{c'}B$.
Suppose $n_b<N/4$, so every line has size $<N/4$. Let $\ell$ be the line with $P_\ell<N/2\le P_{\ell+1}$ ($P_0:=0$,
$P_{K'}:=N$). Line $0$ ends at $n_0<N/2$ and line $K'-1$ starts at $N-n_{K'-1}>N/2$, so $1\le\ell\le K'-2$, and both
boundaries $P_\ell$ and $P_{\ell+1}$ of line $\ell$ are splits, with $m'_\ell+m'_{\ell+1}=P_\ell+(N-P_{\ell+1})=N-n_\ell$.
The nearer boundary $k^\ast$ therefore has $m'_{k^\ast}\ge(N-n_\ell)/2>3N/8$, and
$\min(c,N/2)\le\frac43\min(c,3N/8)\le\frac43\min(c,m'_{k^\ast})$. Altogether
$\int_0^{c'}A\le(2+\frac43)\sum_k\min(m'_k,c)$.
(b) For integers $0\le m\le N_2$, $F(m)=\sum_{c=1}^{N_2}\alpha_c\min(m,c)$ with $\alpha_c:=\Delta_c-\Delta_{c+1}\ge0$,
$\Delta_c:=F(c)-F(c-1)$, $\Delta_{N_2+1}:=0$ (Abel summation; $\alpha_c\ge0$ by concavity and, for $c=N_2$, by
monotonicity). Since $m'_k\le N_2$, apply (a) for each $c$ and sum with the weights $\alpha_c$. For $F=E$ the left side
is $\sum_r\widetilde E(\tau_r)$ and the right side $\frac{10}3\Sigma_E$.
(c) The pairs containing $b$ give $\sum_r\nu_r=\tau_{K'-1}$; a pair of non-base lines of ranks $r<r'$ gives $\nu_r$, and
$\sum_{r<r'}\nu_r=\sum_{r\le K'-2}\tau_r$. Since $\tau_r\le N-1\le3N_2$, $\tau_r\le3\min(\tau_r,N_2)$; apply (a) with
$c=\infty$.
\end{proof}

\begin{remark}
In (a) the nearer boundary of line $\ell$ is needed: the left boundary alone can have $m'<3N/8$ (sizes
$(1,4,4,1,4,4)$: $N=18$, line $\ell$ occupies $(5,9]$, and the left boundary has $m'=5<27/4$). The constant $\frac{10}3$
is not sharp: the sizes $(1^q,2q,1^q)$ with $c=2q$ give the ratio $(2q+1)/(q+1)\to2$.
\end{remark}

Cut $\R$ into the half-open windows $\mathbf W_\ell:=[x_0+\ell\omega,x_0+(\ell+1)\omega)$, $\ell\in\Z$, of width
$\omega:=\log2$ (any origin $x_0$), let $\eta_\ell$ be the number of rows $i$ with $w_i\in\mathbf W_\ell$, and $\ell(i)$ the
window of row $i$. For $m\ge0$ put
\[
  \bar F(m):=4.5\min\big(E_a(\min(m,N_2)),E_b(\min(m,N_2))\big)+m\ \le\ 2.25\,\widetilde E(m)+m.
\]

\begin{lemma}[Windows]\label{apx:lem:window}
\lab{Proved} Let $T$ be a set of $m$ rows and $m_\ell:=\#\{i\in T:\ell(i)=\ell\}$. Then
$\sum_\ell m_\ell\eta_{\ell+j}\le(1+[j\ne0])\,\bar F(m)$ for every $j\in\Z$.
\end{lemma}
\begin{proof}
Two rows in one window have $\abs{w_i-w_{i'}}<\log2$; if $a_i=a_{i'}$ then $\abs{w_i-w_{i'}}\ge\log3$, and if
$b_i=b_{i'}$ then $\abs{w_i-w_{i'}}\ge\log2$. So the rows of a window have distinct $a$ and distinct $b$.
\emph{Claim:} if $0\le q_\ell\le\eta_\ell$ are integers with $\sum_\ell q_\ell\le m$, then $\sum_\ell q_\ell\eta_\ell\le\bar F(m)$.
For a window with $\eta_\ell\ge2$ and $q_\ell\ge1$ let $p_\ell:=\min(q_\ell,\lfloor\eta_\ell/2\rfloor)\ge1$, and let
$T_\ell$, $U_\ell$ be its $p_\ell$ rows with the largest and with the smallest $a$ (disjoint). For $p$ of $n$ distinct
integers, top-$p$ minus bottom-$p$ is $\ge p(n-p)$, so $\sum_{T_\ell}a-\sum_{U_\ell}a\ge p_\ell(\eta_\ell-p_\ell)$. The unions
$T:=\bigcup T_\ell$, $U:=\bigcup U_\ell$ are disjoint of size $P:=\sum p_\ell\le\min(m,N_2)$, so
$\sum_Ta-\sum_Ua\le\mathrm{top}_P(a)-\mathrm{bot}_P(a)=E_a(P)\le E_a(\min(m,N_2))$. Moreover $q_\ell\eta_\ell\le4.5\,p_\ell(\eta_\ell-p_\ell)$:
if $q_\ell\le\eta_\ell/2$ the ratio is $\eta_\ell/(\eta_\ell-q_\ell)\le2$; otherwise $p_\ell=\lfloor\eta_\ell/2\rfloor$ and the
ratio is $\le\eta_\ell^2/(\lfloor\eta_\ell/2\rfloor\lceil\eta_\ell/2\rceil)$, which is $4$ for even $\eta_\ell$ and $4+1/(k(k+1))\le4.5$
for $\eta_\ell=2k+1$. Windows with $\eta_\ell=1$ contribute $\sum q_\ell\le m$ in total. The same with $b$ proves the
claim.
For $j=0$ take $q_\ell=m_\ell$. For $j\ne0$ split the windows: if $m_\ell\le\eta_{\ell+j}$ the term is
$q'_{\ell+j}\eta_{\ell+j}$ with $q'_{\ell+j}:=m_\ell$ ($\ell\mapsto\ell+j$ is injective, so $\sum q'\le m$); if
$m_\ell>\eta_{\ell+j}$ then $m_\ell\eta_{\ell+j}<m_\ell^2\le m_\ell\eta_\ell$. Apply the claim to each family.
\end{proof}

\subsection{Gap sums}\label{apx:theta}

\begin{lemma}\label{apx:lem:theta}
\lab{Proved} Let $K'\ge2$, let $S_1,\dots,S_{K'-1}$ be disjoint sets of rows, $T_i:=\abs{S_i\cup\dots\cup S_{K'-1}}$,
$\gamma_i:=1/(3i)$ and $S:=T_1$. Then
\[
  \sum_{i=1}^{K'-1}\sum_{\rho\in S_i}\Theta^{(\gamma_i)}_\rho(R)\ \le\ (5\bar F(S)-S)\log\Big(1+\frac{6K'}{\delta_{\min}}\Big)
  +4\sum_{i=1}^{K'-1}\bar F(T_i)\big[11.68+\log(1+8.66K')\big].
\]
\end{lemma}
\begin{proof}
Sort the pairs $(\rho,i')$, $\rho\in S_i$, $i'\ne\rho$, by the window offset $\ell(i')-\ell(\rho)$.
\emph{Near pairs} (offset $-1,0,1$). By Lemma~\ref{apx:lem:window} applied to $\bigcup_iS_i$ there are at most
$\bar F(S)+2\bar F(S)+2\bar F(S)-S$ of them ($-S$ for $i'=\rho$). Each has $\abs{w_\rho-w_{i'}}\ge\delta_{\min}$, so by
\eqref{apx:eq:phi} its term is $\le\log(1+2/(\gamma_i\delta_{\min}))=\log(1+6i/\delta_{\min})\le\log(1+6K'/\delta_{\min})$.
\emph{Far pairs} (offset $\pm(h+1)$, $h\ge1$). Then $\abs{w_\rho-w_{i'}}>h\omega$, and the term is $<\varphi(h\upsilon_i)$ with
$\upsilon_i:=\gamma_i\omega$. With $c^\pm_{i,h}:=\sum_{\rho\in S_i}\eta_{\ell(\rho)\pm(h+1)}$ the far part is at most
$\sum_\pm\sum_{h\ge1}\sum_ic^\pm_{i,h}\varphi(h\upsilon_i)$. Fix $\pm$ and $h$, and put $f_i:=\varphi(h\upsilon_i)$,
$f_0:=0$. As $\upsilon_i$ decreases in $i$, $f_i$ increases, and Abel summation gives
$\sum_ic^\pm_{i,h}f_i=\sum_iC^\pm_{i,h}(f_i-f_{i-1})$ with $C^\pm_{i,h}:=\sum_{i'\ge i}c^\pm_{i',h}=\sum_{\rho\in S_i\cup\dots
\cup S_{K'-1}}\eta_{\ell(\rho)\pm(h+1)}\le2\bar F(T_i)$ (Lemma~\ref{apx:lem:window}). All brackets are $\ge0$, so the far
part is $\le4\sum_i\bar F(T_i)\sum_{h\ge1}[\varphi(h\upsilon_i)-\varphi(h\upsilon_{i-1})]$ with $\varphi(h\upsilon_0):=0$.
Since $\varphi$ decreases, $\upsilon^{-1}\int_\upsilon^\infty\varphi\le\sum_{h\ge1}\varphi(h\upsilon)\le\upsilon^{-1}\int_0^\infty\varphi=\pi^2/(4\upsilon)$.
For $i=1$ the inner sum is $\le\pi^2/(4\upsilon_1)=3\pi^2/(4\omega)$. For $i\ge2$ it is
\[
  \le\frac{\pi^2}4\Big(\frac1{\upsilon_i}-\frac1{\upsilon_{i-1}}\Big)+\frac1{\upsilon_{i-1}}\int_0^{\upsilon_{i-1}}\varphi
  \le\frac{3\pi^2}{4\omega}+\log\Big(1+\frac2{\upsilon_{i-1}}\Big)+1,
\]
using \eqref{apx:eq:phi} and $\int_0^\upsilon\log(1+2/x)\,dx=\upsilon\log(1+2/\upsilon)+2\log(1+\upsilon/2)\le\upsilon\log(1+2/\upsilon)+\upsilon$.
Here $2/\upsilon_{i-1}=6(i-1)/\log2\le8.66K'$ and $3\pi^2/(4\log2)+1=11.6791\ldots\le11.68$ (\S\ref{apx:consts}).
\end{proof}

\subsection{Proof of Theorem~\ref{thm:149.1}}\label{apx:proof149}

\emph{Step 1 (offsets).} Order the non-base lines by size, largest first (ties arbitrarily): $\sigma(1),\dots,
\sigma(K'-1)$. Let $\theta_j:=d_jt\bmod1\in\R/\Z$. Put $o_b:=\theta_b$, and for $i=1,\dots,K'-1$ choose
$o_{\sigma(i)}\in\R/\Z$ at circle distance $\ge1/(3i)$ from $o_b,o_{\sigma(1)},\dots,o_{\sigma(i-1)}$: the excluded set is
a union of $i$ open arcs of length $2/(3i)$, of total length $\le2/3<1$. Let $\mu_j\in[-\frac12,\frac12)$ with
$\mu_j\equiv o_j-\theta_j$. At the shifted point the positions of line $j$ lie in $o_j+\Z$. So two positions on lines
$\sigma(i'),\sigma(i'')$ (or $b$ and $\sigma(i')$) differ by at least $1/(3\max(i',i''))$ (resp.\ $1/(3i')$), two positions
on one line by an integer $\ge1$, and all positions are distinct. Also $\abs{\mu_j-\mu_l}<1$ for all $j,l$.

\emph{Step 2 (transfer).} Fix $\pi\in\Pi$. By Lemmas~\ref{apx:lem:shift}, \ref{apx:lem:pair} and \ref{apx:lem:tails}(c),
\[
  \log\frac{LT_\pi}{\abs{\Delta(x)}}\le\log\frac{LT_\pi(\mu)}{M(\mu)}+\Big(\sum_{r}\tau_r\Big)\Big[2\log\Big(1+\frac1{g_0}\Big)+
  2\log(N+1)\Big]+\log3\cdot\Sigma_E,
\]
using $\gamma_{jl}\ge g_0$, $\max(n_j,n_l)\le N$, $\abs{\mu_k-\mu_{k-1}}<1$ and $\log2\,E_a+\log3\,E_b\le\log3\,E$.

\emph{Step 3 (telescoping at the shifted point).} Apply Proposition~\ref{apx:prop:telescope} to the sets $X_j(\mu)$ with
the ordering $\sigma(1),\dots,\sigma(K'-1)$. While line $\sigma(i)$ is added, the present exponents are those of
$b,\sigma(1),\dots,\sigma(i-1)$ and the earlier ones of $\sigma(i)$; by Step 1 all their gaps, and $d_\mp$, are
$\ge\gamma_i:=1/(3i)$, so $\gamma'\ge\gamma_i$. If $\frac12$ lies in the interval defining $\vartheta$ then
$\sin\pi\vartheta=1$; if $\vartheta=d_-/\gamma'<\frac12$ then $\vartheta\ge\gamma_i/\gamma'\ge\gamma_i$; if
$\vartheta=1-d_+/\gamma'>\frac12$ then $1-\vartheta\ge\gamma_i$. Since $\sin\pi x\ge2\min(x,1-x)$ on $[0,1]$, in all cases
$\sin\pi\vartheta\ge2\gamma_i$. With $N'\le N$ and $\Theta^{(\gamma')}_\rho(R')\le\Theta^{(\gamma_i)}_\rho(R)$,
\[
  \log\frac{LT_\pi(\mu)}{M(\mu)}\le\sum_{i=1}^{K'-1}\sum_{\rho\in R_{\sigma(i)}}\Big[\log\frac{3\pi Ni}2+
  \Theta^{(\gamma_i)}_\rho(R)\Big].
\]

\emph{Step 4 (gap sums).} Apply Lemma~\ref{apx:lem:theta} with $S_i:=R_{\sigma(i)}$. Then $T_i$ is the total size of the
$K'-i$ smallest non-base lines, $T_i=\tau_{K'-i}$, and $T_1=S=N-n_b$. The first term of Step 3 is
$\le S\log(3\pi NK'/2)$.

\emph{Step 5 (count).} $\#\Pi=N!/\prod_jn_j!\le N!/n_b!\le N^S$. By Lemma~\ref{apx:lem:laplace}(b) and Steps 2--4,
for every frame,
\begin{multline}\label{apx:eq:chain}
  \khat_\Delta(t)\le S\log N+\log3\cdot\Sigma_E+\Big(\sum_r\tau_r\Big)\Big[2\log\Big(1+\frac1{g_0}\Big)+2\log(N+1)\Big]
  +S\log\frac{3\pi NK'}2\\
  +(5\bar F(S)-S)\log\Big(1+\frac{6K'}{\delta_{\min}}\Big)+4\sum_{i=1}^{K'-1}\bar F(T_i)\big[11.68+\log(1+8.66K')\big].
\end{multline}
The right side does not depend on $\pi$, which is why the maximum over $\pi$ costs nothing.

\emph{Step 6 (degree form).} Assign to a non-base line $j>b$ the split $k=j$ and to $j<b$ the split $k=j+1$. One side
of the assigned split contains line $j$ and the other contains line $b$, so $m'_k\ge\min(n_j,n_b)=n_j$; the assignment
is injective (its values are $b+1,\dots,K'-1$ and $1,\dots,b$). Hence
$S\le\Sigma_m\le\frac52\Sigma_E$ (Lemma~\ref{apx:lem:degree}(b)). By Lemma~\ref{apx:lem:tails},
$\sum_r\tau_r\le10\Sigma_m\le25\Sigma_E$; $\widetilde E(S)=\widetilde E(\tau_{K'-1})\le\sum_r\widetilde E(\tau_r)\le\frac{10}3\Sigma_E$,
so $\bar F(S)\le2.25\cdot\frac{10}3\Sigma_E+\frac52\Sigma_E=10\Sigma_E$; and
$\sum_i\bar F(T_i)\le2.25\sum_r\widetilde E(\tau_r)+\sum_r\tau_r\le7.5\Sigma_E+25\Sigma_E=32.5\,\Sigma_E$. Insert these in
\eqref{apx:eq:chain}, drop $-S$, and use $\log N\le\log(N+1)$: the coefficients of $\Sigma_E$ are
$2.5+50+2.5=55$ for $\log(N+1)$, $50$ for $\log(1+1/g_0)$, $5\cdot10=50$ for $\log(1+6K'/\delta_{\min})$, $4\cdot32.5=130$ for
$\log(1+8.66K')$, $2.5$ for $\log K'$, and the constant is
\[
  \log3+2.5\log\frac{3\pi}2+130\cdot11.68=1523.374\ldots\le1524 .
\]
Every term of the bracket is $\ge0$ (as $K'\ge2$), and $\Sigma_E\le\Dtot(\Pt_\Delta)$ by
Lemma~\ref{apx:lem:degree}(a). This proves Theorem~\ref{thm:149.1}. \qed

\begin{remark}\label{apx:rem:149}
(1) Only Lemma~\ref{apx:lem:shift} uses \ref{apx:F:hciz} and \ref{apx:F:birk}; Descartes' rule \ref{apx:F:desc} enters
through Lemmas~\ref{apx:lem:degree}--\ref{apx:lem:compress}. (2) The chain \eqref{apx:eq:chain} is much smaller than its
degree form; the per-partition chain of Steps 2--3 (before Lemma~\ref{apx:lem:theta}) is what was tested numerically
after Theorem~\ref{thm:149.1}. (3) Lemma~\ref{apx:lem:degree}(a) is an equality; the losses of Step 6 are in
$m'_k\le\frac52E_k$, in $\frac{10}3$ (true constant $\ge2$) and in the window constant $4.5$.
\end{remark}

\subsection{Proof of Proposition~\ref{prop:156B}}\label{apx:proof156}

Let the rows be $(\alpha b,\beta b)$, $b\in B\subset\Z$, $\abs B=N$, $(\alpha,\beta)\in\Z^2\smallsetminus0$. Replacing
$(\alpha,\beta,B)$ by $(-\alpha,-\beta,-B)$ does not change the rows, so we may assume $g=2^\alpha3^\beta>1$; then
$y_b=g^b$. Put $z:=x_m^\alpha x_n^\beta$ and $u_k:=g^{c_k}z^{d_k}$. The entry of $\Delta(R,K)$ in row $b$ and column $k$ is
$2^{\alpha bc_k}3^{\beta bc_k}x_m^{\alpha bd_k}x_n^{\beta bd_k}=u_k^b$, so $\Delta(R,K)=F(z):=\det[u_k^b]_{b\in B,k}$, a
Laurent polynomial in $z$ composed with $z=x_m^\alpha x_n^\beta$. The map $p\mapsto(\alpha p,\beta p)$ is injective, so
the terms of $\Delta(R,K)$ are those of $F$, with the same values at $x$, where $z_0:=(2^t)^\alpha(3^t)^\beta=g^t$. The
normalisation $\Pt_\Delta=\Delta/(c\,x^{e_{\min}})$ does not change the ratio of the $\ell^1$ norm of the terms to the
absolute value.

For a Laurent polynomial $G=\sum_p\gamma_pz^p$ with $G(z_0)\ne0$ put $\varrho(G):=\sum_p\abs{\gamma_p}z_0^p/\abs{G(z_0)}$.
By the triangle inequality $\varrho(GH)\le\varrho(G)\varrho(H)$; $\varrho(G)=1$ if all coefficients of $G$ are
$\ge0$; and for $p\ne p'$ and $\gamma,\gamma'>0$,
$\varrho(\gamma z^p-\gamma'z^{p'})=(\gamma z_0^p+\gamma'z_0^{p'})/\abs{\gamma z_0^p-\gamma'z_0^{p'}}$.

Let $\beta_0:=\min B$. Then $F=\prod_ku_k^{\beta_0}\cdot\det[u_k^{b-\beta_0}]$, and by \ref{apx:F:bialt} (an identity in
indeterminates, then substituted)
\[
  F=\pm\prod_ku_k^{\beta_0}\cdot\prod_{k<l}(u_l-u_k)\cdot s_\lambda(u_1,\dots,u_N).
\]
The first factor is a monomial ($\varrho=1$). Each monomial of $s_\lambda(u)$ becomes a positive constant times a power of
$z$, so $s_\lambda(u(z))$ has nonnegative coefficients and positive value at $z_0$: $\varrho=1$. If $d_k=d_l$ then
$u_l-u_k=(g^{c_l}-g^{c_k})z^{d_k}$ is a monomial ($c_k\ne c_l$, the columns being distinct). If $d_k\ne d_l$,
\[
  \varrho(u_l-u_k)=\frac{g^{s_l}+g^{s_k}}{\abs{g^{s_l}-g^{s_k}}}=\coth\Big(\frac12\ln g\,\abs{s_l-s_k}\Big),
\]
since $g^{c_k}z_0^{d_k}=g^{s_k}$. Submultiplicativity gives the first assertion of Proposition~\ref{prop:156B}.

\emph{Degree.} The $z$-span of a product of nonzero Laurent polynomials is the sum of the spans. So the $z$-span of $F$
is $D_z\ge\sum_{k<l}\abs{d_l-d_k}$, and since the support of $\Delta(R,K)$ is $\{(\alpha p,\beta p):p\in\operatorname{supp}F\}$,
$\Dtot(\Pt_\Delta)=(\abs\alpha+\abs\beta)D_z\ge D_z$.

\emph{Per degree.} Let $\delta:=\abs{d_l-d_k}\ge1$, a line difference. By hypothesis
$\abs{s_l-s_k}=\abs{(c_l-c_k)+(d_l-d_k)t}\ge\norm{\delta t}\ge1/(4\delta^2)$, and $\log\coth$ decreases, so the
$(k,l)$-term is $\le\log\coth(\ln g/(8\delta^2))=\delta f_g(\delta)\le c_g\delta$, with
\[
  f_g(\delta):=\frac1\delta\log\coth\frac{\ln g}{8\delta^2},\qquad c_g:=\sup_{\delta\in\Z_{\ge1}}f_g(\delta).
\]
Summing, the bound is $\le c_g\sum_{k<l}\abs{d_l-d_k}\le c_gD_z\le c_g\Dtot(\Pt_\Delta)$.

\emph{The constants.} Let $g\in\{2,3,6\}$ and $A:=8/\ln g$. Since $\coth y\le1+1/y$, $f_g(\delta)\le\psi(\delta):=
\delta^{-1}\log(1+A\delta^2)$, and $\delta^2\psi'(\delta)=2A\delta^2/(1+A\delta^2)-\log(1+A\delta^2)<0$ once
$1+A\delta^2\ge e^2$, which holds for $\delta\ge2$ because $1+4A\ge1+32/\ln6>e^2$. So $f_g(\delta)\le\psi(2)$ for
$\delta\ge2$, and in Arb (\S\ref{apx:consts}) $\psi(2)<f_g(1)$. Hence $c_g=f_g(1)=\log\coth(\ln g/8)$, namely
\[
  c_2=2.448452\ldots,\qquad c_3=1.991652\ldots,\qquad c_6=1.512771\ldots,
\]
below the stated $2.4485$, $1.9917$, $1.5128$. \qed

\begin{remark}
For consecutive $B$ one has $s_\lambda=1$ and the first inequality is an equality. The same proof gives $c_g=\log\coth(\ln g/8)$
for every $g>1$ with $\ln g\le5$ for which $\psi(2)<f_g(1)$; the paper uses only $g=2,3,6$.
\end{remark}

\subsection{Numerical constants}\label{apx:consts}
All values are Arb balls (python-flint \cite{Arb}, $256$ bits) or exact rationals, computed by
\texttt{scripts/appB\_engine\_constants.py} in the repository of \S\ref{subsec:lean}.

\smallskip
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
constant & used in & certified value \\
\midrule
$3\pi^2/(4\log2)+1\le11.68$ & Lemma~\ref{apx:lem:theta} & $11.67912199\ldots$ \\
$6/\log2\le8.66$ & Lemma~\ref{apx:lem:theta} & $8.65617024\ldots$ \\
$\int_0^\infty\log\coth(x/2)\,dx=\pi^2/4$ & Lemma~\ref{apx:lem:theta} & exact \\
$\max_{n\ge2}n^2/(\lfloor n/2\rfloor\lceil n/2\rceil)=4.5$ & Lemma~\ref{apx:lem:window} & exact ($n=3$) \\
$\frac{10}3$ & Lemma~\ref{apx:lem:tails} & exact ($2+\frac43$) \\
$55,\ 50,\ 50,\ 130,\ 2.5$ & Step 6 & exact rational bookkeeping \\
$\log3+2.5\log(3\pi/2)+130\cdot11.68\le1524$ & Step 6 & $1523.37409977\ldots$ \\
$c_2=\log\coth(\ln2/8)\le2.4485$ & Proposition~\ref{prop:156B} & $2.44845244767\ldots$ \\
$c_3=\log\coth(\ln3/8)\le1.9917$ & Proposition~\ref{prop:156B} & $1.99165239104\ldots$ \\
$c_6=\log\coth(\ln6/8)\le1.5128$ & Proposition~\ref{prop:156B} & $1.51277131256\ldots$ \\
$\psi(2)$ for $g=2,3,6$ & Proposition~\ref{prop:156B} & $1.92684,\ 1.70272,\ 1.46851$ \\
\bottomrule
\end{tabular}
\end{center}
\smallskip
As a sanity check (not used in any proof), the same script verifies Lemma~\ref{apx:lem:tails}(a), (c) exactly on all
$65\,519$ compositions of $N\le16$ into at least two parts and every cap $c$: no violation, largest ratios $9/5$ for (a)
and $15/8$ for (c).

\section{Certified computations}\label{app:comp}
All computations use python-flint (Arb balls and exact integers). The scripts and their logs are in the directory
\texttt{scripts/} of \url{https://github.com/telaviv/integer-4e-barrier} (tag \texttt{v1}); \texttt{scripts/README.md} maps each script to the
statement it certifies, and every script runs in under fifteen minutes. Each item names its scripts. When an item names more than one, its main computation is
implemented twice, independently, and \texttt{scripts/README.md} says which script checks which.
\begin{itemize}
\item \emph{Every counterexample has $t>15$} (\S\ref{sec:intro}; \texttt{t15\_check.py}): for every integer $2\le m\le
  2^{15}$ that is not a power of $2$, an Arb ball for $3^{\log_2m}=m^{\log3/\log2}$ lies strictly between two consecutive
  integers.
\item \emph{Continued fraction of $\log3/\log2$} (Lemma~\ref{lem:CF}; \texttt{cf\_log3\_log2.py},
  \texttt{constants\_run1.py}): $8\,775$ quotients from a $30\,000$-bit enclosure
  by exact Euclid on rational endpoints; an independent run ($40\,000$ bits, certified floors, $4\,199$ quotients)
  agrees; $0$ violations of $1/(q_k+q_{k+1})<\norm{q_k\theta}<1/q_{k+1}$. The exact maximum of
  $-\log\abs{q_k\log3-p_k\log2}-\log q_k$ is $8.859296$ ($k=2763$), so the constant $8.859414$ is tight for the inequality used (for $\ell(H)$ itself the corresponding maximum,
normalised by $p_k\approx\theta q_k$, is $8.39874$).
\item \emph{Constants} of Theorems~\ref{thm:A1ex}, \ref{thm:B2} and Remark~\ref{rem:A1Rhin} (\texttt{constants\_run1.py},
  \texttt{constants\_run2.py}; \texttt{constants\_run3.py} re-checks the printed values):
  $c_0^{\mathrm{ex}}(1)=2.737612\cdot10^{-4}$; $t_0^{\mathrm{ex}}=23\,122.04$, $46\,122.86$, $115\,114.4$, $230\,092.4$ at
  $C=1,2,5,10$; $c_2=5.762263$, $c_3=48.173$ (explicit), $12.382263$, $39.314$ (Rhin) at $C=1$.
\item \emph{Box constant} (Remark~\ref{thm:cstar}, not used elsewhere; \texttt{box\_small\_arb.py},
  \texttt{box\_small\_check.py}, \texttt{box\_large.py}, \texttt{box\_cf\_xi.py}): all $501\,500$ boxes with $A+B\le1000$ in Arb (sup $3.0226657$ at
  $(19,12)$); large boxes to $B=10^5$ (max $2.95454$).
\item \emph{Remark~\ref{thm:A2}} (not used elsewhere; \texttt{siegel\_cover.py}, \texttt{siegel\_tail.py} and
  \texttt{siegel\_eta.py}, each with an independent version whose name ends in \texttt{\_check.py}): $t$-covers of $[523,1300]$ and $[527,1300]$ (smallest margins $0.93$ and $0.19$ nats in
  $\log D$: $0.92875624$ and $0.19121385$) plus a proved tail; for $\delta d>Q_t$ the cover is re-run with
  $\kappa_3-10^{-60}$ (the proved $\eta$ of Lemma~\ref{lem:165.1}'s consequence is $\eta(523)=7.074271\cdot10^{-70}$,
  $\eta(527)=1.809702\cdot10^{-70}$), and the small-$N$ branch has margin $21.715127$ nats ($22.942939$ with the
  elementary constants). All $24$ intervals and the $t$-tail pass in an independent recomputation, which reproduces
  every printed digit.
\item \emph{Theorem~\ref{thm:6E}} and Remark~\ref{rem:6Ecaveats}(2) (\texttt{thm5\_constants.py},
  \texttt{thm5\_certificates\_check.py}; $f(r)$ also in \texttt{constants\_run2.py}): $f(13)=-0.07919124894\ldots$, $f(12)=+0.022654\ldots$; per $k$ at $t=k^2$ the bound runs
  from $-0.08722$ ($k=1$) to the limit $f(13)$. Optimised certificates at $t_b=2,3$ recomputed independently:
  $-8612.132005$ and $-49\,871.32285$.
\item \emph{Proposition~\ref{prop:159T}} (\texttt{prop4\_instances.py}, \texttt{prop4\_instances\_check.py}): $13$ instances, $k\le100\,002$.
\item \emph{Remark~\ref{rem:B1}(3)}: the frame with rows $(0,0),(1,0),(0,1)$ and columns $(0,0),(k,0),(0,1)$ at
  $m=2^k+j$, $k=600,1200$ (\texttt{prop4\_instances.py}).
\end{itemize}


\end{document}